\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array,bm,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={No Voltage-Driven Rigid Electrode on a Linear Spring Can Stably Gain 50\% Capacitance Approaching a Grounded Plane, Whatever Its Shape},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}[theorem]
\theoremstyle{definition}
\newtheorem{remark}{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Bounds for electrostatic pull-in and trapping]{No Voltage-Driven Rigid Electrode on a Linear Spring Can Stably Gain 50\% Capacitance Approaching a Grounded Plane, Whatever Its Shape}
\author{Dave Goel}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\eps}{\varepsilon}
\newcommand{\vu}{\mathbf{u}}
\newcommand{\vv}{\mathbf{v}}
\newcommand{\vw}{\mathbf{w}}
\newcommand{\vx}{\mathbf{x}}
\newcommand{\vn}{\mathbf{n}}
\newcommand{\vV}{\mathbf{V}}
\newcommand{\vxi}{\bm{\xi}}
\newcommand{\vQ}{\mathbf{Q}}
\newcommand{\vE}{\mathbf{E}}
\newcommand{\vD}{\mathbf{D}}
\newcommand{\vk}{\mathbf{k}}
\newcommand{\mC}{\mathsf{C}}
\newcommand{\mH}{\mathsf{H}}
\newcommand{\mK}{\mathsf{K}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\KCM}{K_{\mathrm{CM}}}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25712308}{December 28, 2026, 09:50 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/DVMTT.HTNQW}{mathpreprints.org/DVMTT.HTNQW}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
When the voltage on a movable electrode is raised far enough, the electrode snaps onto the conductor it faces. The classical thresholds for this pull-in instability come from one-dimensional models. We prove bounds in three dimensions. (1)~When a rigid conductor of any shape moves straight toward a grounded plane in an otherwise empty half-space, the reciprocal $1/C$ of its capacitance is a strictly concave function of the displacement. For smooth conductors, concavity without strictness already follows from a known theorem on bounded condensers. On a linear spring at a fixed voltage, the capacitance at a stable equilibrium is therefore below $3/2$ of its initial value, and the pull-in voltage has a sharp upper bound in terms of the spring constant, the initial capacitance, and its initial slope. If the slope of the capacitance grows without limit as contact is approached, no spring whose energy is a polynomial with positive coefficients prevents pull-in. (2)~A passive network without memory and with convex energy, connected to $N$ electrodes, removes at most $N$ of the modes that are unstable at fixed voltage. (3)~In a gap of permittivity $\varepsilon$ with fixed insulating walls and a field that never exceeds the breakdown value $E_b$, the work per closed cycle is at most $\frac12\varepsilon E_b^2$ times the volume that the conductor surfaces sweep while they advance into the gap. (4)~For a conductor as in (1) and a voltage that is switched on suddenly, we bound from above the voltage up to which energy conservation alone excludes pull-in. (5)~For dielectrophoretic cages and radio-frequency Paul traps around an empty ball, the sum of the three stiffnesses per unit of field energy has a sharp upper bound. At equal field energy in the ball, the best trap driven with one phase has $3/2$ times the thermal position variance of the best trap with two phases. But a one-phase trap whose field does not vanish at the center can be up to $22.7$ percent stiffer in its weakest direction than the best one whose field vanishes there. Numerical computations agree with the bounds.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/DVMTT.HTNQW}{mathpreprints.org/DVMTT.HTNQW} and \href{https://github.com/david44hello/paper_electrostatic_pull_in_bounds/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-28, 09:50 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25712308}{doi:10.5281/zenodo.25712308} (latest \href{https://doi.org/10.5281/zenodo.25712307}{25712307}) \textperiodcentered{} \href{https://github.com/david44hello/paper_electrostatic_pull_in_bounds/tree/v1}{GitHub v1}
\item \textbf{2026-12-28, 13:25 UTC} --- v2: \href{https://github.com/david44hello/paper_electrostatic_pull_in_bounds/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_electrostatic_pull_in_bounds/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

\suppressfloats[t]
\begin{table}[t]
\centering
\caption{What was known, and what this paper proves. The exact hypotheses stand in the theorems.}
\label{tab:known_new}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}@{}}
\toprule
Question & Known before & Proved here \\
\midrule
Static pull-in &
Parallel plates on a linear spring become unstable after one third of the gap~\cite{Nathanson1967}; $1/C$ is concave for smooth bounded condensers whose outer boundary moves through level sets of a subharmonic function~\cite{Pouliasis2021} &
$1/C$ is strictly concave for every bounded Lipschitz rigid conductor that moves toward a grounded plane in an unobstructed half-space; at stable equilibria $C/C_0<(p+1)/2$ for springs with energy proportional to $u^p$; sharp ceiling for the pull-in voltage; polynomial stiffening with positive coefficients does not prevent pull-in when $C'$ diverges at contact; counterexamples for an expanding cylinder and for insulating obstacles (Theorem~\ref{thm:law1} and Remark~\ref{rem:law1-necessity}) \\ \addlinespace
Stabilizing circuits &
Charge control adds a rank-one term to the stiffness of a system with finitely many degrees of freedom~\cite{BochobzaDegani2003}; the factor $k\coth(kh/2)$ for membranes at fixed charge~\cite{PartenskiiJordan2005} &
$N$ electrodes with any memoryless passive network of convex energy remove at most $N$ unstable modes, also in infinite dimensions; which directions gain no stiffness at all; in a plane gap at nonzero voltage, every non-uniform mode is less stable than the thin-gap approximation says (Theorem~\ref{thm:law2}) \\ \addlinespace
Work per cycle &
Limits for elastomer generators in uniform fields~\cite{KohZhaoSuo2009,RossetAnderson2022} &
At most $\frac12\eps E_b^2$ times the volume swept by advancing conductor surfaces, for non-uniform fields and any number of electrodes, with the case of equality; the eigenvalues of the electromechanical coupling matrix lie in $[0,1)$ (Theorem~\ref{thm:law3}) \\ \addlinespace
Voltage switched on suddenly &
Energy bounds from below for several degrees of freedom~\cite{ElataBamberger2006}; thresholds for singular power-law forces~\cite{Skrzypacz2025} &
Ceiling for the energetic threshold $V_{\mathrm{dyn}}$; $C/C_0\le p$ at the saddle; $V_{\mathrm{dyn}}<V_{\mathrm{PI}}$ under a condition on the escape path; on a linear spring, $V_{\mathrm{dyn}}/V_{\mathrm{PI}}$ increases with the exponent of a power-law capacitance (Theorem~\ref{thm:law4}) \\ \addlinespace
Traps &
No static trap for charges~\cite{Earnshaw1842}; bounds for negative dielectrophoresis from quadratic programming~\cite{Zlabek2025}; coated spheres~\cite{Milton2002} and monotonicity in the conductivity~\cite{Brander2018} &
Sharp constant $15$ for the sum of the stiffnesses at given field energy; optimal one-phase traps against optimal two-phase traps, in closed form: factors $3/2$ (thermal variance), $5\sqrt2/6$ (zero-point variance), and $2$ (determinant of the stiffness); a gain of $22.7$ percent in the weakest direction when the field does not vanish at the center (Theorem~\ref{thm:law5}) \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_law1_pullin_3d.pdf}
\caption{Static pull-in. (a)~Travel $u_{\mathrm{PI}}/g_0$ and capacitance ratio $C_{\mathrm{PI}}/C_0$ at pull-in, for spheres and square plates that move rigidly toward a grounded plane, on springs with energy proportional to $u^p$, for $p=2$ and $p=4$. The travel depends on the shape, but the capacitance ratio stays below the ceiling $(p+1)/2$ of Theorem~\ref{thm:law1}. The diamonds show a deformable membrane, for which the theorem makes no statement. (b)~Measured pull-in voltages of $21$ clamped silicon and CMOS beams \cite{OsterbergSenturia1997,Chuang2012} against the voltage scale \eqref{eq:beam-scale} of a one-dimensional beam model. Such beams bend, so they lie outside the theorem, and their published elastic moduli and stresses were themselves found from pull-in measurements. The comparison concerns only the scale.}
\label{fig:law1}
\end{figure}

A voltage between two conductors pulls them together. If one of them can move against a spring, it settles where the two forces balance. When the voltage is raised beyond a certain value, no stable balance is left, and the electrode snaps onto the other conductor. This pull-in instability limits micro- and nano-electromechanical switches and resonators \cite{Nathanson1967,OsterbergSenturia1997,PeleskoBernstein2002,Bunch2007} and ultrasonic transducers \cite{Park2026}. Its classical thresholds come from one-dimensional models of parallel plates. Similar energy arguments limit the work that a capacitive generator can deliver \cite{ZhaoSuo2007,KohZhaoSuo2009,Suo2010,RossetAnderson2022} and the stiffness of the traps that hold small particles in alternating fields \cite{Jones1995,Paul1990}. In this paper we prove such limits for three-dimensional fields. Table~\ref{tab:known_new} shows what was known and what we prove. We call the statements of Theorems~\ref{thm:law1} to~\ref{thm:law5} Laws~1 to~5.

\paragraph{Static pull-in.} Let $C(u)$ be the capacitance of a rigid conductor that has moved by the distance $u$ toward a grounded plane, against a spring with energy $\frac12ku^2$. At a fixed voltage $V$, the total energy is $\frac12ku^2-\frac12V^2C(u)$. At an equilibrium, $ku=\frac12V^2C'(u)$, and stability requires $k\ge\frac12V^2C''(u)$. Together these give $u\,C''(u)\le C'(u)$. For wide parallel plates, $C$ is proportional to $1/(g_0-u)$, where $g_0$ is the initial gap, and pull-in occurs at one third of the gap. In three dimensions, the travel is not universal. A sphere close to a plane travels almost one half of the gap before it snaps in. What is universal is a limit for the capacitance. We prove that
\begin{equation}
\label{eq:intro-concave}
\frac{d^2}{du^2}\,\frac{1}{C(u)}<0
\end{equation}
for every bounded conductor with Lipschitz boundary, if nothing else stands in the half-space above the plane. This is the same as $C''>2(C')^2/C$. With the stability condition it gives $2u\,C'(u)<C(u)$ for $u>0$, and since a concave function lies below its tangents,
\[
\frac1{C(0)}\;\le\;\frac1{C(u)}+\frac{u\,C'(u)}{C(u)^2}\;<\;\frac{3}{2\,C(u)} .
\]
So the capacitance at a stable equilibrium is below $3/2$ of its initial value, whatever the shape. For springs of degree $p$, that is, with energy proportional to $u^p$, the same argument gives the ceiling $(p+1)/2$. Concavity also gives $C'(u)\ge C'(0)/(1-\alpha u)^2$ with $\alpha=C'(0)/C(0)$. On a linear spring, the voltage of every equilibrium therefore satisfies $V^2=2ku/C'(u)\le\frac{2k}{C'(0)}\,u(1-\alpha u)^2$, and the maximum of the right-hand side gives the bound
\[
V_{\mathrm{PI}}^2\;\le\;\frac{8}{27}\,\frac{k\,C(0)}{C'(0)^2}
\]
for the pull-in voltage. Both ceilings are sharp in the limit of plates that are much wider than the gap. If $C'(u)\to\infty$ at contact, then no spring whose energy is a polynomial with positive coefficients prevents pull-in, however stiff its higher terms are. The hypotheses matter. A cylinder that expands inside a grounded cylindrical shell exceeds the ratio $3/2$, and an insulating body next to the path of the conductor can destroy \eqref{eq:intro-concave} (Theorem~\ref{thm:law1}, Remark~\ref{rem:law1-necessity}, and Figure~\ref{fig:law1}).

\paragraph{Stabilizing circuits.} A capacitor in series with the electrode, or a source that fixes the charge instead of the voltage, can delay pull-in or remove it \cite{CastanerSenturia1999,SeegerBoser2003}. We ask how much any such circuit can achieve. The circuit has to be passive and without memory, and its stored energy has to be a convex function of the charges. If it is connected to $N$ electrodes, it lowers the number of modes that are unstable at fixed voltage by at most $N$. A mode gains no stiffness exactly when the charges that it induces at fixed voltage cost the circuit no energy to second order. If the charge is held fixed, these are the modes that induce no charge. For a single electrode with a mirror symmetry they include every antisymmetric mode. Two electrodes that the mirror symmetry exchanges can stiffen such modes. For a flat plate or membrane above a plane, we also compare the exact field with the thin-gap approximation. Around the uniform equilibrium at nonzero voltage, the exact field makes every non-uniform mode less stable (Theorem~\ref{thm:law2}).

\paragraph{Work per cycle.} Let the gap have uniform permittivity $\eps$, let the field never exceed the breakdown value $E_b$, and let the insulating walls stay fixed or slide within a plane of symmetry. Then the work in a closed cycle is at most $\frac12\eps E_b^2$ times the swept volume. Here each piece of a conductor surface counts whenever it advances into the gap: a diaphragm of area $A$ that moves out and back by $d$ sweeps the volume $Ad$, and a plate with gaps on both sides sweeps $2Ad$. The bound holds for non-uniform fields and any number of electrodes. Equality holds exactly when the field is $E_b$ wherever a conductor surface advances into the gap and zero wherever it retreats, or the reverse for a generator. Elastomer generators are different, because their insulating side walls move. For them we record the corresponding limits in uniform fields; compare \cite{KohZhaoSuo2009,RossetAnderson2022} (Theorem~\ref{thm:law3} and Corollary~\ref{cor:deg}).

\paragraph{Voltage switched on suddenly.} An electrode that starts from rest under a sudden voltage overshoots its equilibrium, and it can snap in below the static threshold. Conservation of energy excludes this below a voltage $V_{\mathrm{dyn}}$, for every inertia and every passive damping. This principle is known \cite{ElataBamberger2006}. For a rigid conductor without damping, $V_{\mathrm{dyn}}$ is the actual threshold (Theorem~\ref{thm:law4}(a)(i)). We bound $V_{\mathrm{dyn}}$ from above. For the rigid conductor on a linear spring,
\[
V_{\mathrm{dyn}}^2\;\le\;\frac14\,\frac{k\,C(0)}{C'(0)^2},
\]
again with a limit of wide plates in which the bound is sharp. We also give a condition under which $V_{\mathrm{dyn}}$ is strictly below the static threshold $V_{\mathrm{PI}}$. The ratio $V_{\mathrm{dyn}}/V_{\mathrm{PI}}$ is $\sqrt{27/32}\approx0.919$ for wide parallel plates. This ratio is not universal. For a linear spring and the model $C(u)=C_0(1-u/g_0)^{-q}$ we prove that it increases with $q$ (Theorem~\ref{thm:law4}).

\paragraph{Traps.} By Earnshaw's theorem \cite{Earnshaw1842}, no electrostatic field can hold a charge in stable equilibrium in empty space. Two kinds of traps avoid this. A particle that is less polarizable than its surroundings is pushed toward a minimum of the field strength (negative dielectrophoresis), and an ion in a fast alternating field feels an average force toward such a minimum (Paul trap). The electrodes can oscillate in step (one phase), or two sets of voltages can be a quarter period apart (two phases). Let $\Phi$ be the complex amplitude of the potential, which is harmonic and, with one phase, can be taken real, and let the ball $B_R$ of radius $R$ around the minimum contain no electrode. In both cases the stiffness matrix of the trap is proportional to $M=\frac12D^2(|\nabla\Phi|^2)(0)$. We prove that
\[
4\pi\operatorname{Tr}M\;\le\;\frac{15}{R^5}\int_{B_R}|\nabla\Phi|^2\,d^3x,
\]
with equality exactly for a pure quadrupole. If the field vanishes at the center, an isotropic trap needs two phases of the driving voltage, because the matrix of a real quadrupole has trace zero, so its eigenvalues cannot all have the same size. At equal field energy in the ball, the best trap with one phase has $3/2$ times the thermal position variance and $5\sqrt2/6\approx1.18$ times the zero-point variance of the best trap with two phases, and half the determinant of its stiffness matrix. The field of a one-phase trap may also be different from zero at the minimum. This does not improve these three quantities, but it can raise the stiffness in the weakest direction, by up to $22.7$ percent. These optimal values refer to ideal fields in the ball. Our computed examples with electrodes of finite size, where the energy outside the ball counts as well, are far from optimal: the sum of their stiffnesses is less than $9$ percent of the ceiling (Theorem~\ref{thm:law5} and Table~\ref{tab:law5-cages}).

\paragraph{Method.} In all five parts the main object is the Dirichlet energy of a harmonic function. For Theorem~\ref{thm:law1} we keep the conductor in place and move the plane instead. The second derivative of $C$ is then twice the Dirichlet integral of another harmonic function, and \eqref{eq:intro-concave} follows from the Cauchy--Schwarz inequality. Theorem~\ref{thm:law2} combines a Schur complement with the min-max principle, Theorem~\ref{thm:law3} uses the formula for the electrostatic force on a moving surface, and Theorem~\ref{thm:law4} follows from the energy balance and \eqref{eq:intro-concave}. For Theorem~\ref{thm:law5} we expand $\Phi$ in harmonic polynomials, which are orthogonal in the ball.

Section~\ref{sec:notation} fixes the setting. Sections~\ref{sec:law1} to~\ref{sec:law5} state the results, and Section~\ref{sec:scope} discusses their scope and four open questions. Appendix~\ref{app:proofs} contains the proofs. Appendix~\ref{sec:numerics} reports numerical computations and compares the bounds with published data. These data are not a test of the theorems, because the devices do not satisfy all hypotheses. Appendix~\ref{app:summary} lists all bounds with their conditions in one table.

\subsection{Earlier work}
\label{sec:earlier}

\emph{Pull-in.} Nathanson et al.\ \cite{Nathanson1967} found the travel of one third of the gap for parallel plates, and Nemirovsky and Bochobza-Degani \cite{NemirovskyBochobzaDegani2001} gave a general method for actuators with one degree of freedom. For thin gaps, the partial differential equation $-\Delta u=\lambda f(x)/(1-u)^2$ and its fourth-order versions are well understood \cite{GhoussoubGuo2007,CowanEspositoGhoussoub2010,EspositoGhoussoubGuo2010}. Lauren\c{c}ot and Walker \cite{LaurencotWalker2013,LaurencotWalker2016,LaurencotWalker2017} studied the coupled problem without the thin-gap approximation. They proved existence and stability at small voltage, nonexistence at large voltage for a radial model of a disc, and convergence for narrow gaps. The present paper does not solve such equations. It bounds the capacitance, the energy, and the voltage at equilibria.

\emph{Circuits.} Bochobza-Degani, Elata, and Nemirovsky \cite{BochobzaDegani2003} derived the rank-one correction of the stiffness under charge control for finitely many degrees of freedom. Partenskii and Jordan \cite{PartenskiiJordan2005} found the factor $k\coth(kh/2)$ for undulations of a charged membrane capacitor. We extend the first to several electrodes, general convex circuits, and Hilbert spaces, and put the second into the stability problem of elastic plates and membranes.

\emph{Work and dynamics.} For elastomers in uniform fields, limits of the energy per cycle, including triangular cycles with a storage capacitor, are due to Koh, Zhao, and Suo \cite{KohZhaoSuo2009} and to Rosset and Anderson \cite{RossetAnderson2022}; see also \cite{ZhaoSuo2007,Suo2010}. Elata and Bamberger \cite{ElataBamberger2006} derived energy bounds for dynamic pull-in with several degrees of freedom and several voltage sources, and Skrzypacz et al.\ \cite{Skrzypacz2025} thresholds for singular power-law forces. For parallel plates with an additional Casimir force, Akintsov et al.\ \cite{Akintsov2026} prove that the threshold from rest lies between two curves in closed form and does not decrease with the damping.

\emph{Traps.} For dielectrophoretic traps see \cite{Jones1995,Ramos1998,Voldman2001,RosenthalVoldman2005,Voldman2006,Shee2025}, and for radio-frequency traps \cite{Paul1990,Nguyen2025}. Zlabek et al.\ \cite{Zlabek2025} determine fundamental bounds for negative dielectrophoresis by quadratically constrained quadratic programming. The same method gives bounds for magnetic traps with a bias field \cite{Liska2022} and for optical traps \cite{Zlabek2026}. Here we derive bounds in closed form that apply to dielectrophoretic and Paul traps alike, and we compare one phase with two, with and without a field at the minimum. The last part of Theorem~\ref{thm:law5}, on particles of finite size, specializes classical results on coated spheres \cite{Milton2002} and on monotonicity in the conductivity \cite{Brander2018}.

During the preparation and submission of this manuscript, we learned that Stamatis Pouliasis \cite{Pouliasis2021} had also proved a concavity theorem for the reciprocal of the capacitance. Our proof was found independently, and it leads to a limit that Pouliasis does not have: no voltage-driven rigid electrode on a linear spring approaching a grounded plane, whatever its shape, can stably gain 50 percent capacitance. Pouliasis proves concavity for smooth bounded condensers whose outer boundary moves through the level sets of a subharmonic function. That theorem covers a boundary of nonnegative mean curvature (curved like the inside of a sphere, seen from the gap) that moves with constant normal speed. In the limit of large balls it also gives concavity, but not strict concavity, when a smooth conductor moves toward a plane. New here are the strict inequality and its direct proof in the half-space for every bounded Lipschitz conductor, the inequality at one instant for a boundary of nonnegative mean curvature that moves along its normal with non-uniform speed (Theorem~\ref{thm:law1}(c)(ii)), the counterexamples, and all consequences for stability, energy, and voltage.

\section{Setting and notation}
\label{sec:notation}

To make every theorem statement self-contained, we fix the main notation here (keeping geometric length $L$ distinct from the sensitivity operator $\cL$, and voltage vector $\vV$ distinct from the shape velocity field $\vxi$). Let $\Omega_0 \subset \R^3$ be an open connected dielectric region (either bounded, or the exterior of bounded conductors in $\R^3$ or a half-space with finite capacity; for any hollow conductor, $\Omega_0$ denotes the unbounded exterior component, equivalently filling equipotential cavities) having piecewise Lipschitz boundary $\partial\Omega_0 = \Gamma_0 \sqcup \Gamma_{\mathrm{act}} \sqcup \Gamma_{\mathrm{ins}}$, where $\Gamma_0$ is a grounded reference conductor (of positive Newtonian capacity on bounded $\Omega_0$, or possibly empty---grounded at infinity in $\mathcal{D}^{1,2}(\Omega)$---on exterior $\R^3$ domains), $\Gamma_{\mathrm{act}} = \bigsqcup_{i=1}^N \Gamma_i$ consists of $N \ge 1$ disjoint closed active conductors of positive Newtonian capacity (abbreviated $\Gamma_1$ when $N=1$), and $\Gamma_{\mathrm{ins}}$ is an optional insulating Neumann boundary ($\partial_n\phi = 0$). Throughout Sections~\ref{sec:law1}--\ref{sec:law4}, $\eps > 0$ denotes a uniform dielectric permittivity in the gap region $\Omega(\vu)$.

Let $\mathcal{D}^{1,2}(\Omega)$ denote the homogeneous Beppo-Levi energy space on $\Omega$ (coinciding with $H^1(\Omega)$ modulo constants when $\Omega$ is bounded---fixed uniquely by $\psi|_{\Gamma_0}=0$ on $\mathcal{W}_0(\Omega)$ and in \eqref{eq:cap-def}---and the completion of $C_c^\infty(\overline{\Omega})$ under $\|\nabla w\|_{L^2(\Omega)}$ when $\Omega$ is an unbounded exterior or half-space domain), and define the homogeneous Dirichlet-part energy space
\[
\mathcal{W}_0(\Omega) := \{w \in \mathcal{D}^{1,2}(\Omega) : w|_{\Gamma_0 \cup \Gamma_{\mathrm{act}}} = 0\},
\]
which leaves traces on $\Gamma_{\mathrm{ins}}$ free so weak Euler--Lagrange equations enforce natural Neumann conditions on $\Gamma_{\mathrm{ins}}$.

Let $\cV$ be a real Hilbert space of elastic displacements and $\cU_{\mathrm{ad}} \subset \cV$ the open admissible set of displacements $\vu$ for which the deformed boundaries $\Gamma_i(\vu) = \{\vx + \vu(\vx) : \vx \in \Gamma_i\}$ remain mutually disjoint and separated from $\Gamma_0$, bounding the deformed dielectric domain $\Omega(\vu)$. For $N=1$, the unit-voltage harmonic potential $\phi_1[\vu] \in \mathcal{D}^{1,2}(\Omega(\vu))$ uniquely minimizes the Dirichlet energy, defining the exact three-dimensional electrostatic capacitance:
\begin{equation}
\label{eq:cap-def}
C[\vu] := \inf_{\substack{\psi \in \mathcal{D}^{1,2}(\Omega(\vu)) \\ \psi|_{\Gamma_0}=0,\; \psi|_{\Gamma_1(\vu)}=1}} \int_{\Omega(\vu)} \eps |\nabla\psi|^2 \, d^3x = \int_{\Omega(\vu)} \eps |\nabla\phi_1[\vu]|^2 \, d^3x.
\end{equation}
For $N \ge 1$ electrodes at voltages $\vV = (V_1,\dots,V_N)^T \in \R^N$ and charges $\vQ = \mC[\vu]\vV$, the symmetric positive-definite Maxwell capacitance matrix $\mC[\vu] \in \R^{N\times N}$ satisfies $\frac{1}{2}\vV^T \mC[\vu]\vV = \inf_{\psi|_{\Gamma_0}=0,\,\psi|_{\Gamma_i(\vu)}=V_i} \frac{1}{2}\int_{\Omega(\vu)} \eps |\nabla\psi|^2\,d^3x$.

On any $C^{2,1}$ portion of $\Gamma_1(\vu)$ (separated from $\Gamma_0$ and $\Gamma_{\mathrm{ins}}$, or meeting a single flat symmetry hyperplane $\Gamma_{\mathrm{ins}} \subset P$ orthogonally), we orient the unit normal $\vn$ \emph{outward from $\Omega(\vu)$} (pointing into the deformable conductor), set $E_1 := \partial_n \phi_1[\vu] = |\nabla\phi_1[\vu]| \ge 0$ on $\Gamma_1(\vu)$, let $H := \divg_{\Gamma_1}\vn$ denote the additive mean curvature (so $H > 0$ when $\Omega$ is locally convex at $\Gamma_1$, i.e., $\Gamma_1$ is concave into the gap, whereas $H < 0$ when the conductor bulges convexly into $\Omega$, e.g., $H = -2/R$ on the outer surface of a sphere of radius $R$), and let $\II := \nabla_{\Gamma_1}\vn$ denote the shape operator on $T\Gamma_1$. The Dirichlet-to-Neumann (DtN) operator $\Lambda_{\Omega(\vu)} : H^{1/2}(\Gamma_1(\vu)) \to H^{-1/2}(\Gamma_1(\vu))$ is defined by
\begin{equation}
\label{eq:dtn-def}
\langle \Lambda_{\Omega(\vu)} f, g \rangle := \int_{\Omega(\vu)} \eps \nabla w_f \cdot \nabla w_g \, d^3x,
\end{equation}
where $\Delta w_f = 0$ in $\Omega(\vu)$, $w_f|_{\Gamma_1(\vu)} = f$, $w_f|_{\Gamma_0} = 0$, and $\partial_n w_f|_{\Gamma_{\mathrm{ins}}} = 0$.

The elastic strain energy $U_{\mathrm{el}} : \cV \to [0,\infty)$ is strictly convex, coercive, $C^1$ on $\cV$ with $U_{\mathrm{el}}[0]=0$ and $D U_{\mathrm{el}}[0]=0$, and $C^2$ at every nonzero equilibrium $\vu_*$ under consideration (and $C^2$ on all of $\cV$ whenever $p \ge 2$ or second variations at $0$ are invoked; for $1 < p < 2$, $C^2$ regularity at nonzero equilibria is an explicit hypothesis rather than a consequence of homogeneity, as e.g.\ $|x|^{3/2}+|y|^{3/2}$ fails to be $C^2$ at $(1,0)$). At fixed voltage $V$ (or vector $\vV$), the total electro-elastic potential energy and electrostatic co-energy are
\begin{equation}
\label{eq:energy-def}
\cE_V[\vu] := U_{\mathrm{el}}[\vu] - U_E[\vu], \qquad U_E[\vu] := \frac{1}{2} V^2 C[\vu] \quad \Big(\text{or } \frac{1}{2}\vV^T \mC[\vu]\vV\Big).
\end{equation}
To keep static and dynamic thresholds unambiguous, we distinguish four voltages throughout: $V_{\mathrm{PI}}$ (first static fold along the principal stable branch from $0$), $V_{\max} := \sup_{u\in(0,g_0)} V_{\mathrm{eq}}(u)$ (global static equilibrium ceiling for one degree of freedom, abbreviated 1 DOF, where $V_{\mathrm{eq}}(u)^2 := 2U_{\mathrm{el}}'(u)/C'(u)$), $V_{\mathrm{dyn}}$ (energetic escape-opening voltage at which the initial-energy sublevel $\cS_V$, defined in Theorem~\ref{thm:law4}, fails to stay bounded in $\cV$ and bounded away from contact), and $V_{\mathrm{dyn}}^{\mathrm{traj}}(\cD)$ (actual dynamic trajectory pull-in voltage from rest under passive damping $\cD$). For 1 DOF we write $C_0 := C(0)$ and $C'_0 := C'(0)$, and $\cH_V(u) := U_{\mathrm{el}}''(u)-\frac12V^2C''(u)$ is the tangent stiffness. The index PI marks values at the static fold, so $C_{\mathrm{PI}} = C(u_{\mathrm{PI}})$, and $C_* := C[\vu_*]$. Table~\ref{tab:summary} in Appendix~\ref{app:summary} lists the bounds of Sections~\ref{sec:law1}--\ref{sec:law5} with their conditions.

\section{Static pull-in (Law 1)}
\label{sec:law1}

This section contains the concavity of $1/C$ and its consequences for pull-in. Part~(a) of the theorem gives the first two derivatives of the capacitance when the conductor is deformed. Part~(b) says what stability means for springs of degree~$p$. Part~(c) contains the concavity, first for a rigid conductor that moves toward a plane and then for a boundary of nonnegative mean curvature that moves along its normal, and the ceilings that follow from it. Part~(d) treats a sphere near a plane, where the travel approaches one half of the gap on a linear spring, and coaxial cylinders, where it fails. The proof is in Appendix~\ref{app:proof1}.

We use the following notation. In part~(a), $\Omega_t := T_t(\Omega(\vu))$. In part~(c), $C_{\mathrm{normal}}(u)$ is the capacitance after a shift by $u$ toward the plane, $h$ is the normal speed of a moving boundary $\mathbf{X}(\cdot,s)$, and $\mathbf{a} := \partial_s^2\mathbf{X}$. The spring constants $k_2$ and $k_4$ belong to $U_{\mathrm{el}}(u)=\frac12k_2u^2+\frac14k_4u^4$, $F(u):=U_{\mathrm{el}}'(u)$ is the spring force, and $\alpha:=C_0'/C_0$. A \emph{parallel-plate cell} is the gap between parallel plates of area $A$ with insulating side walls, so $C(u)=\eps A/(g_0-u)$. In the limit $L/g_0\to\infty$, $L$ is the side of a square plate of fixed thickness. In part~(d), $d_0$ is the distance of the center of the sphere from the plane, $g_{\mathrm{PI}}$ is the gap at pull-in, and $a_0$ and $a_{\mathrm{PI}}$ are the radii of the inner cylinder at the start and at pull-in.

\begin{theorem}[3D Hadamard--DtN Stability, Global $1/C$-Concavity, Degree-$p$ Ceilings, and Curvature Obstruction]
\label{thm:law1}
Let $\Omega_0 \subset \R^3$ be a Lipschitz dielectric domain with uniform gap permittivity $\eps > 0$, and let $U_{\mathrm{el}} : \cV \to [0,\infty)$ satisfy the standing convexity and regularity assumptions of Section~\ref{sec:notation}.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \textbf{Exact Lipschitz Volume-Diffeomorphism and Smooth Hadamard--DtN Second Variations.}
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
\item \emph{(Lipschitz domains, including $90^\circ$ corners and edges):} Let $\vxi \in W^{1,\infty}(\R^3;\R^3)$ be a globally Lipschitz vector field (or globally Lipschitz extension to $\R^3$) vanishing on $\Gamma_0$ with $|t|\,\mathrm{Lip}_{\R^3}(\vxi) < 1$ (guaranteeing $T_t(\vx) = \vx + t\vxi(\vx)$ is a global bi-Lipschitz homeomorphism of $\R^3$ so opposite faces of a nonconvex obstacle cannot collide), satisfying one of two admissible insulating-boundary conditions for all small $|t|$: (1) $T_t(\Gamma_{\mathrm{ins}}) = \Gamma_{\mathrm{ins}}$ identically (e.g., $\vxi \equiv 0$ on $\Gamma_{\mathrm{ins}}$, or $\Gamma_{\mathrm{ins}}$ is a flat insulating/symmetry plane with $\vxi\cdot\vn = 0$ on all of $\Gamma_{\mathrm{ins}}$ and either $\Gamma_{\mathrm{ins}}$ is an entire hyperplane or $\vxi = 0$ on the relative boundary $\partial\Gamma_{\mathrm{ins}}$); or (2) $\Gamma_{\mathrm{ins}}$ is a finite union of bounded flat wall segments meeting a moving flat electrode orthogonally (as in a rectangular parallel-plate cell, whose exact capacitance is also directly solvable in closed form without invoking the single-reflection-hyperplane hypothesis of part~(a)(ii)(2)) with $\vxi\cdot\vn = 0$ on all of $\Gamma_{\mathrm{ins}}$, so $T_t$ stretches $\Gamma_{\mathrm{ins}}(t) = T_t(\Gamma_{\mathrm{ins}})$ tangentially within the same flat wall planes. Then $t \mapsto C(t) := C[\Omega_t]$ is $C^\infty$ near $t=0$ with
\begin{align}
\label{eq:vol-C1}
C'[\vu](\vxi) &= \int_{\Omega(\vu)} \eps \langle A_1 \nabla\phi_1, \nabla\phi_1 \rangle \, d^3x, \\
\label{eq:vol-C2}
C''[\vu](\vxi,\vxi) &= \int_{\Omega(\vu)} \eps \langle A_2 \nabla\phi_1, \nabla\phi_1 \rangle \, d^3x - 2 \int_{\Omega(\vu)} \eps |\nabla\dot{\phi}|^2 \, d^3x,
\end{align}
where $A_1 = (\divg\vxi)I - D\vxi - D\vxi^T$, $A_2 = ((\divg\vxi)^2 - \Tr((D\vxi)^2))I - 2(\divg\vxi)(D\vxi + D\vxi^T) + 2((D\vxi)^2 + (D\vxi^T)^2 + D\vxi\,D\vxi^T)$, and $\dot{\phi} \in \mathcal{W}_0(\Omega(\vu))$ is the unique weak solution in the Dirichlet-part energy space $\mathcal{W}_0(\Omega(\vu))$ of $\int_{\Omega(\vu)} \eps \nabla\dot{\phi}\cdot\nabla\eta\,d^3x = -\int_{\Omega(\vu)} \eps\langle A_1\nabla\phi_1,\nabla\eta\rangle\,d^3x$ for all $\eta \in \mathcal{W}_0(\Omega(\vu))$.
\item \emph{(Smooth $C^{2,1}$ boundary $\Gamma_1(\vu)$):} Suppose $\Gamma_1(\vu)$ is bounded and $C^{2,1}$, $\vxi \in W^{1,\infty}(\R^3;\R^3)$ is $C^{2,1}$ near $\Gamma_1(\vu)$ with $\vxi|_{\Gamma_0}=0$, and either: (1) $\Gamma_1(\vu)$ is separated from $\Gamma_0$ and $\Gamma_{\mathrm{ins}}$ with $T_t(\Gamma_{\mathrm{ins}})=\Gamma_{\mathrm{ins}}$; or (2) (\emph{single flat symmetry hyperplane}) $\Omega(\vu)$ lies strictly on one side of a single flat hyperplane $P$ (with reflection $R_P$ and unit normal $\vn_P$) and $\Gamma_{\mathrm{ins}} \subset P$ is open in $P$, the doubled open domain $\widetilde{\Omega}(\vu) := \Omega(\vu) \cup \Gamma_{\mathrm{ins}} \cup R_P(\Omega(\vu))$ has pure-Dirichlet boundary $\partial\widetilde{\Omega}(\vu) = \widetilde{\Gamma}_0 \sqcup \widetilde{\Gamma}_1(\vu)$ where $\widetilde{\Gamma}_1(\vu) := \Gamma_1(\vu) \cup R_P(\Gamma_1(\vu))$ is bounded, $C^{2,1}$, and separated from $\widetilde{\Gamma}_0 := \Gamma_0 \cup R_P(\Gamma_0)$ (so $\Gamma_1(\vu)$ meets $P$ orthogonally), $\vxi\cdot\vn_P = 0$ on $P$ (ensuring global half-space invariance $T_t(\Omega(\vu))=\Omega_t$ and the same-constant global Lipschitz reflection-equivariant extension $\widetilde{\vxi}(R_P\vx) := DR_P\,\vxi(\vx)$ on $\R^3$ (where $DR_P$ is the linear part of $R_P$)), and $\widetilde{\vxi}$ is $C^{2,1}$ on an $R_P$-symmetric neighborhood of $\widetilde{\Gamma}_1(\vu)$ (equivalently $\vxi\cdot\vn_P = \partial_{n_P}^2(\vxi\cdot\vn_P) = 0$ and $\partial_{n_P}\vxi_\parallel = 0$ on $P$ near $\Gamma_1(\vu)\cap P$, so the reflected flow $\widetilde{T}_t = I + t\widetilde{\vxi}$ is $C^{2,1}$ near $\widetilde{\Gamma}_1(\vu)$ and preserves the orthogonal contact angle for all small $|t|$). Writing $\vv = \vxi|_{\Gamma_1} = v_n \vn + \vv_\tau$, \eqref{eq:vol-C1}--\eqref{eq:vol-C2} reduce identically to
\begin{align}
\label{eq:had-C1}
C'[\vu](\vv) &= -\int_{\Gamma_1(\vu)} \eps E_1^2 v_n \, dS, \\
\label{eq:had-C2}
C''[\vu](\vv,\vv) &= 2\langle \Lambda_{\Omega(\vu)}(E_1 v_n), E_1 v_n \rangle + \int_{\Gamma_1(\vu)} \eps E_1^2 \Big(H v_n^2 + 2(\nabla_{\Gamma_1} v_n)\cdot \vv_\tau - \II(\vv_\tau, \vv_\tau)\Big)\, dS.
\end{align}
\end{enumerate}

\item \textbf{Universal Degree-$p$ Nonlinear Stability Inequality.}
Suppose at a nonzero equilibrium $\vu_* \neq 0$ (where $U_{\mathrm{el}}$ is $C^2$ per Section~\ref{sec:notation}) $U_{\mathrm{el}}$ satisfies the degree-$p$ radial convexity bound ($p > 1$)
\begin{equation}
\label{eq:deg-p-cond}
D^2 U_{\mathrm{el}}[\vu_*](\vu_*,\vu_*) \le (p - 1)\, D U_{\mathrm{el}}[\vu_*](\vu_*)
\end{equation}
(for every positive linear combination of convex homogeneous elastic energies of degrees $1 < p_1 < \dots < p_m = p$, the 1D radial second-derivative bound $\frac{d^2}{ds^2} U_{\mathrm{el}}[s\vu]\big|_{s=1} \le (p - 1)\frac{d}{ds} U_{\mathrm{el}}[s\vu]\big|_{s=1}$ holds along every nonzero ray, coinciding with \eqref{eq:deg-p-cond} wherever the Fr\'echet Hessian $D^2 U_{\mathrm{el}}[\vu_*]$ exists, including $p=2$ linear elasticity and $p=4$ reduced stretching-dominated von K\'arm\'an or graphene membrane models satisfying the stated convexity and regularity assumptions). Then at every \emph{second-order-stable} nonzero equilibrium $\vu_* \neq 0$ of $\cE_V$---meaning $D\cE_V[\vu_*]=0$ and positive-semidefinite second variation $D^2\cE_V[\vu_*]\succeq 0$ (the necessary second-order condition for local minimality, which also includes marginal turning points and does not by itself imply strict local minimality)---with $V\neq 0$,
\begin{equation}
\label{eq:stab-mult}
C'[\vu_*](\vu_*) > 0, \qquad C''[\vu_*](\vu_*,\vu_*) \le (p - 1)\, C'[\vu_*](\vu_*), \qquad \frac{C''[\vu_*](\vu_*,\vu_*)}{C'[\vu_*](\vu_*)} \le p - 1.
\end{equation}

\item \textbf{Global $1/C$-Concavity via Flat-Plane Frame Shift and Sharp Degree-$p$ Pull-In Ceilings.}
Pouliasis \cite{Pouliasis2021} proved concavity of the condenser energy ($1/C$) for smooth bounded condensers whose outer boundaries are level sets of a $C^2$ subharmonic function $w$ ($\Delta w \ge 0$). This covers uniform $H \ge 0$ parallel offsets ($w =$ signed distance, $\Delta w = H$) and implies non-strict half-space translation concavity in the expanding-ball limit. We establish two direct three-dimensional formulations (including strict concavity on the unobstructed half-space and general instantaneous normal variations not tied to a global subharmonic foliation):
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
\item \emph{Arbitrary bounded Lipschitz 3D rigid conductor in an unobstructed homogeneous half-space ($\Gamma_{\mathrm{ins}} = \emptyset$; no curvature restriction on $\mathcal{B}_1$):} Let $\mathcal{B}_1 \subset \{z > 0\}$ be \emph{any} bounded Lipschitz 3D conductor (possibly disconnected) at initial clearance $g_0 = \inf_{\mathcal{B}_1} z > 0$, translating rigidly along $-\mathbf{e}_z$ toward $\Gamma_0 = \{z = 0\}$ in the unobstructed homogeneous half-space $\Omega(u) := \{z > 0\}\setminus\overline{\mathcal{B}_1(u)}$ ($\Gamma_{\mathrm{ins}} = \emptyset$, $\mathcal{B}_1(u) = \mathcal{B}_1 - u\mathbf{e}_z$, $u \in [0,g_0)$, taking the unbounded exterior component if $\mathcal{B}_1$ is hollow, equivalently filling equipotential cavities). Then
\begin{equation}
\label{eq:invC-conc}
C''(u) \ge \frac{2 (C'(u))^2}{C(u)} \iff \frac{d^2}{du^2}\!\left(\frac{1}{C(u)}\right) \le 0 \qquad \forall u \in [0, g_0)
\end{equation}
(strictly $< 0$ for every bounded $\mathcal{B}_1$ in the unobstructed half-space; by horizontal translation invariance of $\{z = 0\}$, any oblique straight translation $\mathcal{B}_1(s) = \mathcal{B}_1 + s\mathbf{d}$ with nonzero normal component $d_z \neq 0$ satisfies $C(\mathcal{B}_1 + s\mathbf{d}) = C_{\mathrm{normal}}(-s d_z)$ and hence obeys strict $(1/C)''(s) < 0$, whereas purely horizontal translation $d_z = 0$ leaves $C$ constant and admits no nonzero equilibrium by part~(b)).
\item \emph{Instantaneous and zero-normal-acceleration normal-flow concavity for $C^{3,1}$ $H \ge 0$ electrodes:} Let $\Gamma_1$ have $H \ge 0$ and satisfy either: (1) $\Gamma_1$ is bounded, $C^{3,1}$, and separated from $\Gamma_0$ and $\Gamma_{\mathrm{ins}}$ (with $\Gamma_0, \Gamma_{\mathrm{ins}}$ genuinely fixed) with $v_n \in C^{2,1}(\Gamma_1)$; or (2) $\Omega(\vu)$ lies strictly on one side of a single flat symmetry hyperplane $P \supset \Gamma_{\mathrm{ins}}$ as in part~(a)(ii)(2) with the \emph{reflected} active boundary $\widetilde{\Gamma}_1$ bounded, $C^{3,1}$, and separated from $\widetilde{\Gamma}_0$, and the even extension $\widetilde{v}_n(R_P\vx) := v_n(\vx)$ belonging to $C^{2,1}(\widetilde{\Gamma}_1)$ (automatic for uniform offsets $h = \text{const}$; requiring $C^{3,1}$ on the reflected surface $\widetilde{\Gamma}_1$, rather than only $C^{2,1}$, ensures $\widetilde{\vn} \in C^{2,1}$ is $R_P$-equivariant and excludes one-sided caps such as $z = 1 - |x|^3$ whose constant-speed normal velocity is only $C^{1,1}$). For every such purely normal variation $\vv = v_n \vn$ ($\vv_\tau = 0$), instantaneously $C''(\vv,\vv) \ge 2(C'(\vv))^2/C$ (i.e., $(1/C)''(0) \le 0$). Along any smooth constant-speed normal flow $\partial_s \mathbf{X}(p,s) = h(p,s)\vn_s$ with zero Lagrangian normal acceleration ($\frac{Dh}{Ds} := \partial_s h(p,s)\big|_p = 0$, hence $\mathbf{a}\cdot\vn_s = 0$, e.g., uniform parallel-surface offset $h = \text{const}$, cf.\ \cite{Pouliasis2021}) maintaining these $C^{3,1}$ boundary/reflection conditions and $H(\Gamma_1(s)) \ge 0$ on $s \in [0,1]$ (automatic for non-focal, contact-separated gap-closing uniform offsets $h \le 0$ since $dH/ds = -h|\II|^2 \ge 0$), $s \mapsto 1/C(\Omega_s)$ is concave on $[0,1]$ (distinct in general from concavity along a linear radial displacement ray $s \mapsto s\vu_*$, coinciding when the ray is itself a constant-speed normal flow).
\end{enumerate}
Consequently, at every second-order-stable nonzero equilibrium $\vu_* \neq 0$ (where $D\cE_V[\vu_*]=0$ and $D^2\cE_V[\vu_*]\succeq 0$) satisfying \eqref{eq:deg-p-cond} along the \emph{linear displacement ray} $s \mapsto s\vu_*$ ($s \in [0,1]$) where $s \mapsto 1/C[s\vu_*]$ is concave on $[0,1]$ (automatic in (i) for rigid linear translation in an unobstructed homogeneous half-space above a flat plane, and in (ii) for uniform $H \ge 0$ parallel-surface offsets when the offset ray is linear):
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em]
\item \emph{Capacitance ceilings (from \eqref{eq:deg-p-cond} and ray concavity, without homogeneity, including positive-coefficient polynomial stiffening):}
\begin{equation}
\label{eq:cap-ceil}
2\,C'[\vu_*](\vu_*) \le (p-1)\,C[\vu_*], \qquad \frac{C[\vu_*]}{C[0]} \le \frac{p+1}{2} \quad \Big(p=2:\; \frac{3}{2};\quad p=4:\; \frac{5}{2}\Big).
\end{equation}
In case~(i) both inequalities are strict, because $1/C$ is strictly concave.
\item \emph{Energy-storage partition ceilings (additionally requiring exact degree-$p$ homogeneity):} If $U_{\mathrm{el}}$ is homogeneous of degree $p$,
\begin{equation}
\label{eq:energy-ceil}
\frac{U_{\mathrm{el}}[\vu_*]}{U_E[\vu_*]} \le \frac{p-1}{2p}, \qquad \frac{U_{\mathrm{el}}[\vu_*]}{U_{\mathrm{el}}[\vu_*] + U_E[\vu_*]} \le \frac{p-1}{3p-1} \quad \Big(p=2:\; \frac{1}{4},\;\frac{1}{5};\quad p=4:\; \frac{3}{8},\;\frac{3}{11}\Big).
\end{equation}
For mixed quadratic-plus-quartic von K\'arm\'an elasticity ($U_{\mathrm{el}} = U_2 + U_4$ with $a_2 := D U_2[\vu_*](\vu_*) = 2 U_2[\vu_*] \ge 0$, $a_4 := D U_4[\vu_*](\vu_*) = 4 U_4[\vu_*] \ge 0$, $a_2 + a_4 > 0$, so $U_{\mathrm{el}}[\vu_*] = \frac{1}{2}a_2 + \frac{1}{4}a_4$), $C[\vu_*]/C[0] \le 5/2$ still holds by \eqref{eq:cap-ceil}, while $U_{\mathrm{el}}[\vu_*]/U_E[\vu_*] \le 25/64$ (attained on a parallel-plate cell at $x = a_2/(a_2+a_4) = 1/4$, where marginal stability $\frac{2u_*}{g_0-u_*} = 3 - 2x = \frac{5}{2}$ gives the \emph{distinct} unique first fold $u_*/g_0 = 5/9$, $C_*/C_0 = 9/4$---achieved for $k_2 = \frac{25}{243}k_4 g_0^2$---not at the pure quartic fold $3/5, 5/2$).
\item \emph{1-DOF rigid-translation pull-in voltage ceiling and positive-polynomial stiffening no-go:} For 1-DOF gap-closing rigid translation $\mathcal{B}_1(u) = \mathcal{B}_1 - u\mathbf{e}_z$ ($u \in [0,g_0)$, initial clearance $g_0 = \inf_{\mathcal{B}_1} z > 0$, approaching $\Gamma_0 = \{z=0\}$ as in part~(c)(i)) of any bounded Lipschitz 3D conductor in an unobstructed homogeneous half-space ($\Gamma_{\mathrm{ins}} = \emptyset$) with $C_0 = C(0)$, $C'_0 = C'(0) > 0$, and monomial spring $U_{\mathrm{el}}(u) = \frac{1}{p} k u^p$ ($k>0$, $p>1$), every equilibrium voltage $V^2(u) = 2k u^{p-1}/C'(u)$ obeys (with $V_{\mathrm{PI}}^2 \le V_{\max}^2$ whenever the first pull-in turning point exists)
\begin{align}
\label{eq:Vpi-ceil}
V_{\mathrm{PI}}^2 \le V_{\max}^2 := \sup_{u\in(0,g_0)} V^2(u) &\le \frac{8(p-1)^{p-1}}{(p+1)^{p+1}} \frac{k\, C_0^{p-1}}{(C'_0)^p} \\
&\quad \Big(p=2:\; \frac{8}{27}\frac{k C_0}{(C'_0)^2};\quad p=4:\; \frac{216}{3125}\frac{k C_0^3}{(C'_0)^4}\Big). \nonumber
\end{align}
More generally, for any positive-coefficient polynomial spring $U_{\mathrm{el}}(u) = \sum_{j=1}^m \frac{c_j}{p_j} u^{p_j}$ ($c_j > 0$, $1 < p_1 < \dots < p_m$), every second-order-stable equilibrium obeys $C(u_*)/C_0 \le (p_m+1)/2$, and every equilibrium voltage obeys (again with $V_{\mathrm{PI}}^2 \le V_{\max}^2$ whenever the first turning point exists)
\[
V_{\mathrm{PI}}^2 \le V_{\max}^2 \le \sum_{j=1}^m \frac{8(p_j-1)^{p_j-1}}{(p_j+1)^{p_j+1}} \frac{c_j C_0^{p_j-1}}{(C'_0)^{p_j}} < \infty
\]
(so no equilibrium exists for $V > V_{\max}$). Under the explicit contact-divergence hypothesis $C'(u)\to+\infty$ as $u\to g_0^-$ (satisfied e.g.\ by parallel-plate, sphere-plane, and smooth-on-flat contacts), $V^2(u)\to 0^+$ at both endpoints, guaranteeing an interior \emph{pull-in turning point} $u_{\mathrm{PI}}\in(0,g_0)$---a local maximum of $V(u)$ where the equilibrium tangent stiffness vanishes ($\cH_V(u_{\mathrm{PI}})=0$), marking loss of local stability---with $V_{\mathrm{PI}}^2 \le V_{\max}^2 < \infty$: no finite-degree positive-coefficient polynomial stiffening eliminates pull-in. (Multi-term positive polynomials can exhibit a degenerate turning point with $(V^2)''(u_{\mathrm{PI}})=0$, e.g.\ $F(u) = 1029u + 280u^3 + 258u^5 + 161u^9$ at $g_0 = 7/4$ on a parallel plate has $(V^2)'(u) \propto (u-1)^3$ at $u=1$.) For every individual monomial ($m=1, p>1$), the bounds \eqref{eq:cap-ceil}--\eqref{eq:Vpi-ceil} are sharp at the \emph{first} pull-in turning point in the large-aspect-ratio limit $L/g_0\to\infty$ (with exact simultaneous attainment on the parallel-plate cell bounded by vertical insulating walls $\Gamma_{\mathrm{ins}}$ at $u_{\mathrm{PI}}/g_0 = (p-1)/(p+1)$, $C_{\mathrm{PI}}/C_0 = (p+1)/2$). Separately, the mixed $25/64$ energy ceiling in (2) is sharp at the first fold as $L/g_0\to\infty$ for $k_2 = \frac{25}{243}k_4 g_0^2$, converging to the distinct parallel-plate fold $u_{\mathrm{PI}}/g_0 = 5/9$, $C_{\mathrm{PI}}/C_0 = 9/4$. For fixed multi-term positive polynomials ($m\ge 2$, distinct $p_j$), the termwise sum bound is strict because individual maxima occur at distinct $\alpha u = (p_j-1)/(p_j+1)$, approaching the sharp monomial ceilings in each single-term limit.
\end{enumerate}

\item \textbf{Geometric Limiting Cases and Negative-Curvature Obstruction.}
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
\item \emph{Sphere-plane asymptotic $50\%$ linear-elastic travel:} A rigid 3D conducting sphere of radius $a$ at initial gap $g_0 = d_0 - a \ll a$ in an unobstructed homogeneous half-space above a flat ground plane on a monomial spring of degree $p > 1$ exhibits \emph{first}-fold pull-in travel $(g_0 - g_{\mathrm{PI}})/g_0 \to (p-1)/p$ as $g_0/a\to 0^+$. In particular, for linear elasticity ($p=2$), the asymptotic first-fold travel limit is $1/2$ ($50\%$), strictly exceeding Nathanson's $1/3$ (more generally, $(p-1)/p > 1/3$ strictly for $p > 3/2$, equals $1/3$ at $p=3/2$, and lies below $1/3$ for $1 < p < 3/2$), while obeying $C(g_{\mathrm{PI}})/C(g_0) \to 1^+ \le (p+1)/2$ and \eqref{eq:Vpi-ceil}.
\item \emph{Coaxial negative-curvature obstruction ($(1/C)''$, $C''$, and ceiling violation):} For an expanding inner coaxial cylinder ($H = -1/a < 0$) inside grounded outer radius $b > a$, the capacitance per unit length $C(a) = 2\pi\eps/\ln(b/a)$ satisfies $(1/C)''(a) = +\frac{1}{2\pi\eps a^2} > 0$ for every $b/a > 1$, whereas $C''(a) = \frac{2\pi\eps(2 - \ln(b/a))}{a^2(\ln(b/a))^3}$ changes sign at $b/a = e^2 \approx 7.389$ ($C'' > 0$ for $1 < b/a < e^2$, $C'' < 0$ for $b/a > e^2$). Moreover, on a linear spring $U_{\mathrm{el}}(a) = \frac{k}{2}(a-a_0)^2$, the pull-in fold $(2a-a_0)\ln(b/a)=2(a-a_0)$ exceeds the ceilings of part~(c), whose hypotheses it does not satisfy: already at $\ln(b/a_0) = 0.1$, $C(a_{\mathrm{PI}})/C(a_0) = 1.5259 > 3/2$ and $U_{\mathrm{el}}/U_E = 0.2585 > 1/4$ (rising to $1.8544$ and $0.3423$ at $\ln(b/a_0)=1$).
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{remark}[Boundary and Path Necessity in Theorem~\ref{thm:law1}]
\label{rem:law1-necessity}
(1) Requiring only $\vxi\cdot\vn = 0$ on a curved insulating boundary $\Gamma_{\mathrm{ins}}$ fixes $\Gamma_{\mathrm{ins}}$ only to first order: on a spherical insulating patch of radius $R$ with tangential $\vxi\neq 0$, $|\vx + t\vxi| = R + t^2|\vxi|^2/(2R) + O(t^4)$ creates a second-order normal displacement contributing to $C''$ whenever $\nabla_{\Gamma_{\mathrm{ins}}}\phi_1\neq 0$. Likewise, when $\Gamma_1$ meets a flat insulating plane $\Gamma_{\mathrm{ins}}$ orthogonally, omitting reflection symmetry of $\vxi$ across $\Gamma_{\mathrm{ins}}$ (e.g., $\vxi = x\mathbf{e}_z$ on a rectangular cell with $\Gamma_{\mathrm{ins}} = \{x=0\}$ and $\Gamma_1 = \{z=1\}$) tilts the contact angle ($z = 1+tx$), creating a reflected cusp $z = 1+t|x|$ and edge singularity in $\phi'$ even though the weak volume formula \eqref{eq:vol-C1}--\eqref{eq:vol-C2} remains valid.
(2) Non-negative mean curvature $H \ge 0$ alone without $\vv_\tau = 0$ does not imply $(1/C)'' \le 0$: for a spherical outer electrode ($H = +2/R_1 > 0$) enclosing a concentric grounded sphere under an infinitesimal affine rotation $\vv = A\vx$ ($A^T=-A$, $v_n=0$, $\vv_\tau\neq 0$), \eqref{eq:had-C2} gives $C''(\vv,\vv) = -\frac{\eps E_1^2}{R_1}\int_{\Gamma_1}|\vv_\tau|^2\,dS < 0$, hence $(1/C)''(0) > 0$. Likewise, a straight-line non-uniform normal displacement $\vx + s h \vn_0$ with $\nabla_{\Gamma_1}h \neq 0$ acquires $\vv_\tau(s) \neq 0$ for $s > 0$.
(3) Concavity of $1/C$ specifically along the \emph{linear displacement ray} $s \mapsto s\vu_*$ is essential; concavity along a nonlinear reparameterized path to $\vu_*$ is insufficient. For a concentric spherical capacitor (grounded outer radius $4$, inner radius $a = \frac{1}{4}+u$, $4\pi\eps=1$, $C(a) = \frac{4a}{4-a}$, $U_{\mathrm{el}}=\frac{k}{2}u^2$), $u = \frac{3}{4}$ ($a=1$) is strictly stable ($uC''/C' = \frac{1}{2} < 1$) yet attains $C/C_0 = 5 > 3/2$ and $U_{\mathrm{el}}/U_E = \frac{1}{2} > \frac{1}{4}$, even though $1/C(a(s)) = \frac{15}{4} - 3s$ is affine along the nonlinear path $a(s) = 1/(4-3s)$ (along the linear ray, $(1/C)''(u) = +2/a^3 > 0$).
(4) Excluding stationary insulating obstacles ($\Gamma_{\mathrm{ins}} = \emptyset$) in Theorem~\ref{thm:law1}(c)(i) is essential: for a conducting unit ball descending through $(0,0,H+2T), (0,0,H+T), (0,0,H)$ ($H=10^4, T=100$) above $\{z=0\}$ in the presence of a stationary insulating unit ball centered at $(3,0,H)$, setting $F := 4\pi\eps/C$, radial trial potentials and radial Cauchy--Schwarz on rays avoiding the insulating ball give $F_{\mathrm{start}} \ge 1 - (H+2T)^{-1} > 0.999901$, $F_{\mathrm{mid}} \le 2/(1+\sqrt{1-(T^2+9)^{-1}}) < 1.000025$, and $F_{\mathrm{end}} \ge (a^{-1} - (3\cdot 4^4 a^2)^{-1})^{-1} > 1.001203$ ($a = 1-H^{-1}$), yielding $F_{\mathrm{mid}} < 1.000025 < 1.000552 < \frac{1}{2}(F_{\mathrm{start}}+F_{\mathrm{end}})$ and violating concavity of $1/C$.
\end{remark}

\section{Stabilizing circuits (Law 2)}
\label{sec:law2}

A circuit between the voltage source and the electrodes changes the stiffness that the mechanical system feels. Part~(a) of the theorem gives the new stiffness. Part~(b) shows that $N$ electrodes remove at most $N$ unstable modes, and it identifies the directions that gain nothing. Part~(c) compares the exact field in a plane gap with the thin-gap (lubrication) approximation. The proof is in Appendix~\ref{app:proof2}.

The operators $\cH_{\mathrm{net}}$ and $\cH_{\vQ}$, which the preamble of the theorem already mentions, are defined in part~(a). There, $\vV_{\mathrm{sup}}$ is the vector of supply voltages, and $\cL^*$ is the adjoint of $\cL$ with respect to $a_*$. In part~(c), $\mu_V(\vk)$ and $\mu_Q(\vk)$ are the second variations on the mode $v_{\vk}$ at fixed voltage and at fixed charge, divided by $\int v_{\vk}^2\,dA$. The superscripts 3D and lub stand for the exact field and for the thin-gap approximation. BEM is the boundary-element method.

\begin{theorem}[$N$-Electrode Passive-Network Rank-$N$ Interlacing and 3D Nonlocal Slab DtN Destabilization]
\label{thm:law2}
Let $\Omega(\vu) \subset \R^3$ separate a grounded reference $\Gamma_0$ from $N \ge 1$ disjoint active conductors $\Gamma_1,\dots,\Gamma_N$ with Maxwell capacitance matrix $\mC[\vu] \succ 0$, voltages $\vV \in \R^N$, and charges $\vQ = \mC[\vu]\vV$. At an equilibrium $\vu_*$ in a dense configuration core $\cV_0 \subseteq \cV$, let $(\cV, a_*)$ be the real Hilbert space obtained by completing $\cV_0$ under the elastic Hessian inner product $a_*(\vv,\vw) := D^2 U_{\mathrm{el}}[\vu_*](\vv,\vw)$ (assumed strictly positive-definite on $\cV_0$, i.e., $a_*(\vv,\vv) > 0$ for all $\vv \in \cV_0\setminus\{0\}$). Assume that: (i) $\mC$ is $C^2$ Fr\'echet differentiable on a neighborhood of $\vu_*$ in $\cV_0$ (equipped with its own Banach topology); (ii) the sensitivity $(\cL\vv)_i := (\mC'[\vu_*](\vv)\vV)_i$ extends to a bounded linear operator $\cL : (\cV, a_*) \to \R^N$; and (iii) the voltage-controlled second-variation quadratic form
\[
\cH_{\vV}(\vv,\vv) := a_*(\vv,\vv) - \frac{1}{2}\vV^T \mC''[\vu_*](\vv,\vv)\vV
\]
extends from $\cV_0$ to a continuous, lower-bounded symmetric bilinear form on $(\cV, a_*)$ (defining a bounded-below self-adjoint operator on $(\cV, a_*)$). (Concrete realizations where $\cV_0 = \cV$ directly are finite-dimensional Galerkin subspaces and 1D beams $\cV = H^2(I) \hookrightarrow C^1(\bar I)$, where an open $H^2$ non-contact ball fits Theorem~\ref{thm:law1}(a)(i)'s Lipschitz pullback directly; for 2D plates and membranes, $\cV_0 = W^{2,q}(\Gamma_1)$ with $q \ge 3$ \cite[Proposition~2.1]{LaurencotWalker2016} supplies the $C^2$ configuration core dense in the completed elastic Hilbert space $\cV = H^2(\Gamma_1)$ or $H^1(\Gamma_1)$, without claiming $W^{2,q}$ is complete under $a_*$. Moreover, for infinite-dimensional $\cV$, at zero voltage the representing operator in $(\cV, a_*)$ is the identity $I$ with essential spectrum $\{1\}$ (whereas finite-dimensional Galerkin discretizations have empty essential spectrum); accordingly, $\lambda_k(\cH)$ below denotes the $k$-th Rayleigh--Ritz min-max value rather than assuming purely discrete spectrum. Whenever $\cV$ is infinite-dimensional and $\cH_{\vV} - I$ is compact on $(\cV, a_*)$---e.g., for 1D beams and 2D plates/membranes via the compact Sobolev embedding $H^2(\Gamma_1)\hookrightarrow H^{1/2}(\Gamma_1)$ or $H^1(\Gamma_1)\hookrightarrow H^{1/2}(\Gamma_1)$ at a smooth configuration---Weyl's theorem gives $\sigma_{\mathrm{ess}}(\cH_{\vV}) = \sigma_{\mathrm{ess}}(\cH_{\mathrm{net}}) = \sigma_{\mathrm{ess}}(\cH_{\vQ}) = \{1\}$, so every min-max value $\lambda_k < 1$, in particular every unstable or critical mode $\lambda_k \le 0$, is an isolated discrete eigenvalue of finite multiplicity.) Let $\lambda_k(\cH) := \inf_{\dim W = k} \sup_{\vv\in W\setminus\{0\}} \frac{\langle \cH\vv,\vv\rangle}{a_*(\vv,\vv)}$ be the $k$-th Rayleigh--Ritz min-max value on $(\cV, a_*)$ (with the standard extended convention $\lambda_j(\cH) := +\infty$ for $j > \dim\cV$ when $\dim\cV < \infty$).
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \textbf{Exact Passive-Network Schur-Complement Identity.}
Couple the $N$ electrodes to any \emph{instantaneous smooth convex-energy passive external network} with stored energy $U_{\mathrm{ext}} : \R^N \to \R$ having Hessian $\mH_{\mathrm{ext}} := \nabla^2 U_{\mathrm{ext}}(\vQ) \succeq 0$ at equilibrium $\mC[\vu_*]^{-1}\vQ + \nabla U_{\mathrm{ext}}(\vQ) = \vV_{\mathrm{sup}}$ (general dynamical or dissipative passive networks with memory, such as RLC circuits with inductors or resistors, lie outside this static variational model). Eliminating $\vQ(\vu)$ yields the exact reduced mechanical Hessian
\begin{equation}
\label{eq:Hnet}
\cH_{\mathrm{net}} = \cH_{\vV} + \cL^*\Big(\mC^{-1} - \mC^{-1}(\mC^{-1} + \mH_{\mathrm{ext}})^{-1}\mC^{-1}\Big)\cL.
\end{equation}
In particular, a linear series capacitance matrix $\mC_s \succ 0$ ($\mH_{\mathrm{ext}} = \mC_s^{-1}$) yields $\cH_{\mC_s} = \cH_{\vV} + \cL^*(\mC + \mC_s)^{-1}\cL$, and pure charge control ($\mC_s \to 0^+$) yields $\cH_{\vQ} = \cH_{\vV} + \cL^*\mC^{-1} \cL$.

\item \textbf{Infinite-Dimensional Rank-$N$ Interlacing and Symmetry-Breaking No-Go.}
For every instantaneous convex passive network ($\mH_{\mathrm{ext}} \succeq 0$), $\cH_{\vV} \preceq \cH_{\mathrm{net}} \preceq \cH_{\vQ}$ with $\operatorname{rank}(\cL^*\mC^{-1}\cL) \le N$, implying for every $k \ge 1$ (equivalently $1 \le k \le \dim\cV - N$ in finite dimensions, or all $k \ge 1$ under the extended convention $\lambda_j = +\infty$ for $j > \dim\cV$):
\begin{equation}
\label{eq:interlace}
\lambda_k(\cH_{\vV}) \le \lambda_k(\cH_{\mathrm{net}}) \le \lambda_k(\cH_{\vQ}) \le \lambda_{k+N}(\cH_{\vV}).
\end{equation}
In particular, the negative Morse index $n_-(\cH) := \dim\operatorname{ran}\mathbf{1}_{(-\infty,0)}(\cH)$ satisfies $n_-(\cH_{\mathrm{net}}) \ge n_-(\cH_{\vQ}) \ge n_-(\cH_{\vV}) - N$, so whenever $\lambda_{N+1}(\cH_{\vV}) < 0$ no instantaneous convex passive $N$-port network can stabilize $\vu_*$. Writing $M_{\mathrm{net}} := \mC^{-1} - \mC^{-1}(\mC^{-1}+\mH_{\mathrm{ext}})^{-1}\mC^{-1} = \mC^{-1}(\mC^{-1}+\mH_{\mathrm{ext}})^{-1}\mH_{\mathrm{ext}} \succeq 0$, invertibility of $\mC^{-1}(\mC^{-1}+\mH_{\mathrm{ext}})^{-1}$ implies $\ker(M_{\mathrm{net}}) = \ker(\mH_{\mathrm{ext}})$. Hence a direction $\vv\in\cV$ receives identically zero directional stiffness increment ($\cH_{\mathrm{net}}(\vv,\vv)=\cH_{\vV}(\vv,\vv)$) \emph{if and only if} $\cL\vv \in \ker(\mH_{\mathrm{ext}})$, reducing to $\cL\vv = 0$ under pure charge control or strictly positive-definite $\mH_{\mathrm{ext}}\succ 0$. In particular, for a \emph{single symmetric electrode ($N=1$)} under a continuous $\Z_2$ symmetry $R \in \mathcal{B}(\cV)$ ($R^2 = I$) preserving the core $\cV_0$ and fixing the equilibrium ($R\vu_* = \vu_*$) with $C[R\vu] = C[\vu]$ near $\vu_*$ in $\cV_0$, every odd mode $\vv_{\mathrm{odd}} \in \cV_{\mathrm{odd}} := \{\vv \in \cV : R\vv = -\vv\}$ satisfies $\cL\vv_{\mathrm{odd}} = 0$ and receives zero directional stiffness increment under every passive network; by contrast, for $N = 2$ equally biased ($V_1 = V_2$) electrodes under a continuous $\Z_2$ symmetry $R \in \mathcal{B}(\cV)$ preserving $\cV_0$ with $R\vu_* = \vu_*$ and electrode-permutation equivariance $\mC[R\vu] = P_{12}\mC[\vu]P_{12}$ near $\vu_*$ in $\cV_0$ (where $P_{12} = \bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$, realized e.g.\ by disjoint finite-gap electrodes exchanged by a reflection preserving $\Omega(\vu_*)$, $\Gamma_0$, and $\Gamma_{\mathrm{ins}}$ with equivariant displacement parameterization), every $\vv_{\mathrm{odd}} \in \cV_{\mathrm{odd}}$ satisfies $\cL\vv_{\mathrm{odd}} = (a,-a)^T$; those odd modes with $a \neq 0$ receive a \emph{strictly positive directional stiffness increment} under independent charge control or $\mH_{\mathrm{ext}}\succ 0$ (which does not by itself guarantee positive final stiffness $\cH_{\mathrm{net}}(\vv,\vv) > 0$), whereas odd modes with $a = 0$---which necessarily form a codimension-at-most-one subspace whenever $\dim\cV_{\mathrm{odd}} \ge 2$ (as illustrated in the finite-gap 2D BEM model of Appendix~\ref{sec:num-law23} by the combination $\psi_2 - 3.0576\,\psi_4$ of its two odd modes)---receive identically zero directional stiffness increment by the exact kernel criterion, as do all odd modes under a singular common-charge network with $\ker(\mH_{\mathrm{ext}}) = \mathrm{span}((1,-1)^T)$ despite $\cL\vv_{\mathrm{odd}}\neq 0$.

\item \textbf{Exact 3D Nonlocal Slab DtN Destabilization Beyond 1D Lubrication (Linearized Fourier Form and Admissible Spaces).}
Consider a periodic flat elastic plate/membrane on $\T^2 = [0,L]^2$ with bending rigidity $D \ge 0$, tension $T \ge 0$, and Winkler support $k_w > 0$ ($a(w,w) = \int_{\T^2}(D|\Delta w|^2 + T|\nabla w|^2 + k_w w^2)\,dA$) at initial gap $g_0$ above $\{z=0\}$. Along the uniform equilibrium $w(x,y) \equiv w_0 \in (0, g_0)$ ($g = g_0 - w_0$, $k_w w_0 = \frac{1}{2}\eps V^2/g^2$), evaluating the linearized second-variation quadratic form at $w \equiv w_0$ on the real Fourier modes $v_{\vk}(\vx) \in \{\cos(\vk\cdot\vx), \sin(\vk\cdot\vx)\}$ ($\vk \in \frac{2\pi}{L}\Z^2$) shows that charge control ($N=1$) stabilizes $\vk=\mathbf{0}$ completely ($\mu_Q(\mathbf{0}) = k_w > 0$), whereas every non-uniform mode $\vk \neq \mathbf{0}$ satisfies $\cL(v_{\vk}) = 0$, hence $\mu_Q(\vk) = \mu_V(\vk)$ with exact 3D dispersion
\begin{equation}
\label{eq:slab-dtn}
\mu_Q^{\mathrm{3D}}(\vk) = D|\vk|^4 + T|\vk|^2 + k_w - \frac{\eps V^2}{g^3}\big(|\vk|g\coth(|\vk|g)\big) \;<\; D|\vk|^4 + T|\vk|^2 + k_w - \frac{\eps V^2}{g^3} = \mu_Q^{\mathrm{lub}}(\vk).
\end{equation}
Because $x\coth x > 1$ for all $x>0$ and $x\coth x \sim x$ as $x\to\infty$, at nonzero bias ($V \neq 0$) exact 3D electrostatics strictly destabilizes every non-uniform mode relative to 1D lubrication (extending \cite{PartenskiiJordan2005}'s fixed-charge undulation factor into the coupled mechanical slab operator), with three distinct function-space regimes separating the nonlinear configuration core $\cV_0$ from the completed elastic Hilbert space $(\cV, a_*)$:
(i) for bending plates ($D > 0$, $T \ge 0$), $\cV_0 = W^{2,q}(\T^2)$ ($q \ge 3$) provides a dense $C^2$ configuration core \cite[Proposition~2.1]{LaurencotWalker2016} (not itself $H^2$-complete), while the linearized electrostatic perturbation $\cH_{\vV} - I$ (equivalently, the electrostatic second-variation form relative to $a_*$) extends continuously and compactly to the completed elastic Hilbert space $\cV = H^2(\T^2)$ (so $\cH_{\vV} = I + \text{compact}$ has $\sigma_{\mathrm{ess}} = \{1\}$), fitting parts~(a)--(b) via the completed-form formulation (and every finite-dimensional Fourier--Galerkin subspace fits directly with $\cV_0 = \cV$);
(ii) for tension-only membranes ($D = 0$, $T > 0$), the completed elastic Hilbert space is $\cV = H^1(\T^2)$ and $H^1(\T^2) \not\hookrightarrow C^0(\T^2)$ in two surface dimensions (a logarithmic cutoff equal to $g$ on a disk of radius $r$ has $H^1$ norm $O(|\ln r|^{-1/2}) \to 0$, so non-contact configurations contain no open $H^1$ ball); accordingly, $\cV_0 = W^{2,q}(\T^2)$ ($q \ge 3$) supplies the dense $C^2$ configuration core while the linearized electrostatic perturbation $\cH_{\vV} - I$ at $w \equiv w_0$ extends continuously and compactly to $\cV = H^1(\T^2)$ via $H^1(\T^2) \hookrightarrow H^{1/2}(\T^2)$ (so $\cH_{\vV} = I + \text{compact}$ has $\sigma_{\mathrm{ess}} = \{1\}$, fitting parts~(a)--(b) in the completed-form formulation, and every finite-dimensional Fourier--Galerkin subspace fits directly with $\cV_0 = \cV$); and
(iii) for $D = T = 0$ (uncoupled Winkler spring bed), the linearized electrostatic quadratic form is unbounded below in $L^2(\T^2)$---outside the lower-bounded hypothesis of (a)--(b)---and mode-by-mode Fourier analysis yields $\inf_{\vk\neq\mathbf{0}}\mu_Q^{\mathrm{3D}}(\vk) = -\infty$ for every $V>0$ (instantaneous short-wavelength Tonks--Frenkel instability invisible to 1D lubrication).
\end{enumerate}
\end{theorem}

\section{Coupling and work per cycle (Law 3)}
\label{sec:law3}

Part~(a) of the theorem concerns small changes around a stable equilibrium. It gives a formula for the electromechanical coupling, which compares the capacitance at fixed shape with the capacitance when the shape can follow the voltage. Part~(b) bounds the work in a closed cycle by the breakdown field and the swept volume. The corollary and the remark after it treat dielectric elastomer generators (DEGs), whose insulating side walls move. The proofs are in Appendix~\ref{app:proof3}.

A mode in $\ker(\cL)$ is called \emph{dark}, any other mode \emph{active}. We write $x_\pm:=\max(\pm x,0)$, and $\mathcal{H}^2$ for the surface area. The plane $P$ of part~(b) is the symmetry plane of Theorem~\ref{thm:law1}(a)(ii)(2). For a monotone stroke, $\Omega_{\min}$ and $\Omega_{\max}$ are the smallest and the largest gap domain. The index $r$ marks quantities for a fillet of radius $r_f$. A CMUT is a capacitive micromachined ultrasonic transducer.

\begin{theorem}[3D Woodbury Electromechanical Coupling Law and Breakdown Swept-Volume Work Ceiling]
\label{thm:law3}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \textbf{Exact $N$-Electrode Electromechanical Coupling Identity.}
Under the completed-Hilbert-space hypotheses of Theorem~\ref{thm:law2}, assume further that both $U_{\mathrm{el}}$ and $\mC$ are $C^2$ Fr\'echet differentiable on an open neighborhood of $\vu_*$ in $(\cV, a_*)$ (holding directly, e.g., on finite-dimensional Galerkin subspaces and 1D $H^2(I)$ beams)---or, in the dense-core setting $\cV_0 \hookrightarrow \cV$, that a $C^1$ local equilibrium branch $\vV \mapsto \vu_*(\vV) \in \cV_0$ exists near $\vu_*$ solving $D U_{\mathrm{el}}[\vu_*(\vV)] = \frac{1}{2}\vV^T\mC'[\vu_*(\vV)]\vV$ in $\cV^*$---at a \emph{uniformly voltage-stable} equilibrium, meaning $\cH_{\vV}$ is uniformly coercive on $(\cV, a_*)$ ($\langle \cH_{\vV}\vv,\vv\rangle \ge c\,a_*(\vv,\vv)$ for some $c > 0$, ensuring bounded invertibility $\cH_{\vV}^{-1} \in \mathcal{B}(\cV)$ via Lax--Milgram, and by the Banach-space implicit function theorem supplying the $C^1$ branch automatically when $\cV_0 = \cV$). Define the free and clamped capacitance matrices $\mC_{\mathrm{free}} := \frac{d\vQ}{d\vV}\big|_{\mathrm{eq}}$ and $\mC_{\mathrm{clamped}} := \mC[\vu_*]$. Then $\mC_{\mathrm{free}} = \mC + \cL \cH_{\vV}^{-1} \cL^* \succeq \mC$, and the symmetric electromechanical coupling matrix $\mK_{\mathrm{eff}}^2 := I_N - \mC^{1/2}\mC_{\mathrm{free}}^{-1}\mC^{1/2}$ satisfies
\begin{equation}
\label{eq:keff}
\mK_{\mathrm{eff}}^2 = \mC^{-1/2} \cL \cH_{\vQ}^{-1} \cL^* \mC^{-1/2}, \qquad 0 \preceq \mK_{\mathrm{eff}}^2 \prec I_N.
\end{equation}
For $N=1$, $k_{\mathrm{eff}}^2 = 1 - C_{\mathrm{clamped}}/C_{\mathrm{free}} = C[\vu_*]^{-1}\langle V C'[\vu_*], \cH_Q^{-1}(V C'[\vu_*])\rangle = C[\vu_*]^{-1}\langle \cL, \cH_Q^{-1}\cL\rangle \in [0,1)$ (vanishing identically at $V = 0$). Moreover, whenever $\cV = \cV_+ \oplus \cV_-$ is an $\cH_{\vV}$-invariant orthogonal splitting with $\cV_- \subset \ker(\cL)$ and $\ran(\cL^*) \subset \cV_+$, if $\lambda_1(\cH_{\vV}|_{\cV_-}) \to 0^+$ while both $\cH_{\vV}|_{\cV_+} \succeq c_0 > 0$ stays uniformly coercive and $\|\mC^{-1/2}\cL\|^2 \le M < \infty$ stays uniformly bounded along the branch (for $N=1$, $\|\cL\|^2/C \le M$), then $\limsup \|\mK_{\mathrm{eff}}^2\| \le \frac{M}{c_0 + M} < 1$ strictly right up to antisymmetric pull-in. (Both uniform coercivity on the complementary active subspace $\cH_{\vV}|_{\cV_+}\succeq c_0>0$ and uniform boundedness $\|\mC^{-1/2}\cL\|^2 \le M$ are essential: if an active mode softens simultaneously alongside a dark mode, e.g.\ $\cH_{\vV}=\mathrm{diag}(t,t)$ with $\mC^{-1/2}\cL=(1,0)$, then $k_{\mathrm{eff}}^2 = 1/(1+t)\to 1$ as $t\to 0^+$.)

\item \textbf{Universal 3D Dielectric-Breakdown Swept-Volume Work Ceiling.}
Consider any closed piecewise-$C^1$ quasistatic cycle $(\vu(t),\vV(t))$ ($t\in [0,T]$, $\vu(T)=\vu(0)$, $\vV(T)=\vV(0)$) of an arbitrary 3D multi-electrode system in uniform gap permittivity $\eps > 0$ realized by a \emph{piecewise-$C^1$ family of uniformly bi-Lipschitz domain maps} $\Phi_t : \R^3 \to \R^3$ with $\Phi_t - \mathrm{id} \in W^{1,\infty}(\R^3;\R^3)$ ($\Phi_0 = \Phi_T = \mathrm{id}$, with $t \mapsto \Phi_t - \mathrm{id}$ piecewise-$C^1$ into $W^{1,\infty}(\R^3;\R^3)$, $\sup_{t\in[0,T]}(\|\nabla\Phi_t\|_{L^\infty} + \|\nabla\Phi_t^{-1}\|_{L^\infty}) \le L < \infty$, and $\sup_{t\in[0,T]}\|\dot{\Phi}_t\|_{W^{1,\infty}} < \infty$ across the finitely many $C^1$ subintervals, mapping $\Omega(\vu(0)) \to \Omega(\vu(t))$ with $\Phi_t(\mathbf{X} + \vu(\mathbf{X},0)) = \mathbf{X} + \vu(\mathbf{X},t)$ for $\mathbf{X} \in \Gamma_{\mathrm{act}}$, $\Phi_t = \mathrm{id}$ near the stationary reference conductor $\Gamma_0$ and outside a fixed bounded open ball $B_R \supset \bigcup_{t\in[0,T]}\Gamma_{\mathrm{mov}}(t)$---chosen $R_P$-symmetric in the sliding-in-$P$ case---and either $\Phi_t = \mathrm{id}$ near stationary $\Gamma_{\mathrm{ins}}$ or $\Phi_t(P) = P$ preserving a single fixed flat symmetry hyperplane $P \supset \Gamma_{\mathrm{ins}}(t)$ with $\Omega(\vu(t))$ strictly on one side of $P$ and $\dot{\Phi}_t\cdot\vn_P = 0$ on $P$ so $v_n|_{\Gamma_{\mathrm{ins}}(t)} = 0$, as in Theorem~\ref{thm:law1}(a)(ii)(2)) whose moving conductor boundaries $\Gamma_i(t) = \Phi_t(\Gamma_i(\vu(0)))$ are $C^{1,1}$ for every $t$ (in particular $C^{2,1}$, as well as $C^1$-joined profiles with bounded curvature jumps such as circular-filleted disks and clamped CMUTs) and remain uniformly mutually disjoint and separated from $\Gamma_0$ (and from stationary $\Gamma_{\mathrm{ins}}$, or with pure-Dirichlet $C^{1,1}$ even reflection across $P$ where $\widetilde{\Gamma}_i(t)$ remain uniformly mutually disjoint and separated from $\widetilde{\Gamma}_0$), obeying the pointwise dielectric breakdown constraint $|\vE(\vx,t)| \le E_b$ throughout $\Omega(\vu(t))$ for all $t \in [0,T]$. Let $\vxi_t := \dot{\Phi}_t \circ \Phi_t^{-1} \in W^{1,\infty}(\R^3;\R^3)$ denote the Eulerian velocity field on each $C^1$ subinterval and $v_n(\vx,t) := \vxi_t(\vx)\cdot\vn(\vx,t)$ the outward normal velocity on $\Gamma_{\mathrm{mov}}(t) = \bigcup_{i=1}^N \Gamma_i(t)$; uniform bi-Lipschitz control yields uniformly bounded moving surface area $\mathcal{H}^2(\Gamma_{\mathrm{mov}}(t)) \le L^2\mathcal{H}^2(\Gamma_{\mathrm{mov}}(0)) < \infty$ and normal speed $|v_n(\vx,t)| \le M_v < \infty$, guaranteeing \emph{finite} cycle swept volume
\[
0 \le \cV_{\mathrm{swept}} := \int_0^T \int_{\Gamma_{\mathrm{mov}}(t)} (v_n)_- \, dS\,dt = \int_0^T \int_{\Gamma_{\mathrm{mov}}(t)} (v_n)_+ \, dS\,dt = \frac{1}{2}\int_0^T \int_{\Gamma_{\mathrm{mov}}(t)} |v_n| \, dS\,dt < \infty
\]
(which equals $\Vol(\Omega_{\max}\setminus\Omega_{\min})$ for a monotone out-and-back stroke with $v_n \le 0$ on one half-stroke and $v_n \ge 0$ on the return, yielding nested $\Omega_{\min}\subset\Omega(t)\subset\Omega_{\max}$; for a rigid body translating out and back in an ambient dielectric, $\Omega(t)$ shifts without changing volume while $0 < \cV_{\mathrm{swept}} < \infty$ is the volume swept by its leading and trailing faces). Let $W_{\mathrm{out}} := \int_0^T \frac{1}{2}\vV(t)^T \big(\frac{d}{dt}\mC[\vu(t)]\big)\vV(t)\,dt$ be the net mechanical work delivered per cycle ($W_{\mathrm{gen}} = -W_{\mathrm{out}}$ the net electrical energy harvested, since $\vu(T)=\vu(0)$ and $\vV(T)=\vV(0)$ restore stored electrostatic energy). Then for every $N \ge 1$,
\begin{equation}
\label{eq:breakdown-work}
|W_{\mathrm{out}}| \le \frac{1}{2}\eps E_b^2 \, \cV_{\mathrm{swept}}.
\end{equation}
Moreover, for a single active electrode ($N=1$) with $0 < \cV_{\mathrm{swept}} < \infty$, define the \emph{instantaneous moving-surface breakdown utilization} at every $t$ with $\int_{\Gamma_1(t)} (v_n)_\mp\,dS > 0$ by
\begin{equation}
\label{eq:eta-surf-inst}
\eta_{\mathrm{surf}}^\mp(t) := \frac{\int_{\Gamma_1(t)} E_1(\vx,t)^2 (v_n)_\mp \, dS}{\|\nabla\phi_1(\cdot,t)\|_{L^\infty(\Omega(t))}^2 \int_{\Gamma_1(t)} (v_n)_\mp \, dS} \in [0,1],
\end{equation}
and the \emph{stroke-averaged (cycle-integrated) utilization factor} by
\begin{equation}
\label{eq:eta-surf}
\bar{\eta}_{\mathrm{surf}}^\mp := \frac{1}{\cV_{\mathrm{swept}}}\int_0^T \eta_{\mathrm{surf}}^\mp(t)\!\left(\int_{\Gamma_1(t)} (v_n)_\mp\,dS\right)dt \;\le\; \sup_{t : \int_{\Gamma_1(t)} (v_n)_\mp\,dS > 0} \eta_{\mathrm{surf}}^\mp(t) =: \eta_{\mathrm{surf}}^{\sup} \le 1
\end{equation}
(choosing $(v_n)_-$ for $W_{\mathrm{out}}>0$, $(v_n)_+$ for $W_{\mathrm{gen}}>0$, and either sign when $W_{\mathrm{out}}=0$, with the integrand $\eta_{\mathrm{surf}}^\mp(t)\int_{\Gamma_1(t)}(v_n)_\mp\,dS$ understood as $0$ whenever $\int_{\Gamma_1(t)}(v_n)_\mp\,dS = 0$, so the denominator is strictly positive on every $t$ in the supremum). Then \eqref{eq:breakdown-work} sharpens to $|W_{\mathrm{out}}| \le \frac{1}{2}\eps E_b^2\,\cV_{\mathrm{swept}}\,\bar{\eta}_{\mathrm{surf}} \le \frac{1}{2}\eps E_b^2\,\cV_{\mathrm{swept}}\,\eta_{\mathrm{surf}}^{\sup} \le \frac{1}{2}\eps E_b^2\,\cV_{\mathrm{swept}}$. If $\cV_{\mathrm{swept}} = 0$, equality $0=0$ holds trivially. For $0 < \cV_{\mathrm{swept}} < \infty$ and $W_{\mathrm{out}} > 0$, equality $W_{\mathrm{out}} = \frac{1}{2}\eps E_b^2 \cV_{\mathrm{swept}}$ holds \emph{if and only if}, almost everywhere with respect to swept surface measure $dS\,dt$ on $\Gamma_{\mathrm{mov}}(t)\times[0,T]$,
\[
|\vE(\vx,t)| = E_b \ \text{a.e.\ on } \{v_n < 0\}, \qquad |\vE(\vx,t)| = 0 \ \text{a.e.\ on } \{v_n > 0\}
\]
(and symmetrically with signs reversed for $W_{\mathrm{gen}} > 0$), with \emph{no} requirement on stationary boundaries or the interior dielectric: for example, an expanding concentric inner sphere $r = a(t)$ inside a fixed outer sphere $r = b$ maintaining $|\vE|_{r=a(t)} = E_b$ during expansion, discharging while stationary at maximum radius before contraction begins, and recharging while stationary at minimum radius attains equality identically even though $|\vE(r)| = E_b(a/r)^2$ inside the gap. If a fixed persistent unrounded sharp edge on a stationary portion of the boundary makes $\|\nabla\phi_1(\cdot,t)\|_{L^\infty(\Omega(t))} = \infty$ while $\int_{\Gamma_1(t)} E_1(\vx,t)^2 (v_n)_\mp\,dS < \infty$ for all $t$ in the active half-stroke, then breakdown forces $V(t) \equiv 0$ throughout that stroke and $\bar{\eta}_{\mathrm{surf}} = \eta_{\mathrm{surf}}^{\sup} = 0$ (an isolated sharp-edge instant $t_0$ does not force the supremum $\eta_{\mathrm{surf}}^{\sup}$ to vanish; along a smooth shrinking-fillet family $r_f \to 0^+$ with $M_r(t) := \|\nabla\phi_{1,r}(\cdot,t)\|_{L^\infty(\Omega_r(t))} \to \infty$, breakdown forces the admissible voltage $V(t) = O(E_b/M_r(t)) \to 0$, and drives $\eta_{\mathrm{surf}}^\mp(t) \to 0$ pointwise---and $\bar{\eta}_{\mathrm{surf}}^\mp, \eta_{\mathrm{surf}}^{\sup} \to 0$ when convergence is uniform on the active stroke---under uniform non-concentration ensuring $\int_{\Gamma_{1,r}(t)} E_{1,r}^2 (v_n)_\mp\,dS / \int_{\Gamma_{1,r}(t)} (v_n)_\mp\,dS = o(M_r(t)^2)$, whereas a velocity supported solely inside the shrinking high-field rim patch can keep $\eta_{\mathrm{surf}}^\mp \ge 1/4$ while both voltage and swept volume vanish).
\end{enumerate}
\end{theorem}

\begin{corollary}[Incompressible Constant-Volume Dielectric Elastomer Generators]
\label{cor:deg}
For an incompressible uniform-field dielectric elastomer of fixed material volume $\cV_{\mathrm{DE}} = A(t)h(t)$ (with $C(t) = \eps \cV_{\mathrm{DE}}/h(t)^2$ cycling between $C_{\min} = \eps\cV_{\mathrm{DE}}/h_{\max}^2$ and $C_{\max} = \eps\cV_{\mathrm{DE}}/h_{\min}^2$, thickness stretch $\lambda := h_{\max}/h_{\min} = \sqrt{C_{\max}/C_{\min}} > 1$), the differential electrical work is $\frac{1}{2}V^2 dC = -\eps E^2 \cV_{\mathrm{DE}}(dh/h)$:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
\item Over a \emph{single monotone recovery stroke} (one cycle between $C_{\max}$ and $C_{\min}$) under either a \emph{constant-charge (open-circuit)} generator protocol or a \emph{constant-voltage} generator protocol (holding $Q$ fixed throughout recovery, or holding $V$ fixed throughout recovery) obeying $|E(t)| \le E_b$ throughout, the net harvested energy per unit elastomer volume obeys
\begin{equation}
\label{eq:deg-single-inj}
\frac{W_{\mathrm{gen}}}{\cV_{\mathrm{DE}}} \le \frac{1}{2}\eps E_b^2 \left(1 - \frac{C_{\min}}{C_{\max}}\right) \le \frac{1}{2}\eps E_b^2.
\end{equation}
\item Over a \emph{single monotone recovery stroke} from $h_{\min}$ to $h_{\max}$ under an \emph{actively regulated constant-field ($|E| \equiv E_b$) cycle} maintaining $E = E_b$ continuously during thickness recovery, integrating $\eps E_b^2 (dh/h)$ yields the universal logarithmic ceiling
\begin{equation}
\label{eq:deg-constE}
\frac{W_{\mathrm{gen}}}{\cV_{\mathrm{DE}}} \le \eps E_b^2 \ln\!\left(\frac{h_{\max}}{h_{\min}}\right) = \frac{1}{2}\eps E_b^2 \ln\!\left(\frac{C_{\max}}{C_{\min}}\right)
\end{equation}
(which exceeds $\frac{1}{2}\eps E_b^2$ whenever $h_{\max}/h_{\min} > e^{1/2}$). (Unlike Theorem~\ref{thm:law3}(b)'s fixed-$\Gamma_{\mathrm{ins}}$ setting, an incompressible DEG slab has \emph{moving} lateral free insulating boundaries $\Gamma_{\mathrm{ins}}(t)$ whose additional Hadamard contribution $-\frac{1}{2}\int_{\Gamma_{\mathrm{ins}}(t)}\eps|\vE|^2 v_n\,dS > 0$ to $\dot{W}_{\mathrm{gen}}$---with $v_n < 0$ during radial contraction---doubles the constant-field ceiling to $\eps E_b^2\cV_{\mathrm{DE}}\ln(h_{\max}/h_{\min})$ relative to top-surface motion $\frac{1}{2}\eps E_b^2\int_{h_{\min}}^{h_{\max}} A(h)\,dh$ alone; cf.\ \cite{KohZhaoSuo2009,RossetAnderson2022}.)
\end{enumerate}
\end{corollary}

\begin{remark}[Passive Triangular $Q$--$V$ Cycles with Storage Capacitor $C_s$]
\label{rem:deg-tri}
Corollary~\ref{cor:deg}(i) is restricted strictly to constant-charge and constant-voltage cycles and does not bound passive triangular $Q$--$V$ cycles augmented with a parallel storage capacitor $C_s$ \cite{KohZhaoSuo2009,RossetAnderson2022}. Setting $C_s = \sqrt{C_{\min}C_{\max}} = \lambda C_{\min}$, injecting conserved total pair charge $Q_{\mathrm{total}} = 2 E_b\sqrt{\eps\cV_{\mathrm{DE}} C_s}$ at $C_{\max}$, and isolating the parallel pair yields $V(C) = Q_{\mathrm{total}}/(C+C_s)$ and $E(C) = V(C)\sqrt{C/(\eps\cV_{\mathrm{DE}})} \le E_b$ everywhere---the DEG charge $Q_{\mathrm{DE}} = C V$ touches the breakdown hyperbola $Q_{\mathrm{DE}} V = \eps E_b^2 \cV_{\mathrm{DE}}$ at $C = C_s$, where $Q_{\mathrm{DE}} = \frac{1}{2}Q_{\mathrm{total}}$ and hence $Q_{\mathrm{total}} V = 2\eps E_b^2 \cV_{\mathrm{DE}}$---harvesting
\[
\frac{W_{\mathrm{tri}}}{\cV_{\mathrm{DE}}} = \frac{Q_{\mathrm{total}}^2}{2\cV_{\mathrm{DE}}}\left(\frac{1}{C_{\min}+C_s} - \frac{1}{C_{\max}+C_s}\right) = 2\eps E_b^2 \frac{\lambda - 1}{\lambda + 1}.
\]
At $\lambda = 2$ ($C_{\max}/C_{\min}=4$), $W_{\mathrm{tri}}/\cV_{\mathrm{DE}} = \frac{2}{3}\eps E_b^2 > \frac{3}{8}\eps E_b^2$ (exceeding both \eqref{eq:deg-single-inj} and $\frac{1}{2}\eps E_b^2$), while strictly obeying the universal constant-field ceiling \eqref{eq:deg-constE} for every $\lambda > 1$ since $2(\lambda-1)/(\lambda+1) < \ln\lambda$ identically.
\end{remark}

\section{Voltage switched on suddenly (Law 4)}
\label{sec:law4}

The system now starts from rest, and the voltage is switched on at once. Energy conservation confines the motion to the configurations that can be reached without more energy than at the start. The voltage $V_{\mathrm{dyn}}$ at which this region first opens toward contact is therefore a safe lower bound for dynamic pull-in. Part~(a) of the theorem states this and compares $V_{\mathrm{dyn}}$ with the static threshold. Part~(b) bounds $V_{\mathrm{dyn}}$ from above. The remark after the theorem gives examples in which the hypotheses fail. The proof is in Appendix~\ref{app:proof4}.

The saddle $\vu_{\mathrm{sad}}$ is defined in part~(b)(i). In part~(b)(iii), $\bar c_L=C_L/L^2$ is the capacitance per area of a square plate of side $L$, and $u_{\mathrm{dyn}}$ is the displacement at which the quotient $\Phi(u)=2U_{\mathrm{el}}(u)/(C(u)-C_0)$ is largest. In the remark, $\lambda:=V^2/2$ and $E_\lambda:=U-\lambda(C-C(0))$, with sublevel set $\cS_\lambda$, and $\lambda_{\mathrm{dyn}}$ and $\lambda_{\mathrm{traj}}$ are the values of $\lambda$ at $V_{\mathrm{dyn}}$ and $V_{\mathrm{dyn}}^{\mathrm{traj}}(0)$.

\begin{theorem}[3D Electro-Elastodynamic Mountain-Pass Pull-In Law for Arbitrary Inertia, Damping, and Degree-$p$ Elasticity]
\label{thm:law4}
Consider the 3D electro-elastodynamic step-voltage evolution starting from rest ($\vu(0)=0$, $\dot{\vu}(0)=0$) at $V > 0$:
\begin{equation}
\label{eq:dyn-eom}
\cM \ddot{\vu}(t) + \cD(\dot{\vu}(t)) + D U_{\mathrm{el}}[\vu(t)] = \frac{1}{2} V^2 C'[\vu(t)],
\end{equation}
where $\cM \succ 0$ is any symmetric positive-definite inertia operator ($\cK[\dot{\vu}] = \frac{1}{2}\langle \cM\dot{\vu},\dot{\vu}\rangle \ge 0$), $\cD$ is any passive dissipation operator ($\langle \cD(\vw),\vw\rangle \ge 0$), $U_{\mathrm{el}}$ satisfies the standing hypotheses of Section~\ref{sec:notation}, and $C$ is $C^1$ on $\cU_{\mathrm{ad}}$ (or, in part~(a)(ii), $C^1$ on an open subset of a continuously embedded Banach core $\cV_0 \hookrightarrow \cV$ containing the static branch). Assume every maximal rest-start energy solution $\vu \in C([0,T_{\max});\cU_{\mathrm{ad}})$ satisfies $\cK[\dot{\vu}(t)] + \cE_V[\vu(t)] \le \cE_V[0]$ on $[0,T_{\max})$. Define the \emph{energetic escape-opening voltage} $V_{\mathrm{dyn}}$ directly via the initial-energy sublevel (without assuming saddle existence):
\[
V_{\mathrm{dyn}} := \sup\big\{V > 0 : \cS_V \text{ stays bounded in } \cV \text{ and bounded away from contact}\big\}
\]
(with the convention $\sup\emptyset = 0$), where $\cS_V$ is the connected component of $\{\vu\in\cU_{\mathrm{ad}} : \cE_V[\vu]\le \cE_V[0]\}$ containing $0$. Define the actual trajectory pull-in threshold from rest (accommodating possible nonuniqueness of dissipative solutions) explicitly as the infimum
\begin{align*}
V_{\mathrm{dyn}}^{\mathrm{traj}}(\cD) := \inf\big\{V > 0 :\; &\text{some rest-start energy solution leaves every bounded} \\
&\text{subset of } \cU_{\mathrm{ad}} \text{ away from contact}\big\}
\end{align*}
(so every rest-start energy solution stays confined inside a bounded contact-separated subset of $\cU_{\mathrm{ad}}$ for $0 < V < V_{\mathrm{dyn}}^{\mathrm{traj}}(\cD)$, while for finite $V_{\mathrm{dyn}}^{\mathrm{traj}}(\cD) < \infty$, every interval $[V_{\mathrm{dyn}}^{\mathrm{traj}}(\cD),\, V_{\mathrm{dyn}}^{\mathrm{traj}}(\cD) + \delta)$ ($\delta > 0$) contains at least one escaping voltage---existence of strictly larger escaping voltages requires additional regularity on $\cD$---without asserting that every $V > V_{\mathrm{dyn}}^{\mathrm{traj}}(\cD)$ escapes under arbitrary passive $\cD$ or that escape occurs at the infimum $V = V_{\mathrm{dyn}}^{\mathrm{traj}}(\cD)$ itself; for instance, at $V = V_{\mathrm{dyn}} = V_{\mathrm{dyn}}^{\mathrm{traj}}(0)$ in a launched 1-DOF undamped potential well with a nondegenerate interior saddle, the rest-start trajectory approaches $u_{\mathrm{sad}}$ asymptotically along a single-sided separatrix, homoclinic upon time reversal, without crossing it, while in the symmetric $C'(0)=0$ case of Remark~\ref{rem:law4-ce}(1)(c) the rest-start trajectory remains identically at $0$ for every finite $V$).
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \textbf{Guaranteed-Safe Lower Bound, 1-DOF Equality, and Conditional Strict Gap.}
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
\item For every $0 < V < V_{\mathrm{dyn}}$, every rest-start energy solution of \eqref{eq:dyn-eom} stays confined inside $\cS_V$ for all $t \in [0,T_{\max})$ (bounded in $\cV$ and bounded away from contact), uniformly over all $\cM \succ 0$ and passive $\cD \ge 0$. Thus $V_{\mathrm{dyn}}$ is a guaranteed-safe energetic lower bound, $V_{\mathrm{dyn}} \le V_{\mathrm{dyn}}^{\mathrm{traj}}(\cD)$ (cf.\ \cite{ElataBamberger2006}). Moreover, under the \emph{maximal-solution continuation alternative} (that finite $T_{\max} < \infty$ implies $\vu(t)$ leaves every bounded subset of $\cU_{\mathrm{ad}}$ away from contact; satisfied in finite dimensions, e.g., when $\cD$ and the generalized electrostatic and elastic forces are locally Lipschitz on $\cU_{\mathrm{ad}}$ and every bounded, contact-separated accessible subset of $\cU_{\mathrm{ad}}$ is relatively compact in $\cU_{\mathrm{ad}}$---covering rigid-body motions and smooth Galerkin discretizations whose admissible boundary is reached only by electrode contact or $\|\vu\|\to\infty$, whereas a nonlinear coordinate map can lose geometric regularity such as forming a cusp at positive clearance; without continuation, discontinuous single-valued dissipation such as $\cD(v) = \mathbf{1}_{\{v \ge 0.01\}}$ can also arrest continuation at bounded displacement and velocity without contact), every such solution extends globally ($T_{\max} = \infty$) without contact. In 1 DOF ($u\in(u_{\min},u_{\max})$ or $[0,u_{\max})$), exact undamped equality $V_{\mathrm{dyn}}^{\mathrm{traj}}(0) = V_{\mathrm{dyn}}$ holds under the \emph{single-sided launch and directional accessibility hypothesis}: $C'(0) > 0$ (nonzero initial electrostatic force launching $u(t)$ into $u>0$), $C(u) > C(0)$ on $(0,u_{\max})$, and the energetic sublevel opens on the launched side ($\cE_V(u) < \cE_V(0)$ for all $u\in(0,u_{\max})$ whenever $V > V_{\mathrm{dyn}}$; automatic on $[0,g_0)$ for a rigid conductor translating monotonically toward a flat plane in an unobstructed half-space with $C'(u) > 0$).
\item Define the energy quotient $\Phi(\vu) := \frac{2 U_{\mathrm{el}}[\vu]}{C[\vu] - C[0]}$ wherever $C[\vu] > C[0]$. Suppose there exists a continuous principal static equilibrium branch $s \mapsto \vu_*(s) \in \cU_{\mathrm{ad}}$ on $[0, V_{\mathrm{PI}}]$ ($V_{\mathrm{PI}} > 0$, $\vu_*(0) = 0$, $\vu_*(V_{\mathrm{PI}}) = \vu_{\mathrm{PI}}$) that is $C^1$ on $(0, V_{\mathrm{PI}})$---or, under the dense-core alternative where $C$ is $C^1$ on a continuously embedded Banach core $\cV_0 \hookrightarrow \cV$, belongs to $C([0, V_{\mathrm{PI}}]; \cV_0) \cap C^1((0, V_{\mathrm{PI}}); \cV_0)$---solving $D\cE_s[\vu_*(s)] = 0$ with $C[\vu_*(s)] > C[0]$ for all $s \in (0, V_{\mathrm{PI}}]$, and assume there exists a continuous post-fold escape path $\gamma : [0, 1) \to \cU_{\mathrm{ad}}$ with $\gamma(0) = \vu_{\mathrm{PI}}$ leaving every bounded subset of $\cU_{\mathrm{ad}}$ away from contact as $t \to 1^-$ such that $C[\gamma(t)] > C[0]$ on $[0, 1)$ and $\sup_{t\in[0,1)} \Phi(\gamma(t)) < V_{\mathrm{PI}}^2$. (In 1 DOF on any finite contact interval $[0, u_{\max})$ with $C(u) > C(0)$ on $(0, u_{\max})$, this post-fold condition holds automatically whenever $\cE'_{V_{\mathrm{PI}}}(u) \le 0$ on $[u_{\mathrm{PI}}, u_{\max})$, e.g., when $V_{\mathrm{eq}}^2(u) = 2U'_{\mathrm{el}}(u)/C'(u)$ is unimodal on $(0, u_{\max})$ with $C'(u) > 0$.) Then $V_{\mathrm{dyn}} < V_{\mathrm{PI}}$ strictly.
\end{enumerate}

\item \textbf{Exact Degree-$p$ Saddle Identity, Global $1/C$-Concavity Dynamic Ceilings, and $q$-Monotonicity.}
Suppose $U_{\mathrm{el}}$ is homogeneous of degree $p > 1$.
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
\item \emph{(Conditional on nonzero saddle attainment):} Whenever energetic opening at $V = V_{\mathrm{dyn}} \in (0,\infty)$ is attained at a nonzero critical saddle $\vu_{\mathrm{sad}}\neq 0$ ($\cE_{V_{\mathrm{dyn}}}[\vu_{\mathrm{sad}}] = \cE_{V_{\mathrm{dyn}}}[0]$ and $D\cE_{V_{\mathrm{dyn}}}[\vu_{\mathrm{sad}}] = 0$),
\begin{equation}
\label{eq:sad-id}
C'[\vu_{\mathrm{sad}}](\vu_{\mathrm{sad}}) = p\big(C[\vu_{\mathrm{sad}}] - C[0]\big).
\end{equation}
(In 1 DOF on a finite escape interval $[0, u_{\max})$ with $U_{\mathrm{el}}(u) = \frac{1}{p} k u^p$ and $C \in C^1([0, u_{\max}))$ obeying $C(u) > C(0)$ on $(0, u_{\max})$, interior attainment at a nonzero critical saddle $u_{\mathrm{sad}} \in (0, u_{\max})$ is guaranteed whenever $\limsup_{u\to 0^+} \Phi(u) < \sup_{(0, u_{\max})} \Phi$ (automatic if $\lim_{u\to 0^+} u^p/(C(u)-C(0)) = 0$, e.g., $C'(0)>0$ for $p>1$ or $C'(0)=0, C''(0)>0$ for $p>2$) and $\limsup_{u\to u_{\max}^-} \Phi(u) < \sup_{(0, u_{\max})} \Phi$ (automatic whenever $C(u)\to+\infty$ or $C'(u)\to+\infty$ as $u\to u_{\max}^-$, covering smooth and vertex contacts); see Step~3 of the proof in Appendix~\ref{app:proof4}.)
\item Under the same nonzero-saddle attainment hypothesis of (i), if $s \mapsto 1/C[s\vu_{\mathrm{sad}}]$ is concave along the linear displacement ray $s\in[0,1]$ (automatic under Theorem~\ref{thm:law1}(c)(i) or uniform $H\ge 0$ parallel-surface offsets), then
\begin{equation}
\label{eq:Csad-ceil}
\frac{C[\vu_{\mathrm{sad}}]}{C[0]} \le p \qquad (p=2:\; 2;\quad p=4:\; 4).
\end{equation}
\item For 1-DOF gap-closing rigid translation $\mathcal{B}_1(u) = \mathcal{B}_1 - u\mathbf{e}_z$ ($u \in [0,g_0)$, initial clearance $g_0 = \inf_{\mathcal{B}_1} z > 0$, approaching $\Gamma_0 = \{z=0\}$ with $C'_0 = C'(0) > 0$ and contact at $u \to g_0^-$, as in Theorem~\ref{thm:law1}(c)(i)) of any bounded Lipschitz 3D conductor in an unobstructed homogeneous half-space ($\Gamma_{\mathrm{ins}} = \emptyset$) with $U_{\mathrm{el}}(u) = \frac{1}{p} k u^p$ ($k>0$, $p>1$), without requiring nonzero saddle attainment (since $C(u) > C_0$ on $(0,g_0)$ and $V_{\mathrm{dyn}}^2 = \sup_{u\in(0,g_0)} \frac{2ku^p}{p(C(u)-C_0)}$),
\begin{equation}
\label{eq:Vdyn-ceil}
V_{\mathrm{dyn}}^2 \le \frac{2(p-1)^{p-1}}{p^{p+1}} \frac{k\, C_0^{p-1}}{(C'_0)^p} \qquad \Big(p=2:\; \frac{1}{4}\frac{k C_0}{(C'_0)^2};\quad p=4:\; \frac{27}{512}\frac{k C_0^3}{(C'_0)^4}\Big),
\end{equation}
sharp in the limit $L/g_0\to\infty$ (via uniform convergence of $\bar{c}_L, \bar{c}_L'$ in Step~7 of the proof in Appendix~\ref{app:proof1}; exact for the parallel-plate cell at $u_{\mathrm{dyn}}/g_0 = (p-1)/p$, giving $V_{\mathrm{dyn}}/V_{\mathrm{PI}} = \sqrt{27/32} \approx 0.918559$ at $p=2$).
\item \emph{Strict $q$-monotonicity and $1/C$-concavity scope:} For $p=2$ and $C(u) = C_0(1-u/g_0)^{-q}$ ($q > 0$; cf.\ \cite{Skrzypacz2025} for general singular power-force thresholds), the ratio $V_{\mathrm{dyn}}(q)/V_{\mathrm{PI}}(q)$ is strictly increasing for all $q > 0$, rising from $0.902512$ ($q\to 0^+$, close to the finite-gap 3D sphere-plane value $0.90347$ at $d_0/a = 1.02$) through $\sqrt{27/32} \approx 0.918559$ ($q=1$) to $0.924632$ ($q=2$), $0.931152$ ($q=5$), and $\sqrt{2 e t_\infty(1-t_\infty)} \approx 0.938186$ ($q\to\infty$, $1-t_\infty = e^{-2 t_\infty}$). Since $(1/C)''(u) = \frac{q(q-1)}{C_0 g_0^2}(1-u/g_0)^{q-2} > 0$ for $q > 1$, the regime $q > 1$ lies outside the $1/C$-concave subclass.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{remark}[Invariant Subspaces, Symmetric 1-DOF Obstruction, and Non-Unimodal Stiffening Barriers]
\label{rem:law4-ce}
(1) Strict inequality $V_{\mathrm{dyn}} < V_{\mathrm{dyn}}^{\mathrm{traj}}(0)$ can occur in both multi-DOF systems and symmetric 1-DOF systems lacking $C'(0)>0$:
(a) for two identical uncoupled parallel plates ($k=g_0=\eps A=1$) on a common supply with equal (exchange-symmetric) inertia (e.g., $\cM = m I_2$), the potential separates as $\cE_V(u_1,u_2)-\cE_V(0,0) = \varphi_V(u_1)+\varphi_V(u_2)$ with $\varphi_V(u) := \frac{1}{2}u^2 - \frac{V^2}{2}\frac{u}{1-u}$ (for $0<V^2<8/27$, $\varphi_V$ has unique minimum $m(V)=\varphi_V(u_-(V))<0$ on $(0,1/3)$, unique barrier $M(V)=\varphi_V(u_+(V))$ on $(1/3,1)$, and $\varphi_V>0$ on $(-\infty,0)$). Since $m(V)+M(V)$ decreases strictly in $V^2$ and vanishes uniquely at $V_*^2 \approx 0.232505$ (unique valid root of $4s^3-13s^2+10s-2=0$, $s=u_+ + u_-$), every $V^2 < V_*^2$ satisfies $\varphi_V(u_1)+\varphi_V(u_2) \ge m(V)+M(V) > 0$ on the outer boundary of $(-\infty,u_+(V)]^2$ facing contact (trapping $\cS_V$ compactly away from contact), whereas every $V^2 \in (V_*^2, 8/27)$ admits the continuous escape path $(0,0)\to(u_-(V),0)\to(u_-(V),1)$ inside $\cS_V$ ($\le 0$ on segment~1 and $\le m(V)+\max\{0,M(V)\}<0$ on segment~2, valid even when $M(V)<0$) reaching $u_2\to 1^-$ (and sublevel nesting $\cS_{V_1}\subseteq\cS_{V_2}$ extends contact reachability to all $V^2 \ge 8/27$). This proves globally that $V_{\mathrm{dyn}}^2 = V_*^2 \approx 0.232505$, whereas under exchange-symmetric inertia the undamped rest-start trajectory stays on $u_1=u_2$ and has pull-in threshold $V_{\mathrm{dyn}}^{\mathrm{traj}}(0)^2 = 1/4$;
(b) for a connected eccentric spherical shell ($a=1$, $b=2-x$, center shift $y$, $4\pi\eps=1$, $U=\frac{1}{2}x^2+0.005y^2$, setting $\lambda := V^2/2$) with \emph{reflection-symmetric inertia $\cM$ preserving $y\mapsto -y$} (e.g., diagonal $\cM = \mathrm{diag}(m_x, m_y)$), reflection symmetry confines the undamped rest-start trajectory to $y\equiv 0$, having pull-in threshold $\lambda_{\mathrm{traj}} = 1/8 = 0.125$ ($V_{\mathrm{dyn}}^{\mathrm{traj}}(0)=0.5$). Along the ray $x=0$, $y\in(0,1)$, successive spherical inversions ($q_0=1, r_0=0$, $r_{n+1}=\frac{y+r_n}{4-y(y+r_n)}$, $q_{n+1}=\frac{2q_n}{4-y(y+r_n)}$, $C(0,y)=\sum_{n=0}^\infty q_n(y)$) give $C(0,y) = 2 + \frac{4}{7}y^2 + \sum_{j\ge 2} c_j y^{2j} > 2 + \frac{4}{7}y^2$ with every $c_j > 0$ by elementary induction on $n$. Hence for every $\lambda \ge 7/800 = 0.00875$, $E_\lambda(0,y) = 0.005y^2 - \lambda(C(0,y)-2) < (0.005 - \frac{4}{7}\lambda)y^2 \le 0$ for all $y\in(0,1)$, so $\{0\}\times[0,1)\subset\cS_\lambda$ reaches contact and proves that $\lambda_{\mathrm{dyn}} \le 7/800 = 0.00875 \ll 1/8 = \lambda_{\mathrm{traj}}$ ($V_{\mathrm{dyn}} \le \sqrt{7/400} \approx 0.132288 \ll 0.5$). Numerically, a local index-$1$ equal-energy saddle exists at $(x,y)\approx(0.008878,0.301208)$ with $\lambda_{\mathrm{sad}}\approx 0.007523 < 0.00875$ (a numerical value; we do not prove that this saddle determines $\lambda_{\mathrm{dyn}}$);
(c) even in 1 DOF, a unit sphere translating eccentrically by $y\in(-1,1)$ inside a fixed grounded sphere $b=2$ ($4\pi\eps=1$) with $U(y) = y^4/4$ has $C'(0)=0$ by symmetry, so the unique rest-start trajectory is $y(t)\equiv 0$ for every finite $V$ ($V_{\mathrm{dyn}}^{\mathrm{traj}}(0)=\infty$). Setting $z := y^2 \in (0,1)$ and substituting the positive-coefficient series $C(y)-2 = \sum_{j\ge 1} c_j z^j$ ($c_j > 0$, $c_1 = \frac{4}{7}$, from (b)) gives $\frac{d}{dz}[z^2/(C(y)-2)] = \frac{z^2}{(C(y)-2)^2}\big(c_1 - \sum_{j\ge 3}(j-2)c_j z^{j-1}\big)$, whose parenthetical factor decreases strictly from $c_1>0$ to $-\infty$ on $(0,1)$, which shows that the exact bispherical interior saddle $y_{\mathrm{sad}}\approx\pm 0.808745$ is the unique global interior maximizer of $\Phi(y)$ modulo reflection $y\mapsto -y$ (unique in $z = y^2$) with $\lambda_* = V_{\mathrm{dyn}}^2/2 \approx 0.152504$ ($V_{\mathrm{dyn}}\approx 0.552276$).
(2) Without the unimodal-barrier hypothesis in (a)(ii), a strictly convex $C^2$ stiffening spring can fold statically below its contact barrier: for $U(x) = \frac{1}{2}x^2 + 100(x-0.4)_+^4$ and spherical $C(x) = 1+(1-x)^{-1}$, the first fold is $\lambda_{\mathrm{PI}} = 4/27 \approx 0.14815$, while at $x=0.75$ escape requires $\lambda_{\mathrm{dyn}} \ge \frac{1-x}{x}U(x) = \frac{2851}{4800} \approx 0.593958 > 4/27$.
(3) Without the nonzero-saddle attainment hypothesis in (b)(i)--(ii) (or either endpoint condition of the 1-DOF sufficient criterion), energetic opening can occur at the origin or the travel boundary with no interior nonzero saddle: replacing $U(y)=y^4/4$ in (1)(c) by $U(y)=y^2/2$ yields $V_{\mathrm{dyn}}^2 = 7/4$ at $y=0$ (and likewise $C(u) = C_0 + u^4/(1-u^2)$ with $U(u) = u^4/4$ yields $V_{\mathrm{dyn}}^2 = 1/2$ at $u=0$ despite $p=4>2$ and $C\to\infty$ at contact), while a linear comb $C(u) = C_0 + c u$ on $[0, u_{\max})$ lacks contact divergence and opens at the boundary $u_{\max}$.
\end{remark}

\section{Traps for small particles (Law 5)}
\label{sec:law5}

This section treats cages for particles that are less polarizable than the surrounding medium (negative dielectrophoresis, nDEP) and radio-frequency (RF) Paul traps for charged particles. In both, the particle is held at a minimum of the mean square field $E_{\mathrm{rms}}^2$. Part~(a) of the theorem bounds the sum of the three stiffnesses by the field energy. Part~(b) finds the best traps with one and with two phases. Part~(c) concerns particles that are not small compared with the cage. We write $D^2$ for the Hessian, and $\KCM := (\eps_p-\eps_m)/(\eps_p+2\eps_m)$ is the Clausius--Mossotti factor of a sphere of radius $a$ with permittivity $\eps_p$ in a medium with permittivity $\eps_m$ and conductivity $\sigma$; for alternating fields the permittivities in it are complex. The charge and mass of an ion are $q$ and $m$. The proofs are in Appendix~\ref{app:proof5}.

In the theorem, $U_{\mathrm{trap}}$ stands for $U_{\mathrm{DEP}}$ or $U_{\mathrm{pond}}$, $P_J$ is the mean Joule power, $\langle U_E\rangle_t$ is the time average of the field energy, and ZPF stands for zero-point fluctuations. Further, $M := \frac12D^2(|\nabla\Phi|^2)(0)$, $\vE_0 := -\nabla\Phi(0) = \vE_{0,R}+i\vE_{0,I}$, $H_R$ and $H_I$ are the Hessians of $\Phi_R$ and $\Phi_I$ at $0$, and $u$ is the strength of the octupole coupling defined in Step~4 of Appendix~\ref{app:proof5}. In part~(b), $\alpha$ is a number and has no relation to the $\alpha$ of Section~\ref{sec:law1}. In part~(c), $P_\ell$ is the Legendre polynomial, $\theta$ the polar angle, and $\rho^2=x^2+y^2$.

\begin{theorem}[Quantitative 3D Earnshaw Ceilings, Global Single-Phase Confinement Gaps, and Finite-Size Dielectric Bounds]
\label{thm:law5}
Let $\Omega \subset \R^3$ be an open \emph{connected} homogeneous fluid or vacuum region containing an electrode-free open ball $B_R(0) = \{|\vx| < R\}$, driven by an arbitrary 3D multi-electrode cage on $\partial\Omega$ with complex harmonic peak potential $\Phi = \Phi_R + i\Phi_I$ ($\Delta\Phi = 0$ in $\Omega$), physical potential $\phi(\vx,t) = \mathrm{Re}[\Phi(\vx)e^{i\Omega_{\mathrm{drive}} t}]$ ($\Omega_{\mathrm{drive}} > 0$ in AC; $\Phi_I \equiv 0$ in DC), and $E_{\mathrm{rms}}^2(\vx) = \frac{1}{2}(|\nabla\Phi_R(\vx)|^2 + |\nabla\Phi_I(\vx)|^2)$ (in DC, $E_{\mathrm{rms}}^2 = |\nabla\Phi_R|^2$). Let $\vx = 0$ be a strict local minimum of $E_{\mathrm{rms}}^2$ (null $\nabla\Phi(0)=0$ or non-null $\nabla\Phi(0)\neq 0$) with local harmonic stiffness tensor $\mK := D^2 U_{\mathrm{trap}}(0) \succ 0$ under the following physical models:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item \emph{Conservative intensity-gradient nDEP (Rayleigh sphere, $a \ll R$, $\eps_m > 0$, $\sigma > 0$, $\mathrm{Re}[\KCM] < 0$; DC or AC):} $U_{\mathrm{DEP}}(\vx) = 2\pi\eps_m a^3|\mathrm{Re}[\KCM]| E_{\mathrm{rms}}^2(\vx)$ and $P_J = \sigma \int_\Omega E_{\mathrm{rms}}^2\,d^3x$ (excluding non-conservative traveling-wave DEP forces arising from $\mathrm{Im}[\KCM]\neq 0$ with spatial phase gradients \cite{Shee2025}).
\item \emph{Secular RF Paul trap (pseudopotential approximation, $\Omega_{\mathrm{drive}} > 0$, Mathieu $q_M \ll 1$, $\omega_i \ll \Omega_{\mathrm{drive}}$; AC only):} $U_{\mathrm{pond}}(\vx) = \frac{q^2}{2 m \Omega_{\mathrm{drive}}^2} E_{\mathrm{rms}}^2(\vx)$ ($\mK = m\,\mathrm{diag}(\omega_i^2)$) and $\langle U_E\rangle_t := \frac{\eps_0}{2}\int_\Omega E_{\mathrm{rms}}^2\,d^3x$.
\item \emph{Local harmonic-well approximation:} $\langle|\vx|^2\rangle_{\mathrm{th}} = k_B T\Tr(\mK^{-1})$ and $\langle|\vx|^2\rangle_{\mathrm{ZPF}} = \sum_{i=1}^3 \frac{\hbar}{2m\omega_i}$ represent local quadratic-well variances around $\vx=0$.
\end{itemize}
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \textbf{Universal Constant-$15$ Ceilings (Null and Non-Null Minima).}
At any strict local minimum (null or non-null) of $E_{\mathrm{rms}}^2$ at the center of $B_R(0)$:
\begin{align}
\label{eq:const15}
\frac{\Tr(\mK_{\mathrm{DEP}})}{P_J} &\le \frac{15\,\eps_m a^3 |\mathrm{Re}[\KCM]|}{\sigma R^5} \quad (\text{DC or AC}), \\
\frac{\sum_{i=1}^3 \omega_i^2}{\langle U_E \rangle_t} &\le \frac{15\, q^2}{2\pi \eps_0 m^2 \Omega_{\mathrm{drive}}^2 R^5} \quad (\text{AC, }\Omega_{\mathrm{drive}}>0). \nonumber
\end{align}
(Against total LC energy $U_{\mathrm{EM}} = 2\langle U_E\rangle_t$ of a single-phase resonator, the RF prefactor is $\frac{15 q^2}{4\pi\eps_0 m^2\Omega_{\mathrm{drive}}^2 R^5}$.) Both ceilings hold for both the interior-ball resource $D_{\mathrm{int}} := R^{-5}\int_{B_R}|\nabla\Phi|^2\,d^3x$ (i.e., $4\pi\Tr(M)/D_{\mathrm{int}} \le 15$) and the total physical domain resource $D_{\mathrm{tot}} := R^{-5}\int_\Omega|\nabla\Phi|^2\,d^3x \ge D_{\mathrm{int}}$ (entering $P_J$ and $\langle U_E\rangle_t$ in \eqref{eq:const15}), with two cleanly separated equality characterizations:
(1) for the \emph{interior-ball resource} $D_{\mathrm{int}}$, equality $4\pi\Tr(M)/D_{\mathrm{int}} = 15$ holds if and only if $\Phi|_{B_R} = p_2 + \text{const}$ is a pure $\ell=2$ field-null spherical quadrupole in $B_R$ (with $M \succ 0$), for \emph{any} $\Omega \supseteq B_R$ (realizable as prescribed continuous Dirichlet boundary data on $\partial B_R$, whereas realizable finite equipotential electrodes introduce higher multipoles and exterior field energy); and
(2) for the \emph{total-domain resources} ($D_{\mathrm{tot}}$, $P_J$, $\langle U_E\rangle_t$ in \eqref{eq:const15}), equality holds if and only if, in addition, $\nabla\Phi \equiv 0$ on $\Omega\setminus B_R$---which on the connected harmonic domain $\Omega$ holds if and only if $\Omega = B_R$ (on any strictly larger connected harmonic domain $\Omega \supsetneq B_R$, harmonic unique continuation forces $\int_{\Omega\setminus B_R}|\nabla\Phi|^2\,d^3x > 0$ for every nonconstant $\Phi$, making \eqref{eq:const15} strictly $<15$; without connectedness, an auxiliary component carrying constant $\Phi$ would preserve equality). At every non-null minimum ($\nabla\Phi(0)\neq 0$), nonzero dipole energy makes both the $D_{\mathrm{int}}$ and $D_{\mathrm{tot}}$ inequalities strict ($<15$), with $15$ a sharp supremum for $D_{\mathrm{int}}$ (and for $D_{\mathrm{tot}}$ when $\Omega = B_R$)---approached in single-phase along a family with $M\succ 0$ tending toward degeneracy ($|\vE_0|\to 0$ and octupole coupling $u\to 0^+$ together, not merely $|\vE_0|\to 0$ at fixed $M$), and in two-phase directly as $|\vE_{0,R}|\to 0$ with $\vE_{0,I}=0$ and $H_R\vE_{0,R}=0$.

\item \textbf{Global Single-Phase vs.\ Two-Phase Quadrature Optimized-Metric Ratios (All $\ell \ge 1$, Null and Non-Null; Ideal Interior-Ball vs.\ Total Domain).}
Set $D_{\mathrm{int}} := R^{-5}\int_{B_R}|\nabla\Phi|^2\,d^3x$ (the ideal interior-ball resource normalization, coinciding with total physical energy when $\Omega = B_R$, while $D_{\mathrm{tot}} := R^{-5}\int_\Omega|\nabla\Phi|^2\,d^3x \ge D_{\mathrm{int}}$ on every $\Omega \supseteq B_R$), $M := \frac{1}{2}D^2(|\nabla\Phi|^2)(0) \succ 0$ ($R=1$), and $\alpha := \frac{5}{\sqrt{7}}$.
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
\item \emph{Universal multi-phase lower bounds (every $\Omega \supseteq B_R$) and simultaneous ideal two-phase attainment ($\Omega = B_R$):} Every harmonic trap surrounding $B_R(0)$ obeys the universal physical total-domain lower bounds
\begin{equation}
\label{eq:quad-opt}
\langle |\vx|^2 \rangle_{\mathrm{th}} \cdot P_J \ge \frac{3 k_B T\, \sigma R^5}{5\,\eps_m a^3 |\mathrm{Re}[\KCM]|}, \qquad
\langle |\vx|^2 \rangle_{\mathrm{ZPF}} \cdot \langle U_E\rangle_t^{1/2} \ge \frac{3\hbar \Omega_{\mathrm{drive}}}{2|q|}\sqrt{\frac{2\pi\eps_0 R^5}{5}}
\end{equation}
(implied via $D_{\mathrm{tot}} \ge D_{\mathrm{int}}$ by the ideal interior-ball bounds
\[
D_{\mathrm{int}}\Tr(M^{-1})\ge\frac{12\pi}{5}, \quad
D_{\mathrm{int}}^{1/2}\Tr(M^{-1/2})\ge 6\sqrt{\frac{\pi}{5}}, \quad
\frac{\det(M)^{1/3}}{D_{\mathrm{int}}/\pi}\le \frac{5}{4}, \quad
\frac{\lambda_{\min}(M)}{D_{\mathrm{int}}/\pi}\le \frac{5}{4};
\]
on any connected $\Omega \supsetneq B_R$, \eqref{eq:quad-opt} is strict by unique continuation, assuming $T > 0$ for the thermal bound). All four ideal interior-ball bounds (and \eqref{eq:quad-opt} when $\Omega = B_R$ with prescribed continuous Dirichlet data on $\partial B_R$) are attained simultaneously by the exact 3D-isotropic pure $\ell=2$ two-phase quadrature potential $\Phi_R = \frac{1}{2}(x^2 - \frac{1}{2}y^2 - \frac{1}{2}z^2)$, $\Phi_I = \frac{\sqrt{3}}{4}(y^2 - z^2)$ ($H_R^2 + H_I^2 = I_3$).
\item \emph{Global single-phase penalties (ideal interior-ball normalization $D = D_{\mathrm{int}}$, exact closed-form non-null optima):} Under $D = D_{\mathrm{int}}$ (which coincides with $D_{\mathrm{tot}}$ when $\Omega = B_R$, while remaining well-defined on any $\Omega \supseteq B_R$), comparing the global optimum over all single-phase real harmonic potentials $\Phi=\Phi_R$ ($\Phi_I\equiv 0$) with a strict local minimum of $|\nabla\Phi_R|^2$ at $0$ against two-phase quadrature yields:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item Thermal variance incurs an \textbf{exact global $3/2$ penalty}: the field-null optimum is $D_{\mathrm{int}}\Tr(M^{-1}) = \frac{18\pi}{5}$ ($= 3.6\pi$), while every non-null trap satisfies
\[
\frac{D_{\mathrm{int}}\Tr(M^{-1})}{\pi} \ge \frac{4}{15}\!\left(2 + \sqrt{1+\alpha}\right)^2 = 3.6505635679\ldots > 3.650563 > \frac{18}{5}.
\]
\item Quantum zero-point variance incurs an \textbf{exact global $\frac{5\sqrt{2}}{6} \approx 1.17851$ ($+17.85\%$) penalty}: field-null optimum $D_{\mathrm{int}}^{1/2}\Tr(M^{-1/2}) = \sqrt{10\pi}$ ($\approx 5.604991$), while every non-null trap satisfies
\[
D_{\mathrm{int}}^{1/2}\Tr(M^{-1/2}) \ge 2\sqrt{\frac{\pi}{15}}\!\left(2 + (1+\alpha)^{1/3}\right)^{3/2} = 5.8000386582\ldots > 5.800038 > \sqrt{10\pi}.
\]
\item Stiffness determinant incurs an \textbf{exact global $2\times$ penalty}: the field-null optimum is
\[
\frac{\det(M)^{1/3}}{D_{\mathrm{int}}/\pi} = \frac{5}{4\cdot 2^{1/3}} \approx 0.992126,
\]
while every non-null trap satisfies
\[
\frac{\det(M)^{1/3}}{D_{\mathrm{int}}/\pi} \le \frac{5}{4(1+\alpha)^{1/3}} = 0.8775791511\ldots < 0.877580 < \frac{5}{4\cdot 2^{1/3}}.
\]
\end{itemize}
(Because $D_{\mathrm{tot}} \ge D_{\mathrm{int}}$, each single-phase variance lower bound and determinant upper bound also holds for total physical $P_J$ and $\langle U_E\rangle_t$ on every $\Omega \supseteq B_R$, whereas exact optimized ratios on a fixed larger domain $\Omega \supsetneq B_R$ depend additionally on $D_{\mathrm{tot}}/D_{\mathrm{int}}$.)
\item \emph{Non-null single-phase weakest-axis advantage (ideal interior-ball normalization $D = D_{\mathrm{int}}$):} Comparing class-wide global optima under $D = D_{\mathrm{int}}$, field-null single-phase cages obey $\lambda_{\min}(M)/(D_{\mathrm{int}}/\pi) \le 5/8 = 0.625$, whereas the weakest-axis-optimal non-null dipole, quadrupole, and octupole cage strictly beats every field-null single-phase cage by the exact factor $\frac{6}{3 + 5/\sqrt{7}} - 1$ ($\approx +22.7038\%$; whereas non-null cages optimized for other metrics, such as the thermal-optimal non-null trap in Table~\ref{tab:law5-cages} with $0.5962 < 0.625$, need not exceed $5/8$):
\begin{equation}
\label{eq:nonnull-lmin}
\max_{\text{all single-phase}} \frac{\lambda_{\min}(M)}{D_{\mathrm{int}}/\pi} = \frac{15}{4(3+\alpha)} = \frac{315 - 75\sqrt{7}}{152} = 0.7668990241\ldots > \frac{5}{8} = 0.625.
\end{equation}
\end{enumerate}

\item \textbf{Finite-Size Non-Rayleigh 3D Dielectric Body Energy-Change Laws (Classical Specializations Paired with Parts~(a)--(b)).}
\emph{(Whereas parts~(a)--(b) establish new constant-$15$ and all-multipole single-phase optimization laws, the fixed-voltage variational assertions below specialize classical coated-sphere \cite{Milton2002} and conductivity-monotonicity \cite{Brander2018} principles to finite-size trapping in any open domain $\Omega\subset\R^3$ given a finite-energy Dirichlet boundary extension $\psi_V \in \mathcal{D}^{1,2}(\Omega)$. Define the affine admissible class $\mathcal{A}_V := \psi_V + \mathcal{D}_0^{1,2}(\Omega)$, carrying the prescribed boundary values of $\psi_V$ modulo the zero-trace space $\mathcal{D}_0^{1,2}(\Omega) := \overline{C_c^\infty(\Omega)}^{\|\nabla\cdot\|_{L^2(\Omega)}}$ (which requires no boundary trace operator on arbitrary open $\Omega$ and coincides with $\{\psi\in\mathcal{D}^{1,2}(\Omega) : \psi|_{\partial\Omega}=V\}$ on domains admitting a standard trace-kernel theorem, e.g., bounded Lipschitz domains). For any measurable body $\cP \subset \Omega$ with uniform permittivity $\eps_p \ge 0$ in ambient $\eps_m > 0$ ($\eps_{\cP} := \eps_p\mathbf{1}_{\cP} + \eps_m\mathbf{1}_{\Omega\setminus\cP}$), define the unperturbed and perturbed electrostatic co-energies $U_0^* := \inf_{\psi\in\mathcal{A}_V}\frac{1}{2}\int_\Omega \eps_m|\nabla\psi|^2\,d^3x < \infty$ (with unique harmonic minimizer $\phi_0 \in \mathcal{A}_V$ and field $\vE_0 = -\nabla\phi_0$) and $U^*[\cP] := \inf_{\psi\in\mathcal{A}_V}\frac{1}{2}\int_\Omega \eps_{\cP}|\nabla\psi|^2\,d^3x$, and the effective trapping energy change $\Delta U_{\mathrm{eff}}[\cP] := U_0^* - U^*[\cP]$. Testing with $\phi_0 \in \mathcal{A}_V$ yields $0 \le U^*[\cP] \le \max(1, \eps_p/\eps_m)\,U_0^* < \infty$, avoiding $\infty - \infty$ subtractions; in particular $U^*[\cP] \le U_0^*$ for $0 \le \eps_p \le \eps_m$, whereas $U^*[\cP] \ge U_0^*$ when $\eps_p > \eps_m$. These laws hold independently of the strict local trapping-minimum hypotheses of parts~(a)--(b), and part~(i) uses a pure axisymmetric $\ell$-pole background potential.)}
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
\item \emph{Concentric spherical-shell multipole energy-change identity:} For a concentric homogeneous dielectric sphere $B_a \subset B_R$ ($a\in(0,R)$, $\eps_p \ge 0$, $\eps_m > 0$) under prescribed axisymmetric $\ell$-pole Dirichlet boundary potential $\phi|_{r=R} = -A_\ell R^\ell P_\ell(\cos\theta)$ ($\ell \ge 1$; cf.\ \cite[Ch.~7]{Milton2002}), the exact co-energy change $\Delta U_\ell := U_0^* - U^*$ is
\begin{equation}
\label{eq:finite-sphere}
\Delta U_\ell = \frac{-2\pi\eps_m a^{2\ell+1} K_{\mathrm{CM},\ell} A_\ell^2}{1 - K_{\mathrm{CM},\ell} (a/R)^{2\ell+1}}, \qquad K_{\mathrm{CM},\ell} := \frac{\ell(\eps_p - \eps_m)}{\ell\eps_p + (\ell+1)\eps_m},
\end{equation}
with infinite-domain ($R\to\infty$) reference energy $\Delta U_{\ell,\infty} := -2\pi\eps_m a^{2\ell+1} K_{\mathrm{CM},\ell} A_\ell^2$. Whenever $\eps_p \neq \eps_m$ and $A_\ell \neq 0$, the normalized finite-size shell factor is $\Delta U_\ell/\Delta U_{\ell,\infty} = (1 - K_{\mathrm{CM},\ell}(a/R)^{2\ell+1})^{-1}$. In particular: for the dipole ($\ell = 1$, $\phi_0 = -E_1 z$, $A_1 = E_1$), $K_{\mathrm{CM},1} = \KCM = (\eps_p-\eps_m)/(\eps_p+2\eps_m)$ and $\Delta U_{1,\infty} = U_{\mathrm{Rayleigh}} = -2\pi\eps_m a^3 K_{\mathrm{CM},1} E_1^2$ (insulator $\eps_p=0$: $(1+\frac{1}{2}(a/R)^3)^{-1}$); for the axisymmetric quadrupole ($\ell = 2$, $\phi_0 = A_2(\frac{1}{2}\rho^2 - z^2) = -A_2 r^2 P_2(\cos\theta)$ with zero center field), $K_{\mathrm{CM},2} = 2(\eps_p-\eps_m)/(2\eps_p+3\eps_m)$ and $\Delta U_{2,\infty} = -2\pi\eps_m a^5 K_{\mathrm{CM},2} A_2^2$.
\item \emph{Arbitrary finite-size 3D dielectric body $\cP \subset \Omega$ ($0 < \eps_p < \eps_m$):} For any measurable body $\cP \subset \Omega$ with uniform permittivity $0 < \eps_p < \eps_m$ in a fixed-voltage cage with unperturbed harmonic field $\vE_0 = -\nabla\phi_0$ (linear scalar specialization of \cite[Lemma~2.9]{Brander2018}),
\begin{equation}
\label{eq:dirichlet-thomson}
\frac{1}{2}(\eps_m - \eps_p)\int_{\cP} |\vE_0|^2 \, d^3x \;\le\; \Delta U_{\mathrm{eff}}[\cP] \;\le\; \frac{\eps_m(\eps_m - \eps_p)}{2\eps_p}\int_{\cP} |\vE_0|^2 \, d^3x.
\end{equation}
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{corollary}[Domain Monotonicity and Inscribed/Circumscribed Sphere Sandwich]
\label{cor:domain-mono}
Let $\Omega \subset \R^3$ be a fixed-voltage cage with a finite-energy Dirichlet boundary extension $\psi_V \in \mathcal{D}^{1,2}(\Omega)$ and affine admissible class $\mathcal{A}_V := \psi_V + \mathcal{D}_0^{1,2}(\Omega)$ (ensuring $0 \le U^*[\cP] \le U_0^* < \infty$ for $0 \le \eps_p < \eps_m$) and let $\cP_1 \subset \cP_2 \subset \Omega$ be measurable bodies with uniform permittivity $0 \le \eps_p < \eps_m$ (including ideal insulators $\eps_p = 0$) in ambient permittivity $\eps_m > 0$. Then $U^*[\cP_2] \le U^*[\cP_1]$, so $\Delta U_{\mathrm{eff}}[\cP_1] \le \Delta U_{\mathrm{eff}}[\cP_2]$. In particular, for any body $\cP$ satisfying $B_{r_{\mathrm{in}}} \subset \cP \subset B_{r_{\mathrm{out}}} \subset B_R$ with $0 < r_{\mathrm{in}} \le r_{\mathrm{out}} < R$ inside a spherical dipolar cage $\partial B_R$ (extending to $r_{\mathrm{out}} = R$ by continuity),
\begin{equation}
\label{eq:sphere-sandwich}
\Delta U_{\mathrm{eff}}[B_{r_{\mathrm{in}}}] \;\le\; \Delta U_{\mathrm{eff}}[\cP] \;\le\; \Delta U_{\mathrm{eff}}[B_{r_{\mathrm{out}}}],
\end{equation}
with both endpoints given explicitly by \eqref{eq:finite-sphere} (remaining finite even at $\eps_p = 0$, where \eqref{eq:dirichlet-thomson}'s upper bound diverges).
\end{corollary}

\section{Scope and open questions}
\label{sec:scope}

The bounds hold under the hypotheses stated in the theorems. The following effects lie outside them:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Curvature and finite-strain elasticity:} Theorem~\ref{thm:law1}(c) requires $1/C$-concavity along the linear displacement ray $s\mapsto s\vu_*$ (automatic for rigid translation in an unobstructed homogeneous half-space above a flat counter-electrode or uniform $H \ge 0$ parallel-surface offsets when the offset ray is linear); as demonstrated by the coaxial cylinder, negative curvature ($H = -1/a < 0$) destroys global $1/C$-concavity for \emph{every} $b/a > 1$ ($(1/C)''(a) = +\frac{1}{2\pi\eps a^2} > 0$), turns $C''(a)$ negative for $b/a > e^2$, and directly violates the $p=2$ ceilings ($C/C_0 = 1.5259 > 3/2$ at $\ln(b/a_0)=0.1$). Similarly, finite-extensibility hyperelastic laws (e.g., Gent elastomers) can arrest pull-in before contact, whereas Theorem~\ref{thm:law1}(c)(3) proves that under contact-divergence $C'(u)\to\infty$, no finite-degree positive-coefficient polynomial strain-stiffening can do so.
\item \emph{Dispersion forces and nanoscale contact:} At sub-100\,nm separations, retarded Casimir and van der Waals attractions add singular short-range surface potentials outside pure Maxwell electrostatics.
\item \emph{AC electrothermal convection and self-heating:} Theorem~\ref{thm:law5} assumes uniform medium conductivity $\sigma$ and permittivity $\eps_m$ inside $B_R$; strong Joule self-heating induces $\nabla\sigma(T)$ and AC electrothermal fluid drag \cite{Ramos1998}, which competes against nDEP holding forces.
\end{enumerate}

Four questions remain open.

\medskip
\noindent\textbf{Open Question 8.1 (Sharp Curvature-Corrected 3D Pull-In Ceiling for $H < 0$).}
For a clamped 3D deformable plate or shell bending convexly into the gap ($H < 0$), what is the sharpest universal upper bound on $C[\vu_*]/C[0]$ and $V_{\mathrm{PI}}^2$ incorporating the exact negative-curvature integral $\int_{\Gamma_1}\eps E_1^2 H v_n^2\,dS$?

\medskip
\noindent\textbf{Open Question 8.2 (Two-Body Convex 3D Pull-In and Electrostatic Adhesion).}
Does global inverse-capacitance concavity $(1/C)'' \le 0$ extend to the relative approach of two arbitrary \emph{curved} 3D convex conductors along their line of closest approach in $\R^3$ (grounded at infinity, or with opposite potentials $\pm V/2$), or does a counterexample exist for slender prolate bodies?

\medskip
\noindent\textbf{Open Question 8.3 (Exact Nonlinear Dynamic Pull-In with Finite Damping and Multi-DOF Escape).}
Under the energy-dissipation inequality $\cK[\dot{\vu}]+\cE_V[\vu] \le \cE_V[0]$, Theorem~\ref{thm:law4} establishes the guaranteed-safe energetic lower bound $V_{\mathrm{dyn}} \le V_{\mathrm{dyn}}^{\mathrm{traj}}(\cD)$ valid for all passive damping $\cD \ge 0$ (exact in 1 DOF at $\cD=0$ under the single-sided launch and directional accessibility hypothesis---$C'(0)>0$, $C(u)>C(0)$, and sublevel opening on the launched side---whereas multi-DOF and symmetric $C'(0)=0$ systems exhibit strict separation $V_{\mathrm{dyn}} < V_{\mathrm{dyn}}^{\mathrm{traj}}(0)$). What exact variational principle characterizes $V_{\mathrm{dyn}}^{\mathrm{traj}}(\gamma)$ as a function of finite squeeze-film or viscous damping $\gamma > 0$ in 3D?

\medskip
\noindent\textbf{Open Question 8.4 (Optimal Finite-Size 3D Non-Rayleigh Dielectric Shape in a Quadrupole Cage).}
Beyond the exact spherical-shell formula \eqref{eq:finite-sphere}, the two-sided Dirichlet--Thomson bounds \eqref{eq:dirichlet-thomson}, and Corollary~\ref{cor:domain-mono}, which 3D dielectric shape $\cP \subset B_R$ of fixed volume maximizes the finite-size nDEP trapping stiffness per unit Ohmic Joule power?

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix
\section{Proofs}
\label{app:proofs}

\subsection{Static pull-in}
\label{app:proof1}

\begin{proof}[Proof of Theorem~\ref{thm:law1}]
\textbf{Step 1 (Pullback to fixed reference domain).} For $|t|\,\mathrm{Lip}_{\R^3}(\vxi) < 1$, $T_t(\vx) = \vx + t\vxi(\vx)$ is a global bi-Lipschitz homeomorphism of $\R^3$ mapping $\Omega := \Omega(\vu)$ onto $\Omega_t$, fixing $\Gamma_0$, and either preserving $\Gamma_{\mathrm{ins}}$ identically to all orders ($T_t(\Gamma_{\mathrm{ins}}) = \Gamma_{\mathrm{ins}}$ in case~(1)) or mapping $\Gamma_{\mathrm{ins}}$ onto the tangentially stretched flat insulating boundary $\Gamma_{\mathrm{ins}}(t) = T_t(\Gamma_{\mathrm{ins}})$ in case~(2). Changing variables $\mathbf{y} = T_t(\vx)$ with $\hat{\psi}(\vx) := \psi(T_t(\vx))$ yields
\[
C(t) = \inf_{\substack{\hat{\psi}\in \mathcal{D}^{1,2}(\Omega) \\ \hat{\psi}|_{\Gamma_0}=0,\;\hat{\psi}|_{\Gamma_1}=1}} \cJ(t,\hat{\psi}), \qquad \cJ(t,\hat{\psi}) := \int_\Omega \eps \langle A(t)\nabla\hat{\psi}, \nabla\hat{\psi}\rangle \, d^3x,
\]
where $A(t) := \det(DT_t)(DT_t)^{-1}(DT_t)^{-T}$.

\textbf{Step 2 (Matrix Taylor expansion).} Setting $M := D\vxi$, the cofactor expansion $\det(I + tM) = 1 + t\Tr(M) + \frac{t^2}{2}((\Tr M)^2 - \Tr(M^2)) + O(t^3)$ and Neumann series $(I+tM)^{-1} = I - tM + t^2 M^2 + O(t^3)$ give $A(t) = I + t A_1 + \frac{t^2}{2} A_2 + O(t^3)$ in $L^\infty(\Omega;\R^{3\times 3})$, with $A_1$ and $A_2$ as stated in (a)(i).

\textbf{Step 3 (Implicit function theorem and envelope differentiation).} By Lax--Milgram coercivity of $A(t)$ on $\mathcal{W}_0(\Omega)$ for small $|t|$ and the Banach-space implicit function theorem, the minimizer $\hat{\phi}(t) = \phi_1 + t\dot{\phi} + O(t^2)$ is $C^\infty$ into $\mathcal{D}^{1,2}(\Omega)$, where $\dot{\phi} \in \mathcal{W}_0(\Omega)$ solves $\int_\Omega \eps \nabla\dot{\phi}\cdot\nabla\eta\,d^3x = -\int_\Omega \eps\langle A_1\nabla\phi_1,\nabla\eta\rangle\,d^3x$ for all $\eta \in \mathcal{W}_0(\Omega)$ (automatically enforcing the natural Neumann condition on $\Gamma_{\mathrm{ins}}$). Differentiating $C(t) = \cJ(t,\hat{\phi}(t))$ using stationarity $D_{\hat{\psi}}\cJ(t,\hat{\phi}(t))[\dot{\phi}(t)]=0$ gives $C'(t) = \int_\Omega \eps\langle A'(t)\nabla\hat{\phi}(t),\nabla\hat{\phi}(t)\rangle\,d^3x$, yielding \eqref{eq:vol-C1} at $t=0$. Differentiating once more gives
\[
C''(0) = \int_\Omega \eps\langle A_2\nabla\phi_1,\nabla\phi_1\rangle\,d^3x + 2\int_\Omega \eps\langle A_1\nabla\phi_1,\nabla\dot{\phi}\rangle\,d^3x.
\]
Testing the weak equation for $\dot{\phi}$ with $\eta = \dot{\phi} \in \mathcal{W}_0(\Omega)$ replaces the second integral by $-2\int_\Omega \eps|\nabla\dot{\phi}|^2\,d^3x$, proving \eqref{eq:vol-C2}. Notice that \eqref{eq:vol-C1}--\eqref{eq:vol-C2} require only $\phi_1 \in \mathcal{D}^{1,2}(\Omega)$ and $\vxi \in W^{1,\infty}$, remaining finite on arbitrary Lipschitz MEMS geometries with $90^\circ$ corners where boundary traces $E_1$ fail to lie in $H^{1/2}(\Gamma_1)$.

\textbf{Step 4 (Reduction to smooth boundary Hadamard--DtN form).} When $\Gamma_1(\vu)$ is $C^{2,1}$ and separated from $\Gamma_0$ and $\Gamma_{\mathrm{ins}}$ with $\vxi \in C^{2,1}$ near $\Gamma_1(\vu)$, standard elliptic boundary regularity gives $\phi_1 \in C^{2,\alpha}$ up to $\Gamma_1$. The identity $\langle A_1\nabla\phi_1,\nabla\phi_1\rangle = \divg(|\nabla\phi_1|^2\vxi - 2(\vxi\cdot\nabla\phi_1)\nabla\phi_1) + 2(\vxi\cdot\nabla\phi_1)\Delta\phi_1$ (with $\Delta\phi_1 = 0$ and $\nabla\phi_1 = E_1\vn$ on $\Gamma_1$) integrates by parts to \eqref{eq:had-C1}. For $C''$, let $\phi' := \dot{\phi} - \vxi\cdot\nabla\phi_1$ be the Eulerian shape derivative ($\Delta\phi' = 0$ in $\Omega$, $\phi'|_{\Gamma_0}=0$, $\phi'|_{\Gamma_1} = -E_1 v_n$, $\partial_n\phi'|_{\Gamma_{\mathrm{ins}}}=0$). Localizing the pullback near the moving $C^{2,1}$ boundary $\Gamma_1(\vu)$ (via local $H^2$/$C^{2,\alpha}$ estimates on material difference quotients before differentiating the normal trace, consistent with the general second-variation structure theorem and Dirichlet-energy boundary calculus of \cite[Ch.~5, \S5.3 \& \S5.9]{HenrotPierre2018} and \cite[Ch.~9]{DelfourZolesio2011}), differentiating $C'(t) = -\int_{\Gamma_1(t)} \eps (\partial_{n_t}\phi_1(t))^2 (\vxi\cdot\vn_t)\,dS_t$ yields three terms: (1) the Eulerian potential response $-2\int_{\Gamma_1}\eps E_1 (\partial_n\phi') v_n\,dS = +2\langle \Lambda_\Omega(E_1 v_n), E_1 v_n\rangle$; (2) normal variation of $E_1^2$ and surface area element, $-2\int_{\Gamma_1}\eps E_1(\partial_{nn}\phi_1)v_n^2\,dS - \int_{\Gamma_1}\eps E_1^2 H v_n^2\,dS = +\int_{\Gamma_1}\eps E_1^2 H v_n^2\,dS$ (using $\Delta\phi_1 = \partial_{nn}\phi_1 + H E_1 = 0$ on $\Gamma_1$); and (3) normal rotation and tangential transport, $+\int_{\Gamma_1}\eps E_1^2(2(\nabla_{\Gamma_1}v_n)\cdot\vv_\tau - \II(\vv_\tau,\vv_\tau))\,dS$. Summing yields \eqref{eq:had-C2}. Under the single-hyperplane hypothesis of part~(a)(ii)(2), because $\Omega(\vu)$ lies strictly on one side of $P$ and $\vxi\cdot\vn_P = 0$ on $P$, for $|t|\,\mathrm{Lip}_{\R^3}(\vxi) < 1$ we have $x_n + t\xi_n(\vx) \ge (1 - |t|\,\mathrm{Lip}_{\R^3}(\vxi))x_n > 0$ on $\{x_n > 0\}$, so $T_t(\Omega(\vu)) = \Omega_t$ stays strictly on the same side of $P$ and $\widetilde{T}_t = I + t\widetilde{\vxi}$ is a global bi-Lipschitz homeomorphism of $\R^3$ ($\mathrm{Lip}_{\R^3}(\widetilde{\vxi}) \le \mathrm{Lip}_{\R^3}(\vxi)$) commuting with $R_P$ that maps $\widetilde{\Omega}(\vu)$ onto the $R_P$-invariant pure-Dirichlet domain $\widetilde{\Omega}_t = \Omega_t \cup \Gamma_{\mathrm{ins}}(t) \cup R_P(\Omega_t)$. Restricting the unique (hence $R_P$-even) Dirichlet minimizer $\widetilde{\phi}_1(t)$ on $\widetilde{\Omega}_t$ to $\Omega_t$ gives $C(t) \le \frac{1}{2}\widetilde{C}(t)$; conversely, extending $\phi_1(t) \in \mathcal{D}^{1,2}(\Omega_t)$ evenly across the flat open patch $\Gamma_{\mathrm{ins}}(t) \subset P$ produces zero trace jump and an admissible trial function in $\mathcal{D}^{1,2}(\widetilde{\Omega}_t)$, giving $\widetilde{C}(t) \le 2C(t)$. Hence $\widetilde{C}(t) = 2C(t)$ and $\widetilde{\phi}_1(t)|_{\Omega_t} = \phi_1(t)$ for all small $|t|$, and the identical variational sandwich for the even datum $\widetilde{E}_1\widetilde{v}_n$ yields $\langle\Lambda_{\widetilde{\Omega}}(\widetilde{E}_1\widetilde{v}_n),\widetilde{E}_1\widetilde{v}_n\rangle = 2\langle\Lambda_{\Omega}(E_1 v_n),E_1 v_n\rangle$. Multiplying $\widetilde{\vxi}$ by an $R_P$-even cutoff $\chi \in C_c^\infty$ equal to $1$ near $\widetilde{\Gamma}_1(\vu)$ and supported away from $\widetilde{\Gamma}_0$ yields $\chi\widetilde{\vxi} \in C_c^{2,1}(\R^3;\R^3)$ generating the identical $\widetilde{\Omega}_t$ and $\widetilde{C}(t)$ for all small $|t|$; applying Case~(1) above to the pure-Dirichlet $C^{2,1}$ boundary $\widetilde{\Gamma}_1(\vu)$ and dividing by $2$ (noting $\Gamma_1(\vu)\cap P$ has zero surface measure and every integrand in \eqref{eq:had-C1}--\eqref{eq:had-C2} is $R_P$-even) yields \eqref{eq:had-C1}--\eqref{eq:had-C2} identically with no edge singularity. (As a consistency check, for rigid translation of an isolated sphere of radius $R$ where $H = -2/R$ and $\Lambda_1 = 2\eps/R$, the pure normal part $2\Lambda_1 + \eps H = +2\eps/R$ is cancelled identically by the tangential terms $-2\eps/R$, preserving $C''=0$.)

\textbf{Step 5 (Degree-$p$ stability inequality).} At a second-order-stable nonzero equilibrium $\vu_* \neq 0$ ($V \neq 0$), strict convexity of $U_{\mathrm{el}}$ gives $D U_{\mathrm{el}}[\vu_*](\vu_*) > 0$, so $D\cE_V[\vu_*](\vu_*)=0$ gives $C'[\vu_*](\vu_*) = \frac{2}{V^2} D U_{\mathrm{el}}[\vu_*](\vu_*) > 0$. Second-order stability $D^2\cE_V[\vu_*](\vu_*,\vu_*) \ge 0$ and \eqref{eq:deg-p-cond} then yield
\[
\frac{1}{2} V^2 C''[\vu_*](\vu_*,\vu_*) \le D^2 U_{\mathrm{el}}[\vu_*](\vu_*,\vu_*) \le (p-1) D U_{\mathrm{el}}[\vu_*](\vu_*) = \frac{p-1}{2} V^2 C'[\vu_*](\vu_*).
\]
Dividing by $\frac{1}{2}V^2 > 0$ proves \eqref{eq:stab-mult}.

\textbf{Step 6 (Global $1/C$-concavity via Beppo-Levi $\mathcal{D}^{1,2}$ flat-plane frame shift and normal flow).}
Under (c)(i), because $\Gamma_{\mathrm{ins}} = \emptyset$, shifting $\R^3$ by $+u\mathbf{e}_z$ keeps $\mathcal{B}_1$ fixed and moves only the flat grounded plane to $\Gamma_0(u) = \{z=u\}$, leaving $C(u)$ invariant on the unobstructed half-space $\widetilde{\Omega}(u) := \{z>u\}\setminus\overline{\mathcal{B}_1}$. Let $\phi_1(u) \in \mathcal{D}^{1,2}(\widetilde{\Omega}(u))$ be the unique finite-energy harmonic potential ($\phi_1|_{\Gamma_0(u)}=0$, $\phi_1|_{\partial\mathcal{B}_1}=1$, $\phi_1(\vx)\to 0$ as $|\vx|\to\infty$). By odd reflection across $\Gamma_0(u)$, $\phi_1$ extends harmonically outside $\mathcal{B}_1 \cup \mathcal{B}_1^*$ with zero net charge, yielding uniform dipole decay $\phi_1(\vx)=O(r^{-2})$, $|\nabla\phi_1(\vx)|=O(r^{-3})$, and $|D^2\phi_1(\vx)|=O(r^{-4})$ as $r=|\vx|\to\infty$. Since $\delta := g_0 - u > 0$, $\phi_1$ is $C^\infty$ up to $\Gamma_0(u)$ and $E_0 := \partial_z\phi_1|_{\Gamma_0(u)} = -\partial_n\phi_1|_{\Gamma_0(u)} > 0$ ($\vn = -\mathbf{e}_z$ outward to $\widetilde{\Omega}(u)$) satisfies $E_0 = O(\rho^{-3}) \in H^1(\Gamma_0(u))\cap L^\infty(\Gamma_0(u))$.
Choosing a smooth cutoff $\chi(z)$ equal to $1$ on $|z-u|\le \delta/3$ and $0$ on $|z-u|\ge 2\delta/3$, set $\vxi(\vx) = \chi(z)\mathbf{e}_z$. Notice that the companion field $\tilde{\vxi}(\vx) := (\chi(z)-1)\mathbf{e}_z$ vanishes identically on $\Gamma_0(u)$ (fitting part~(a)(i)), shifts $\mathcal{B}_1$ rigidly by $-t\mathbf{e}_z$ (producing the same $C(u+t)$ by translation invariance), and shares the identical gradient $D\tilde{\vxi} = D\vxi$ and volume tensor $A_1$. Integrating the $\vxi$-divergence identity by parts in \eqref{eq:vol-C1} on $\widetilde{\Omega}(u)\cap B_R$ and letting $R\to\infty$ (hemisphere flux $O(R^{-4})\to 0$) yields $C'(u) = \int_{\Gamma_0(u)} \eps E_0^2\,dS > 0$. The Eulerian shape derivative $\phi' := \dot{\phi} - \chi(z)\partial_z\phi_1$ lies in $\mathcal{D}^{1,2}(\widetilde{\Omega}(u))$, is harmonic in $\widetilde{\Omega}(u)$, vanishes on $\partial\mathcal{B}_1$, obeys $\phi'|_{\Gamma_0(u)} = -E_0$, and decays as $O(r^{-2})$ ($|\nabla\phi'|=O(r^{-3})$). Since $\phi_1\equiv 0$ on the flat plane $\Gamma_0(u)$ implies $\partial_{zz}\phi_1 = -\Delta_{xy}\phi_1 = 0$, differentiating $C'(u)$ and applying Green's identity on $\widetilde{\Omega}(u)\cap B_R$ ($R\to\infty$, hemisphere flux $O(R^{-3})\to 0$) gives
\[
C''(u) = 2\int_{\Gamma_0(u)} \eps(\partial_z\phi_1)(\partial_z\phi')\,dS
= 2\int_{\Gamma_0(u)} \eps(-\phi')(-\partial_n\phi')\,dS
= 2\int_{\widetilde{\Omega}(u)} \eps|\nabla\phi'|^2\,d^3x.
\]
Directly pairing $\phi_1, \phi' \in \mathcal{D}^{1,2}(\widetilde{\Omega}(u))$ via Green's identity (testing weak harmonicity of $\phi_1, \phi'$ against $\dot{\phi} = \phi' + \chi(z)\partial_z\phi_1 \in \mathcal{W}_0(\widetilde{\Omega}(u))$ localizes Green's identity to the smooth strip $\{u \le z \le u + 2\delta/3\}$ away from $\partial\mathcal{B}_1$, using $\Delta\phi_1 = 0$, $\phi'|_{\partial\mathcal{B}_1}=0$, and $O(R^{-3})$ hemisphere decay) gives
\[
\int_{\widetilde{\Omega}(u)} \eps \nabla\phi_1\cdot\nabla\phi'\,d^3x
= \int_{\Gamma_0(u)} \eps \phi'\,\partial_n\phi_1\,dS
= \int_{\Gamma_0(u)} \eps(-E_0)(-E_0)\,dS = C'(u).
\]
Applying Cauchy--Schwarz in $L^2(\widetilde{\Omega}(u);\R^3)$ to $\nabla\phi_1$ and $\nabla\phi'$ yields $(C'(u))^2 \le C(u)\cdot\frac{1}{2}C''(u)$, proving \eqref{eq:invC-conc} (strictly for bounded $\mathcal{B}_1$, since equality $\nabla\phi' = \lambda\nabla\phi_1$ with $\phi'|_{\partial\mathcal{B}_1}=0$ would force $\phi' = \lambda(\phi_1-1)$, which cannot vanish at $\infty$ for $\lambda\neq 0$).
Under (c)(ii), in case~(2) the $C^{3,1}$ $R_P$-invariant surface $\widetilde{\Gamma}_1$ admits a $C^{2,1}$ $R_P$-equivariant nearest-point projection $\pi$ and outward unit normal $\widetilde{\vn}$ on a tubular neighborhood, so $\widetilde{\vxi}(\vx) := \chi(\vx)\,\widetilde{v}_n(\pi(\vx))\,\widetilde{\vn}(\pi(\vx))$ (with $R_P$-even $\chi \in C_c^\infty$) belongs to $C_c^{2,1}(\R^3;\R^3)$ and is $R_P$-equivariant, fitting part~(a)(ii)(2) directly (and analogously in case~(1)). Cauchy--Schwarz on $\Lambda_\Omega$ gives $\langle\Lambda_\Omega(E_1 v_n),E_1 v_n\rangle \ge (C'(\vv))^2/C$, so \eqref{eq:had-C2} with $H\ge 0$ and $\vv_\tau=0$ gives $(1/C)''(0)\le 0$; along a constant-speed normal flow $\partial_s\mathbf{X} = h\vn_s$ ($\frac{Dh}{Ds}=0$), the acceleration $\mathbf{a} = h\frac{D\vn_s}{Ds}$ is purely tangential ($\mathbf{a}\cdot\vn_s=0$), so the same estimate holds for all $s\in[0,1]$.

\textbf{Step 7 (Sharp degree-$p$ ceilings, mixed $25/64$ attainment, and rigorous $L/g_0\to\infty$ first-fold convergence).} Combining \eqref{eq:invC-conc} at $s=1$ with \eqref{eq:stab-mult} gives $2(C'[\vu_*](\vu_*))^2/C[\vu_*] \le (p-1)C'[\vu_*](\vu_*)$, hence $2C'[\vu_*](\vu_*) \le (p-1)C[\vu_*]$. Concavity of $f(s) := 1/C[s\vu_*]$ along the linear ray $s \in [0,1]$ yields $f(0) \le f(1) - f'(1)$, i.e.,
\[
\frac{1}{C[0]} \le \frac{1}{C[\vu_*]} + \frac{C'[\vu_*](\vu_*)}{C[\vu_*]^2} \le \frac{1}{C[\vu_*]}\left(1 + \frac{p-1}{2}\right) = \frac{p+1}{2 C[\vu_*]},
\]
proving \eqref{eq:cap-ceil} from \eqref{eq:deg-p-cond} and linear-ray $1/C$-concavity, without homogeneity. For homogeneous degree-$p$ $U_{\mathrm{el}}$, Euler's theorem gives $U_{\mathrm{el}}[\vu_*] = \frac{1}{p} D U_{\mathrm{el}}[\vu_*](\vu_*) = \frac{1}{2p}V^2 C'[\vu_*](\vu_*)$, so $U_{\mathrm{el}}[\vu_*]/U_E[\vu_*] = \frac{1}{p} C'[\vu_*](\vu_*)/C[\vu_*] \le \frac{p-1}{2p}$, proving \eqref{eq:energy-ceil}. For mixed $U_{\mathrm{el}} = \frac{1}{2}a_2 + \frac{1}{4}a_4$ with $x := a_2/(a_2+a_4) \in [0,1]$, $D^2 U_{\mathrm{el}}(\vu,\vu)/D U_{\mathrm{el}}(\vu) = 3 - 2x$ and $U_{\mathrm{el}}/D U_{\mathrm{el}}(\vu) = (1+x)/4$, giving $U_{\mathrm{el}}/U_E \le \frac{1}{8}(1+x)(3-2x) \le \frac{25}{64}$, uniquely maximized at $x=1/4$ ($a_2 = \frac{1}{3}a_4$). On the parallel-plate cell $C(u) = \eps A/(g_0-u)$, marginal stability at $x=1/4$ requires $\frac{2u_*}{g_0-u_*} = 3 - 2x = \frac{5}{2}$, giving the distinct fold $u_*/g_0 = 5/9$, $C_*/C_0 = 9/4$ (achieved for $k_2 = \frac{25}{243}k_4 g_0^2$, where $(V^2)'(u) \propto (g_0-u)(9u-5g_0)(135u^2-6g_0 u+5g_0^2)$ has quadratic discriminant $-2664 < 0$, so $u_* = \frac{5}{9}g_0$ is the unique first turning point on $(0,g_0)$).
For 1-DOF translation $u \in [0,g_0)$, concavity of $f(u) = 1/C(u)$ with $f'(0) = -\alpha/C_0$ ($\alpha := C'_0/C_0 > 0$) gives $f(u) \le (1-\alpha u)/C_0$ and $-f'(u) \ge C'_0/C_0^2$, so $C(u) \ge C_0/(1-\alpha u)$ and $C'(u) \ge C'_0/(1-\alpha u)^2$ for all $u \in (0, g_0) \subseteq (0, 1/\alpha)$. Equilibrium $k u^{p-1} = \frac{1}{2}V^2 C'(u)$ then yields \eqref{eq:Vpi-ceil}, and termwise maximization yields the finite sum ceiling for positive-coefficient polynomials (with an interior turning point whenever $C'(u)\to+\infty$ as $u\to g_0^-$, and strictness of the sum bound for $m\ge 2$).

To prove limiting sharpness at the \emph{first} pull-in turning point as $L/g_0\to\infty$, consider a rigid square plate $\mathcal{B}_L(u) = [-L/2,L/2]^2\times[g_0-u,g_0-u+h]$ ($h>0$ fixed) above $\{z=0\}$ and normalize $\bar{c}_L(u) := C_L(u)/L^2$ for $u \in (-g_0,g_0)$ ($g := g_0 - u$). Restricting the Dirichlet energy of $\phi_{1,L}$ to $Q_L(u) := (-L/2,L/2)^2\times(0,g)$ and applying 1D Cauchy--Schwarz vertically gives $\bar{c}_L(u) \ge \eps/g$. Conversely, with $\rho(x,y) := \max(|x|-L/2,|y|-L/2,0)$ and $\eta(s) := \max(0,1-s)$, testing the Dirichlet minimum principle with $\psi_L(x,y,z) := \min(\frac{z}{\max(g,\rho)},1)\cdot\eta(\mathrm{dist}_\infty((x,y,z),Q_L(u)\cup\mathcal{B}_L(u))/L)$ yields $\frac{\eps}{g} \le \bar{c}_L(u) \le \frac{\eps}{g} + C_1\frac{\eps}{L}(1+\ln\frac{L}{g})$ ($L>\max(g_0,h)$, where $C_1$ depends on the fixed thickness ratio $h/g_0$), so $\bar{c}_L(u) \to \frac{\eps}{g_0-u}$ uniformly on every compact $[0,g_0-\delta]$. By Theorem~\ref{thm:law1}(c)(i), $f_L := 1/\bar{c}_L$ is concave on $(-g_0,g_0)$ and converges uniformly on compacta to $(g_0-u)/\eps$; squeezing $\frac{f_L(u)-f_L(u-\eta)}{\eta} \ge f_L'(u) \ge \frac{f_L(u+\eta)-f_L(u)}{\eta}$ yields uniform convergence $f_L'(u) \to -1/\eps$ and hence $\bar{c}_L'(u) \to \frac{\eps}{(g_0-u)^2}$ on $[0,g_0-\delta]$. For $\bar{c}_L''(u)$, part~(c)(i) already provides the lower bound $\bar{c}_L''(u) \ge 2(\bar{c}_L')^2/\bar{c}_L \to \frac{2\eps}{(g_0-u)^3}$. For the upper bound, testing the Dirichlet variational representation $\frac{1}{2}C_L''(u) = \inf\{\int_{\widetilde{\Omega}_L}\eps|\nabla w|^2\,d^3x : w|_{\partial\mathcal{B}_L}=0,\; w|_{\Gamma_0(u)}=-E_{0,L}\}$ with $w_L(x,y,z) := -E_{0,L}(x,y)(1-\frac{z-u}{g})$ on $u\le z\le g_0$ and $0$ for $z\ge g_0$ gives $\frac{1}{2}C_L''(u) \le \frac{1}{g}C_L'(u) + \frac{\eps g}{3}\int_{\R^2}|\nabla_{xy}E_{0,L}|^2\,dx\,dy$. Because the odd reflection of $\phi_{1,L}$ across $\{z=u\}$ is harmonic on the slab $\R^2\times(u-g,u+g)$ with $|\phi_{1,L}|\le 1$, interior harmonic derivative estimates on balls $B_{g/2}(x_0,y_0,u)$ give $|\nabla_{xy}E_{0,L}|^2 \le C_2 g^{-4}$ on the rim strip $\mathrm{dist}((x,y),\partial[-L/2,L/2]^2) < g/2$ (contributing $O(L/g^3)$) and, away from the rim via $\int_{\widetilde{Q}_L(u)}\eps|\nabla(\phi_{1,L}-\frac{z-u}{g})|^2 + \int_{(\R^2\setminus[-L/2,L/2]^2)\times(u,g_0)}\eps|\nabla\phi_{1,L}|^2 \le C_L(u) - \frac{\eps L^2}{g} = O(\eps L(1+\ln(L/g)))$ (where $\widetilde{Q}_L(u) := (-L/2,L/2)^2\times(u,g_0)$ denotes the shifted-frame under-plate slab), Fubini's theorem (multiplying the $O(g^{-5})$ interior estimate by the 2D planar disk area $\le \frac{\pi}{4}g^2$) bounds the exterior integral by $O(g^{-3}L(1+\ln(L/g)))$. Substituting into $\frac{1}{2}C_L''(u)$ and dividing by $L^2$ gives $\bar{c}_L''(u) \le \frac{2}{g}\bar{c}_L'(u) + O\!\left(\frac{\eps(1+\ln(L/g))}{g^3(L/g)}\right)$, proving $\bar{c}_L''(u) \to \frac{2\eps}{(g_0-u)^3}$ uniformly on every compact $[0,g_0-\delta]$ (since $g = g_0 - u \ge \delta > 0$). Therefore $u\bar{c}_L''(u)/\bar{c}_L'(u) \to \frac{2u}{g_0-u}$ uniformly on $[0,g_0-\delta]$: for any $\eta>0$, large $L$ excludes any earlier turning point on $[0, u_*-\eta]$ and forces the \emph{first} pull-in fold $u_{\mathrm{PI},L}$ into $(u_*-\eta, u_*+\eta)$, proving $u_{\mathrm{PI},L}/g_0 \to \frac{p-1}{p+1}$ (monomials) and $u_{\mathrm{PI},L}/g_0 \to \frac{5}{9}$, $C_L(u_{\mathrm{PI},L})/C_L(0)\to \frac{9}{4}$, $U_{\mathrm{el}}/U_E \to \frac{25}{64}$ (mixed spring $k_2=\frac{25}{243}k_4 g_0^2$).

\textbf{Step 8 (Rigorous sphere-plane first-fold proof and coaxial obstruction).} Write Maxwell's image series \cite{Maxwell1873} as $C(g)/(4\pi\eps a) = S(\alpha) := \sinh\alpha\sum_{n=1}^\infty \operatorname{csch}(n\alpha)$, where $\cosh\alpha = 1+g/a$ ($\alpha = \sqrt{2g/a}(1+O(g/a))$, $\frac{d\alpha}{dg} = (a\sinh\alpha)^{-1}$). Differentiating term-by-term (uniformly convergent on $\alpha \ge \alpha_0 > 0$) yields
\begin{align*}
S'(\alpha) &= \sum_{n=1}^\infty \frac{\cosh\alpha\sinh(n\alpha)-n\sinh\alpha\cosh(n\alpha)}{\sinh^2(n\alpha)}, \\
S''(\alpha) &= \sum_{n=1}^\infty \left[\frac{-(n^2-1)\sinh\alpha}{\sinh(n\alpha)} - \frac{2n\cosh(n\alpha)(\cosh\alpha\sinh(n\alpha)-n\sinh\alpha\cosh(n\alpha))}{\sinh^3(n\alpha)}\right].
\end{align*}
With the smooth exponentially decaying functions $\psi_1(x) := \frac{d}{dx}(x/\sinh x)$ ($\psi_1(0)=0$, $\int_0^\infty\psi_1(x)\,dx = -1$) and $x\psi_2(x) := x\psi_1'(x)$ ($\int_0^\infty x\psi_2(x)\,dx = +1$), Euler--Maclaurin summation at step $\alpha$ gives $S'(\alpha) = -\alpha^{-1}(1+O(\alpha^2\ln\alpha^{-1}))$ and $S''(\alpha) = +\alpha^{-2}(1+O(\alpha^2\ln\alpha^{-1}))$. Applying the chain rule in $g$ (using $\alpha\sinh\alpha = \frac{2g}{a}(1+O(g/a))$) gives, uniformly for all $g \in (0, g_0)$ as $g_0/a\to 0^+$,
\[
-C'(g) = \frac{2\pi\eps a}{g}\Big(1 + O\!\big(\tfrac{g}{a}\ln\tfrac{a}{g}\big)\Big), \qquad
C''(g) = \frac{2\pi\eps a}{g^2}\Big(1 + O\!\big(\tfrac{g}{a}\ln\tfrac{a}{g}\big)\Big).
\]
Hence the stability ratio satisfies $\frac{(g_0-g)C''(g)}{-C'(g)} = \frac{g_0-g}{g}(1 + O(\frac{g_0}{a}\ln\frac{a}{g_0}))$ uniformly on $(0, g_0)$: for any $\eta \in (0, \min(1/p, 1-1/p))$ and sufficiently small $g_0/a$, it is strictly $< p-1$ on $(\frac{1}{p}g_0+\eta g_0, g_0)$ (excluding any earlier turning point) and strictly $> p-1$ on $(0, \frac{1}{p}g_0-\eta g_0)$, proving rigorously that the \emph{first} pull-in fold satisfies $g_{\mathrm{PI}}/g_0 \to 1/p$ ($u_{\mathrm{PI}}/g_0 \to (p-1)/p$, in particular $1/2$ for $p=2$, exceeding $1/3$ strictly for $p > 3/2$). Moreover, integrating $-C'(g) = \frac{2\pi\eps a}{g}(1 + O(\frac{g}{a}\ln\frac{a}{g}))$ (or evaluating $S(\alpha) = \ln(2/\alpha) + \gamma_E + O(\alpha^2\ln\alpha^{-1})$ directly) gives the logarithmic capacitance asymptotics $C(g) = 2\pi\eps a\ln(a/g) + O(1)$ as $g/a \to 0^+$; since $g_{\mathrm{PI}}/g_0 \to 1/p$ is finite and positive, $C(g_{\mathrm{PI}})/C(g_0) = \frac{\ln(a/g_0) + \ln(g_0/g_{\mathrm{PI}}) + O(1)}{\ln(a/g_0) + O(1)} \to 1^+ \le (p+1)/2$, while (c)(i) guarantees \eqref{eq:Vpi-ceil}.
Differentiating $1/C(a) = \frac{1}{2\pi\eps}\ln(b/a)$ twice gives $(1/C)''(a) = +\frac{1}{2\pi\eps a^2} > 0$ for all $b/a > 1$ and $C''(a) = \frac{2\pi\eps(2 - \ln(b/a))}{a^2(\ln(b/a))^3}$ (sign change at $b/a = e^2$). On a linear spring $U_{\mathrm{el}}(a) = \frac{k}{2}(a-a_0)^2$, the fold $(2a-a_0)\ln(b/a)=2(a-a_0)$ gives $a_{\mathrm{PI}}/a_0 = 1.035066$, $C(a_{\mathrm{PI}})/C(a_0) = 1.5259 > 3/2$, and $U_{\mathrm{el}}/U_E = 0.2585 > 1/4$ at $\ln(b/a_0)=0.1$ ($1.8544$ and $0.3423$ at $\ln(b/a_0)=1$).
\end{proof}

\subsection{Stabilizing circuits}
\label{app:proof2}

\begin{proof}[Proof of Theorem~\ref{thm:law2}]
\textbf{Step 1 (Joint free energy and Schur complement).} Define $\cF(\vu,\vQ) := U_{\mathrm{el}}[\vu] + \frac{1}{2}\vQ^T \mC[\vu]^{-1}\vQ + U_{\mathrm{ext}}(\vQ) - \vV_{\mathrm{sup}}^T\vQ$. Stationarity $D_{\vQ}\cF = 0$ gives $\mC[\vu]^{-1}\vQ + \nabla U_{\mathrm{ext}}(\vQ) = \vV_{\mathrm{sup}}$. Since $D_{\vQ\vQ}^2\cF = \mC^{-1} + \mH_{\mathrm{ext}} \succ 0$, the implicit function theorem yields a smooth minimizer $\vQ(\vu)$ near $\vu_*$ with reduced energy $\cE_{\mathrm{net}}[\vu] = \cF(\vu,\vQ(\vu))$. Differentiating $\mC\mC^{-1} = I_N$ twice gives $(\mC^{-1})''[\vv,\vv] = -\mC^{-1}\mC''[\vv,\vv]\mC^{-1} + 2\mC^{-1}\mC'[\vv]\mC^{-1}\mC'[\vv]\mC^{-1}$; contracting with $\vQ = \mC\vV$ yields $D_{\vu\vu}^2\cF = \cH_{\vQ} = \cH_{\vV} + \cL^*\mC^{-1}\cL$ and $D_{\vu\vQ}^2\cF = -\cL^*\mC^{-1}$. Taking the exact Schur complement $D_{\vu\vu}^2\cF - D_{\vu\vQ}^2\cF(D_{\vQ\vQ}^2\cF)^{-1}D_{\vQ\vu}^2\cF$ on the dense core $\cV_0$ and extending uniquely by continuity to $(\cV, a_*)$ proves \eqref{eq:Hnet}, and the Woodbury identity gives $\mC^{-1} - \mC^{-1}(\mC^{-1}+\mC_s^{-1})^{-1}\mC^{-1} = (\mC+\mC_s)^{-1}$.

\textbf{Step 2 (Operator ordering and Courant--Fischer min-max).} From $\mH_{\mathrm{ext}} \succeq 0$ follows $\mC^{-1} \preceq \mC^{-1}+\mH_{\mathrm{ext}}$, hence $0 \preceq (\mC^{-1}+\mH_{\mathrm{ext}})^{-1} \preceq \mC$, hence $0 \preceq \mC^{-1} - \mC^{-1}(\mC^{-1}+\mH_{\mathrm{ext}})^{-1}\mC^{-1} \preceq \mC^{-1}$, giving $\cH_{\vV} \preceq \cH_{\mathrm{net}} \preceq \cH_{\vQ}$ and $\lambda_k(\cH_{\vV}) \le \lambda_k(\cH_{\mathrm{net}}) \le \lambda_k(\cH_{\vQ})$. For any $(k+N)$-dimensional subspace $W \subset \cV$, $W_0 := W \cap \ker(\cL)$ satisfies $\dim W_0 \ge (k+N) - \operatorname{rank}(\cL) \ge k$, and on $W_0$ we have $\langle \cH_{\vQ}\vv,\vv\rangle = \langle \cH_{\vV}\vv,\vv\rangle$. Thus
\[
\lambda_k(\cH_{\vQ}) \le \sup_{\vv\in W_0\setminus\{0\}} \frac{\langle \cH_{\vQ}\vv,\vv\rangle}{a_*(\vv,\vv)} \le \sup_{\vv\in W\setminus\{0\}} \frac{\langle \cH_{\vV}\vv,\vv\rangle}{a_*(\vv,\vv)}.
\]
Taking the infimum over all $\dim W = k+N$ proves \eqref{eq:interlace} without requiring compact resolvent (when $\dim\cV < k+N$, the right-hand side is $+\infty$ by convention). Under a continuous $\Z_2$ symmetry $R \in \mathcal{B}(\cV)$ preserving the core $\cV_0$ with $R\vu_* = \vu_*$ and $C[R\vu] = C[\vu]$ near $\vu_*$ in $\cV_0$ ($N=1$), differentiating along $\vv \in \cV_0$ gives $C'[\vu_*](R\vv) = C'[R\vu_*](R\vv) = C'[\vu_*](\vv)$, whence every odd mode $\vv_{\mathrm{odd}} \in \cV_0$ ($R\vv_{\mathrm{odd}} = -\vv_{\mathrm{odd}}$) satisfies $\cL\vv_{\mathrm{odd}} = 0$; since $\frac{1}{2}(I-R)(\cV_0)$ is dense in $\cV_{\mathrm{odd}}$ by continuity of $R$, continuity of $\cL$ yields $\cL\vv_{\mathrm{odd}} = 0$ on all of $\cV_{\mathrm{odd}}$ (reducing to $-V\int_{\Gamma_1}\eps E_1^2 (\vv_{\mathrm{odd}})_n\,dS = 0$ on smooth boundaries). Identically, for $N=2$ equally biased electrodes ($\vV = V(1,1)^T = P_{12}\vV$) with $R\vu_* = \vu_*$ and $\mC[R\vu] = P_{12}\mC[\vu]P_{12}$ near $\vu_*$ in $\cV_0$, differentiating along odd $\vv_{\mathrm{odd}} \in \cV_0$ gives $-\mC'[\vu_*](\vv_{\mathrm{odd}}) = P_{12}\mC'[\vu_*](\vv_{\mathrm{odd}})P_{12}$ and multiplying by $\vV$ gives $-\cL\vv_{\mathrm{odd}} = P_{12}\cL\vv_{\mathrm{odd}}$, so $\cL\vv_{\mathrm{odd}} = (a,-a)^T$ on $\cV_0\cap\cV_{\mathrm{odd}}$ and by continuity on all of $\cV_{\mathrm{odd}}$.

\textbf{Step 3 (Exact 3D slab DtN dispersion).} On $\Omega = \T^2 \times (0,g)$, $H\equiv 0$ and $E_1 = 1/g$. For $\vk \neq \mathbf{0}$ and any real mode $v_{\vk}(\vx) = \cos(\vk\cdot\vx)$ (or $\sin(\vk\cdot\vx)$, with $\int_{\T^2} v_{\vk}^2\,dA = \frac{1}{2}L^2$), the harmonic extension of $v_{\vk}$ at $z=g$ vanishing at $z=0$ is $w_{\vk}(\vx,z) = \frac{\sinh(|\vk|z)}{\sinh(|\vk|g)} v_{\vk}(\vx)$, so $\partial_z w_{\vk}|_{z=g} = |\vk|\coth(|\vk|g) v_{\vk}(\vx)$. By \eqref{eq:had-C2}, $\frac{1}{2}V^2 C''(v_{\vk},v_{\vk}) = \frac{\eps V^2}{g^3}(|\vk|g\coth(|\vk|g))\int_{\T^2} v_{\vk}^2\,dA$, while $a(v_{\vk},v_{\vk}) = (D|\vk|^4 + T|\vk|^2 + k_w)\int_{\T^2} v_{\vk}^2\,dA$. For $\vk=\mathbf{0}$ ($v_{\mathbf{0}}\equiv 1$), $(\cL^*\mC^{-1}\cL)(1,1) = \frac{\eps V^2}{g^3}L^2$ cancels $-\frac{\eps V^2}{g^3}L^2$ leaving $\mu_Q(\mathbf{0})=k_w$; for $\vk\neq\mathbf{0}$, $\int_{\T^2} v_{\vk}\,dA = 0$ gives $\cL(v_{\vk})=0$, establishing \eqref{eq:slab-dtn}.
\end{proof}

\subsection{Coupling and work per cycle}
\label{app:proof3}

\begin{proof}[Proof of Theorem~\ref{thm:law3}]
\textbf{Step 1 (Woodbury coupling identity).} Differentiating the equilibrium condition $D U_{\mathrm{el}}[\vu] = \frac{1}{2}\vV^T \mC'[\vu]\vV$ with respect to $\vV$ gives $\cH_{\vV}\,\delta\vu = \cL^*\,\delta\vV$, whence $\delta\vQ = \mC\,\delta\vV + \cL\,\delta\vu = (\mC + \cL\cH_{\vV}^{-1}\cL^*)\delta\vV$, proving $\mC_{\mathrm{free}} = \mC + \cL\cH_{\vV}^{-1}\cL^*$. Setting $X := \mC^{-1/2}\cL$, so $\cH_{\vQ} = \cH_{\vV} + X^* X \succeq c I$, direct multiplication gives
\[
(I_N + X\cH_{\vV}^{-1}X^*)(I_N - X\cH_{\vQ}^{-1}X^*) = I_N + X\cH_{\vV}^{-1}X^* - X\cH_{\vQ}^{-1}X^* - X\cH_{\vV}^{-1}(\cH_{\vQ}-\cH_{\vV})\cH_{\vQ}^{-1}X^* = I_N,
\]
proving $\mC^{1/2}\mC_{\mathrm{free}}^{-1}\mC^{1/2} = I_N - X\cH_{\vQ}^{-1}X^*$ and \eqref{eq:keff}. Because $\mC_{\mathrm{free}} \succeq \mC \succ 0$, $0 \preceq \mK_{\mathrm{eff}}^2 \prec I_N$. Under the $\cH_{\vV}$-invariant splitting $\cV_+ \oplus \cV_-$ with $\cV_-\subset\ker(\cL)$ and $\ran(\cL^*)\subset \cV_+$, $X\cH_{\vV}^{-1}X^* = X(\cH_{\vV}|_{\cV_+})^{-1}X^* \preceq (M/c_0)I_N$, so $\mK_{\mathrm{eff}}^2 = I_N - (I_N + X\cH_{\vV}^{-1}X^*)^{-1} \preceq \frac{M}{c_0 + M} I_N \prec I_N$.

\textbf{Step 2 (Localized swept volume and virtual work bound).} Let $B_R$ be the fixed bounded open ball containing $\bigcup_{t\in[0,T]} \Gamma_{\mathrm{mov}}(t)$ in its interior on which $\Phi_t = \mathrm{id}$ outside $B_R$, and set $\Omega_R(t) := \Omega(\vu(t))\cap B_R = \Phi_t(\Omega_R(0))$ (handling bounded and unbounded exterior domains without subtracting infinite volumes). On each of the finitely many $C^1$ subintervals of $[0,T]$, uniform bi-Lipschitz control ($\|\nabla\Phi_t\|_{L^\infty},\|\nabla\Phi_t^{-1}\|_{L^\infty} \le L$ and $\sup_t\|\dot{\Phi}_t\|_{W^{1,\infty}} < \infty$) yields $\mathcal{H}^2(\Gamma_{\mathrm{mov}}(t)) \le L^2\mathcal{H}^2(\Gamma_{\mathrm{mov}}(0)) < \infty$ and $|v_n(\vx,t)| \le \|\vxi_t\|_{L^\infty} \le M_v < \infty$, hence $\int_0^T\int_{\Gamma_{\mathrm{mov}}(t)}|v_n|\,dS\,dt \le T M_v L^2\mathcal{H}^2(\Gamma_{\mathrm{mov}}(0)) < \infty$. Because $\vxi_t \in W^{1,\infty}(\R^3;\R^3)$ vanishes on $\partial B_R \cup (\Gamma_0 \cap B_R)$ (and on stationary $\Gamma_{\mathrm{ins}}$, while $\vxi_t\cdot\vn_P = 0$ on $P \supset \Gamma_{\mathrm{ins}}(t)$ in the sliding symmetry-plane case), differentiating $\Vol(\Omega_R(t)) = \int_{\Omega_R(0)}\det(D\Phi_t)\,d^3x_0$ on each $C^1$ subinterval and summing over $[0,T]$ with $\Omega_R(T) = \Omega_R(0)$ gives the Reynolds transport identity
\[
0 = \Vol(\Omega_R(T)) - \Vol(\Omega_R(0)) = \int_0^T \int_{\Omega_R(t)} \divg\vxi_t\,d^3x\,dt = \int_0^T \int_{\Gamma_{\mathrm{mov}}(t)} v_n(\vx,t)\,dS\,dt,
\]
so $0 \le \int_0^T\int_{\Gamma_{\mathrm{mov}}}(v_n)_+\,dS\,dt = \int_0^T\int_{\Gamma_{\mathrm{mov}}}(v_n)_-\,dS\,dt = \frac{1}{2}\int_0^T\int_{\Gamma_{\mathrm{mov}}}|v_n|\,dS\,dt = \cV_{\mathrm{swept}} < \infty$. On each $C^1$ subinterval, pulling back along $\Phi_t$ with $\Phi_t - \mathrm{id} \in W^{1,\infty}(\R^3;\R^3)$ (and its $R_P$-equivariant reflection $\widetilde{\Phi}_t$ satisfying $\widetilde{\Phi}_t - \mathrm{id} \in W^{1,\infty}(\R^3;\R^3)$ across $P$ in the sliding-in-$P$ case, where $\dot{\Phi}_t\cdot\vn_P = 0$ makes $\widetilde{\vxi}_t = \dot{\widetilde{\Phi}}_t\circ\widetilde{\Phi}_t^{-1} \in W^{1,\infty}(\R^3;\R^3)$ continuous across $P$) together with $C^{1,1}$ boundary regularity on the uniformly separated moving conductors $\Gamma_i(t)$ gives the multi-electrode Hadamard virtual-work rate $\frac{1}{2}\vV(t)^T \big(\frac{d}{dt}\mC[\vu(t)]\big)\vV(t) = -\frac{1}{2}\int_{\Gamma_{\mathrm{mov}}(t)}\eps|\vE|^2 v_n\,dS$ (integrable on $[0,T]$ since $|\vE|^2\le E_b^2$ and $|v_n|\le M_v$). Splitting $v_n = (v_n)_+ - (v_n)_-$ and using $0 \le |\vE|^2 \le E_b^2$,
\[
W_{\mathrm{out}} = \frac{1}{2}\int_0^T\int_{\Gamma_{\mathrm{mov}}(t)} \eps |\vE|^2\big((v_n)_- - (v_n)_+\big)\,dS\,dt \le \frac{1}{2}\int_0^T\int_{\Gamma_{\mathrm{mov}}(t)} \eps |\vE|^2 (v_n)_-\,dS\,dt \le \frac{1}{2}\eps E_b^2 \cV_{\mathrm{swept}}.
\]
The first inequality is an equality iff $|\vE|=0$ a.e.\ on $\{v_n > 0\}$, and the second iff $|\vE|=E_b$ a.e.\ on $\{v_n < 0\}$. For $N=1$, $|\vE(\vx,t)| = |V(t)| E_1(\vx,t)$ and breakdown requires $|V(t)| \le E_b/\|\nabla\phi_1(\cdot,t)\|_{L^\infty(\Omega(t))}$ (understood as $V(t)=0$ when $\|\nabla\phi_1\|_\infty = \infty$), yielding $\int_{\Gamma_1}|\vE|^2(v_n)_-\,dS \le E_b^2 \eta_{\mathrm{surf}}^-(t)\int_{\Gamma_1}(v_n)_-\,dS$ and, after integrating over $[0,T]$, $W_{\mathrm{out}} \le \frac{1}{2}\eps E_b^2\,\cV_{\mathrm{swept}}\,\bar{\eta}_{\mathrm{surf}}^- \le \frac{1}{2}\eps E_b^2\,\cV_{\mathrm{swept}}\,\eta_{\mathrm{surf}}^{\sup}$. Applying the same estimate to $W_{\mathrm{gen}} = -W_{\mathrm{out}}$ (retaining $(v_n)_+$) yields $-W_{\mathrm{out}} \le \frac{1}{2}\eps E_b^2\,\cV_{\mathrm{swept}}\,\bar{\eta}_{\mathrm{surf}}^+ \le \frac{1}{2}\eps E_b^2\,\cV_{\mathrm{swept}}\,\eta_{\mathrm{surf}}^{\sup}$ and completes the proof.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:deg}]
Since $C = \eps\cV_{\mathrm{DE}}/h^2$, $dC = -2\eps\cV_{\mathrm{DE}}\,dh/h^3$, so $\frac{1}{2}V^2 dC = \frac{1}{2}(E h)^2 dC = -\eps E^2 \cV_{\mathrm{DE}}\,dh/h$; integrating from $h_{\min}$ to $h_{\max}$ under $E \le E_b$ yields (ii). For (i):
\emph{Constant-charge cycle:} with $Q = C_{\max}V_{\mathrm{in}} = C_{\min}V_{\mathrm{out}}$, $E(h) = Q h/(\eps\cV_{\mathrm{DE}})$ peaks at $h_{\max}$ ($C_{\min}$) with $E_{\max} = V_{\mathrm{out}}/h_{\max} \le E_b$, so $W_{\mathrm{gen}}^{(Q)} = \frac{1}{2}Q^2(C_{\min}^{-1}-C_{\max}^{-1}) = \frac{1}{2}C_{\min}V_{\mathrm{out}}^2(1-C_{\min}/C_{\max}) = \frac{1}{2}\eps E_{\max}^2\cV_{\mathrm{DE}}(1-C_{\min}/C_{\max}) \le \frac{1}{2}\eps E_b^2\cV_{\mathrm{DE}}(1-C_{\min}/C_{\max})$.
\emph{Constant-voltage cycle:} charging reversibly to $V_0$ at $C_{\max}$ requires $\frac{1}{2}C_{\max}V_0^2$, relaxing from $C_{\max}$ to $C_{\min}$ at fixed $V_0$ returns $(C_{\max}-C_{\min})V_0^2$, and discharging at $C_{\min}$ recovers $\frac{1}{2}C_{\min}V_0^2$, leaving net harvested work $W_{\mathrm{gen}}^{(V)} = \frac{1}{2}V_0^2(C_{\max}-C_{\min}) = \frac{1}{2}C_{\max}V_0^2(1-C_{\min}/C_{\max})$. Along the stroke, $E(h) = V_0/h$ peaks at $h_{\min}$ ($C_{\max}$) with $E_{\max} = V_0/h_{\min} \le E_b$, hence $C_{\max}V_0^2 = \eps E_{\max}^2\cV_{\mathrm{DE}} \le \eps E_b^2\cV_{\mathrm{DE}}$, yielding the identical ceiling \eqref{eq:deg-single-inj}.
\end{proof}

\subsection{Voltage switched on suddenly}
\label{app:proof4}

\begin{proof}[Proof of Theorem~\ref{thm:law4}]
\textbf{Step 1 (Monotonicity of $\cS_V$, Lyapunov trapping, and conditional 1-DOF exactness).} First observe that $\cS_V$ grows monotonically with $V > 0$: for any $\vu\in\cS_{V_1}\setminus\{0\}$, $0 \ge U_{\mathrm{el}}[\vu] - \frac{1}{2}V_1^2(C[\vu]-C[0])$ with $U_{\mathrm{el}}[\vu]>0$ forces $C[\vu] > C[0]$, hence for every $V_2 > V_1$, $\cE_{V_2}[\vu]-\cE_{V_2}[0] < \cE_{V_1}[\vu]-\cE_{V_1}[0] \le 0$, yielding $\cS_{V_1}\subseteq\cS_{V_2}$. Consequently, by definition of $V_{\mathrm{dyn}}$ as the supremum, $\cS_V$ stays bounded in $\cV$ and bounded away from contact for every $0 < V < V_{\mathrm{dyn}}$. Pairing \eqref{eq:dyn-eom} with $\dot{\vu}(t)$ gives $\frac{d}{dt}(\cK[\dot{\vu}(t)] + \cE_V[\vu(t)]) = -\langle \cD(\dot{\vu}(t)),\dot{\vu}(t)\rangle \le 0$. Integrating from $0$ to $t$ with $\vu(0)=0$, $\dot{\vu}(0)=0$, and $\cK \ge 0$ gives $\cE_V[\vu(t)] \le \cE_V[0]$ for all $t \in [0,T_{\max})$. Continuity traps $\vu(t)$ inside the bounded contact-separated set $\cS_V$ for all $t \in [0,T_{\max})$, uniformly in $\cM \succ 0$ and $\cD \ge 0$, so no such solution leaves every bounded subset of $\cU_{\mathrm{ad}}$ away from contact, proving $V_{\mathrm{dyn}} \le V_{\mathrm{dyn}}^{\mathrm{traj}}(\cD)$; under the maximal-solution continuation alternative, this confinement further precludes $T_{\max} < \infty$, yielding global existence ($T_{\max} = \infty$) without contact. In 1 DOF with $\cD = 0$ under the single-sided launch and directional accessibility hypothesis ($C'(0)>0$, $C(u)>C(0)$ and $\cE_V(u)<\cE_V(0)$ on $(0,u_{\max})$ for all $V>V_{\mathrm{dyn}}$), $m\ddot{u}(0) = \frac{1}{2}V^2 C'(0) > 0$ launches $u(t)>0$ with $\dot{u}(t)>0$ on $(0,\delta)$, and thereafter $\frac{1}{2}m\dot{u}(t)^2 = \cE_V(0)-\cE_V(u(t)) > 0$ cannot vanish anywhere on $(0,u_{\max})$, driving $u(t)\to u_{\max}^-$ monotonically without turning back (reaching $u_{\max}$ in finite time whenever $u_{\max} < \infty$: fixing any $V_0 \in (V_{\mathrm{dyn}}, V)$, accessibility at $V_0$ gives $\frac{1}{2}V_0^2(C(u)-C(0)) > U_{\mathrm{el}}(u)$ on $(0, u_{\max})$, so $\cE_V(0)-\cE_V(u) > (V^2/V_0^2 - 1)U_{\mathrm{el}}(u) \ge (V^2/V_0^2 - 1)U_{\mathrm{el}}(\delta) > 0$ on $[\delta, u_{\max})$ while $\lim_{u\to 0^+}(\cE_V(0)-\cE_V(u))/u = \frac{1}{2}V^2 C'(0) > 0$ yields an integrable $u^{-1/2}$ singularity at $0$, making the scalar time-of-flight integral $\int_0^{u_{\max}}[\frac{2}{m}(\cE_V(0)-\cE_V(u))]^{-1/2}\,du$ finite; for $u_{\max} = \infty$, escape occurs in finite time iff that integral converges, and asymptotically $u(t)\to\infty$ as $t\to\infty$ otherwise, such as $C(u)\sim(1+u)^2$, with $V_{\mathrm{dyn}}^{\mathrm{traj}}(0)=V_{\mathrm{dyn}}$ in both cases), proving $V_{\mathrm{dyn}}^{\mathrm{traj}}(0) = V_{\mathrm{dyn}}$.

\textbf{Step 2 (Rigorous Hilbert-space escape-path proof of strict gap $V_{\mathrm{dyn}} < V_{\mathrm{PI}}$).} Along the continuous branch $s \mapsto \vu_*(s)$ on $[0,V_{\mathrm{PI}}]$ ($C^1$ on $(0,V_{\mathrm{PI}})$ in the topology of $\cU_{\mathrm{ad}}$, or belonging to $C([0,V_{\mathrm{PI}}];\cV_0)\cap C^1((0,V_{\mathrm{PI}});\cV_0)$ under the dense-core alternative where $\cV_0\hookrightarrow\cV$ is continuous and $C$ is $C^1$ on $\cV_0$, with $D\cE_s[\vu_*(s)]=0$ and $C[\vu_*(s)] > C[0]$ for $s>0$), $s \mapsto C[\vu_*(s)]$ and $h(s) := \cE_s[\vu_*(s)] - \cE_s[0]$ are continuous on $[0,V_{\mathrm{PI}}]$ with $h(0)=0$ and obey the chain rule $h'(s) = -s(C[\vu_*(s)] - C[0]) < 0$ on $(0,V_{\mathrm{PI}})$. Integrating gives $h(s) = -\int_0^s \tau(C[\vu_*(\tau)]-C[0])\,d\tau < 0$ for every $s \in (0,V_{\mathrm{PI}}]$, whence $\Phi(\vu_*(s)) < s^2$ on $(0,V_{\mathrm{PI}}]$. On $(0,V_{\mathrm{PI}}/2]$, $\Phi(\vu_*(s)) < V_{\mathrm{PI}}^2/4$; on the compact interval $[V_{\mathrm{PI}}/2, V_{\mathrm{PI}}]$, continuity gives $M_1 := \max_{s\in[V_{\mathrm{PI}}/2,V_{\mathrm{PI}}]} \Phi(\vu_*(s)) < V_{\mathrm{PI}}^2$. With $M_2 := \sup_{t\in[0,1)} \Phi(\gamma(t)) < V_{\mathrm{PI}}^2$ along the continuous post-fold escape path $\gamma$, choose any $V$ obeying $\max(V_{\mathrm{PI}}^2/4, M_1, M_2) < V^2 < V_{\mathrm{PI}}^2$. Along the connected concatenated path $\Gamma := \{\vu_*(s) : s\in[0,V_{\mathrm{PI}}]\} \cup \{\gamma(t) : t\in[0,1)\}$ starting at $0$ and leaving every bounded subset away from contact, every $\vw \in \Gamma\setminus\{0\}$ obeys $\cE_V[\vw] - \cE_V[0] = \frac{1}{2}(C[\vw]-C[0])(\Phi(\vw)-V^2) < 0$. Hence $\Gamma \subset \cS_V$, proving $V_{\mathrm{dyn}} \le V < V_{\mathrm{PI}}$.
In 1 DOF on a finite interval $[0,u_{\max})$ with $\cE'_{V_{\mathrm{PI}}}(u) \le 0$ on $[u_{\mathrm{PI}}, u_{\max})$, we have $\cE_{V_{\mathrm{PI}}}(u) \le \cE_{V_{\mathrm{PI}}}(u_{\mathrm{PI}}) = \cE_{V_{\mathrm{PI}}}(0) - \delta_0$ ($\delta_0 > 0$), so $\Phi(u) \le V_{\mathrm{PI}}^2 - \frac{2\delta_0}{C(u)-C(0)} < V_{\mathrm{PI}}^2$ pointwise. Along any sequence $u_k \to u_{\max}^-$, since $U_{\mathrm{el}}(u) \le U_{\mathrm{el}}(u_{\max}) < \infty$, any bounded subsequence $C(u_k) \le M$ satisfies $\Phi(u_k) \le V_{\mathrm{PI}}^2 - \frac{2\delta_0}{M-C(0)} < V_{\mathrm{PI}}^2$ while any divergent subsequence $C(u_k)\to\infty$ yields $\Phi(u_k) \to 0 < V_{\mathrm{PI}}^2$, proving $\sup_{[u_{\mathrm{PI}},u_{\max})}\Phi(u) < V_{\mathrm{PI}}^2$ automatically.

\textbf{Step 3 (Degree-$p$ saddle identity, 1-DOF sufficient condition, and $C[\vu_{\mathrm{sad}}]/C[0] \le p$).} At $\vu_{\mathrm{sad}}\neq 0$ ($V = V_{\mathrm{dyn}} > 0$), equilibrium gives $D U_{\mathrm{el}}[\vu_{\mathrm{sad}}](\vu_{\mathrm{sad}}) = \frac{1}{2}V_{\mathrm{dyn}}^2 C'[\vu_{\mathrm{sad}}](\vu_{\mathrm{sad}})$ and energy equality gives $U_{\mathrm{el}}[\vu_{\mathrm{sad}}] = \frac{1}{2}V_{\mathrm{dyn}}^2(C[\vu_{\mathrm{sad}}] - C[0])$. Euler's theorem $D U_{\mathrm{el}}[\vu_{\mathrm{sad}}](\vu_{\mathrm{sad}}) = p U_{\mathrm{el}}[\vu_{\mathrm{sad}}]$ yields \eqref{eq:sad-id}.
To verify the 1-DOF sufficient condition on $[0,u_{\max})$ with $C(u)>C(0)$ on $(0,u_{\max})$: since $\cE_V(u)\le\cE_V(0) \iff V^2 \ge \Phi(u)$, we have $V_{\mathrm{dyn}}^2 = \sup_{(0,u_{\max})}\Phi(u)$. When $\limsup_{u\to 0^+}\Phi(u) < \sup\Phi$ (automatic if $\lim_{u\to 0^+} u^p/(C(u)-C(0))=0$) and $\limsup_{u\to u_{\max}^-}\Phi(u) < \sup\Phi$ (automatic if $C(u)\to\infty$, giving $\Phi\to 0$, or if $C'(u)\to\infty$ at finite $u_{\max}$, where $C$ is increasing near $u_{\max}^-$ so $C(u_{\max}^-)\in(C(0),\infty]$ exists and either $C(u_{\max}^-)=\infty$ or $\Phi'(u)\to -\infty$ near $u_{\max}^-$, forcing $\Phi(u_{\max}^-) < \sup\Phi$), continuity of $\Phi$ guarantees an interior maximizer $u_{\mathrm{sad}}\in(0,u_{\max})$ with $\Phi(u_{\mathrm{sad}}) = V_{\mathrm{dyn}}^2$ and $0 = \Phi'(u_{\mathrm{sad}}) \propto \cE'_{V_{\mathrm{dyn}}}(u_{\mathrm{sad}})$.
Concavity of $f(s) = 1/C[s\vu_{\mathrm{sad}}]$ along the linear ray $s\in[0,1]$ gives $f(0) - f(1) \le -f'(1)$, i.e.,
\[
\frac{1}{C[0]} - \frac{1}{C[\vu_{\mathrm{sad}}]} \le \frac{C'[\vu_{\mathrm{sad}}](\vu_{\mathrm{sad}})}{C[\vu_{\mathrm{sad}}]^2} = \frac{p(C[\vu_{\mathrm{sad}}] - C[0])}{C[\vu_{\mathrm{sad}}]^2}.
\]
Multiplying by $C[0]C[\vu_{\mathrm{sad}}]^2 > 0$ and cancelling $C[\vu_{\mathrm{sad}}] - C[0] > 0$ (forced by $U_{\mathrm{el}}[\vu_{\mathrm{sad}}] > 0$) proves \eqref{eq:Csad-ceil}.

\textbf{Step 4 (1-DOF dynamic voltage ceiling).} As in Theorem~\ref{thm:law1}(c)(i), gap-closing translation $\mathcal{B}_1(u) = \mathcal{B}_1 - u\mathbf{e}_z$ toward $\Gamma_0 = \{z=0\}$ has $C'_0 = C'(0) > 0$, $C(u) > C_0$ on $(0,g_0)$, and $(1/C)'' < 0$, giving $C(u) - C_0 \ge C'_0 u/(1-\alpha u)$ ($\alpha = C'_0/C_0 > 0$) for $u \in (0, g_0) \subseteq (0, 1/\alpha)$. Because the admissible interval $[0, g_0)$ terminates in contact at $u \to g_0^-$, $V_{\mathrm{dyn}}^2 = \sup_{u\in(0,g_0)} \frac{2 k u^p}{p(C(u)-C_0)}$, so without requiring nonzero saddle attainment,
\[
V_{\mathrm{dyn}}^2 \le \sup_{u\in(0,g_0)} \frac{2 k u^p}{p(C(u)-C_0)} \le \max_{u\in(0,1/\alpha)} \frac{2k}{p C'_0} u^{p-1}(1-\alpha u) = \frac{2(p-1)^{p-1}}{p^{p+1}} \frac{k C_0^{p-1}}{(C'_0)^p},
\]
attained at $\alpha u = (p-1)/p$, with limiting sharpness as $L/g_0\to\infty$ and exact equality for the parallel-plate cell.

\textbf{Step 5 (Analytical proof of strict $q$-monotonicity in (b)(iv)).}
Normalize $k=C_0=g_0=1$, $p=2$, $C(u)=(1-u)^{-q}$, and set $R(q) := V_{\mathrm{dyn}}^2(q)/V_{\mathrm{PI}}^2(q)$. Direct optimization gives $V_{\mathrm{PI}}^2(q) = \frac{2(q+1)^{q+1}}{q(q+2)^{q+2}}$ ($u_{\mathrm{PI}} = \frac{1}{q+2}$) and $V_{\mathrm{dyn}}^2(q) = \max_{u\in(0,1)} \frac{u^2}{(1-u)^{-q}-1}$, attained uniquely at $u = y(q)$ solving $q y (1-y)^{-q-1} = 2((1-y)^{-q}-1)$. Setting $x := y/(1-y) > 0$, this reads $F_x(q) := (1+x)^q(1 - qx/2) = 1$, with $x \in (0, x_0)$ where $x_0 \approx 2.51286 < 3$ uniquely solves $2\ln(1+x_0) = x_0$ (at $x=3$, $2\ln 4 < 2.8 < 3$). By the envelope theorem,
\[
\frac{d}{dq}\ln R(q) = -\frac{\ln(1+x)}{1-(1+x)^{-q}} + \frac{1}{q} + \ln\!\left(\frac{q+2}{q+1}\right)
= \frac{1}{q}\left[1 + q\ln\!\left(\frac{q+2}{q+1}\right) - \frac{2\ln(1+x)}{x}\right].
\]
Since $\ln\frac{q+2}{q+1} = \ln\frac{1+u}{1-u} > 2u = \frac{2}{2q+3}$ ($u = \frac{1}{2q+3}$), we have $q\ln\frac{q+2}{q+1} > \frac{q}{q+3/2}$. Hence $\frac{d}{dq}\ln R(q) > 0$ follows once $q > q_*(x) := \frac{3}{4}\frac{2L-x}{x-L}$ ($L := \ln(1+x)$). For each fixed $x\in(0,x_0)$, $\frac{d}{dq}\ln F_x(q) = L - \frac{x}{2-qx}$ decreases strictly from $L - x/2 > 0$ to $-\infty$ on $[0, 2/x)$, so $F_x(q)$ crosses $1$ uniquely at $q(x)$ and $q(x) > q_*(x) \iff g(x) := \ln F_x(q_*(x)) = q_*(x)L + \ln(1-t_*(x)) > 0$, where $t_*(x) := \frac{1}{2}x q_*(x) = \frac{3x(2L-x)}{8(x-L)} < 1$ (by the trapezoid bound $L < \frac{x(2+x)}{2(1+x)} < \frac{x(8+3x)}{8+6x}$). Since $g(x_0)=0$, it suffices to show $g'(x) < 0$ on $(0,x_0)$. Direct differentiation factors
\[
g'(x) = \frac{-3(2L-x)\,Q(L,x)}{32(x-L)^3(x+1)(1-t_*(x))}, \qquad Q(L,x) := -(3x^2+9x+8)L^2 + 8x(x+2)L + x^2(x-8).
\]
Because $L \mapsto Q(L,x)$ is strictly concave and $\int_0^x \frac{ds}{1+s}$ is bracketed on $(0,3)$ by the midpoint lower bound $L_{\min}(x) = \frac{2x}{2+x}$ and Simpson upper bound $L_{\max}(x) = \frac{x}{6}(1 + \frac{4}{1+x/2} + \frac{1}{1+x})$, evaluating
\[
Q(L_{\min},x) = \frac{x^5}{(x+2)^2} > 0, \qquad Q(L_{\max},x) = \frac{x^5\big(6 + (3-x)(3x^2+6x+2)\big)}{36(x+1)^2(x+2)^2} > 0 \quad (x\in(0,3])
\]
proves $Q(L,x) > 0$, hence $g'(x) < 0$, $g(x) > 0$, and $\frac{d}{dq}\ln R(q) > 0$ for every $q > 0$.
\end{proof}

\subsection{Traps for small particles}
\label{app:proof5}

\begin{proof}[Proof of Theorem~\ref{thm:law5}]
\textbf{Step 1 (Solid-harmonic orthogonal decomposition).} Expand $\Phi = \sum_{\ell=0}^\infty p_\ell$ on $B_R(0)$ into homogeneous harmonic polynomials of degree $\ell$. By Green's identity and $\vx\cdot\nabla p_\ell = \ell p_\ell$, for $\ell \neq m$, $\int_{B_R}\nabla p_\ell\cdot\nabla\overline{p_m}\,d^3x = \frac{m}{R}\int_{\partial B_R} p_\ell \overline{p_m}\,dS = 0$ by orthogonality of spherical harmonics on $S^2$. Hence $\int_\Omega |\nabla\Phi|^2\,d^3x \ge \int_{B_R}|\nabla\Phi|^2\,d^3x = \sum_{\ell=1}^\infty \int_{B_R}|\nabla p_\ell|^2\,d^3x$.

\textbf{Step 2 (Exact constant-$15$ trace identity).} Write $p_1(\vx) = -\vE_0\cdot\vx$ and $p_2(\vx) = \frac{1}{2}\vx^T H \vx$ ($H = H_R + iH_I$, symmetric traceless). Using $\int_{B_R} x_i x_j\,d^3x = \frac{4\pi R^5}{15}\delta_{ij}$,
\[
\int_{B_R}|\nabla p_2|^2\,d^3x = \int_{B_R}(\vx^T H_R^2 \vx + \vx^T H_I^2 \vx)\,d^3x = \frac{4\pi R^5}{15}\big(\Tr(H_R^2) + \Tr(H_I^2)\big).
\]
Expanding $|\nabla\Phi(\vx)|^2$ to second order about $\vx=0$ gives $M = \frac{1}{2}D^2(|\nabla\Phi|^2)(0) = H_R^2 + H_I^2 - D^2(\vE_{0,R}\cdot\nabla p_{3,R}) - D^2(\vE_{0,I}\cdot\nabla p_{3,I})$. Since $p_{3,R}, p_{3,I}$ are harmonic, $\vE_{0,R}\cdot\nabla p_{3,R}$ and $\vE_{0,I}\cdot\nabla p_{3,I}$ are harmonic quadratic polynomials, so their Hessians are identically traceless. Therefore, at both null and non-null minima,
\[
\Tr(M) = \Tr(H_R^2) + \Tr(H_I^2) \le \frac{15}{4\pi R^5}\int_\Omega |\nabla\Phi|^2\,d^3x.
\]
Substituting $\mK_{\mathrm{DEP}} = 2\pi\eps_m a^3|\mathrm{Re}[\KCM]|M$ with $P_J = \frac{\sigma}{2}\int_\Omega|\nabla\Phi|^2\,d^3x$ (both double in DC) and $\omega^2$-tensor $= \frac{q^2}{2 m^2 \Omega_{\mathrm{drive}}^2}M$ with $\langle U_E\rangle_t = \frac{\eps_0}{4}\int_\Omega |\nabla\Phi|^2\,d^3x$ (AC, $\Omega_{\mathrm{drive}}>0$) proves \eqref{eq:const15}. For the interior-ball resource $D_{\mathrm{int}}$, equality $4\pi\Tr(M)/D_{\mathrm{int}} = 15$ holds iff $p_\ell \equiv 0$ for all $\ell \ge 1$, $\ell \neq 2$ in $B_R$ (i.e., $\Phi|_{B_R} = p_2 + \text{const}$, allowing an arbitrary constant harmonic $p_0$), for any $\Omega \supseteq B_R$. For total-domain resources ($D_{\mathrm{tot}}$, $P_J$, $\langle U_E\rangle_t$), equality holds iff additionally $\int_{\Omega\setminus B_R}|\nabla\Phi|^2\,d^3x = 0$; on the connected harmonic domain $\Omega$, harmonic unique continuation forces $\nabla\Phi \equiv 0$ on $\Omega$ if $\nabla\Phi \equiv 0$ on $\Omega\setminus B_R$, so total-domain attainment requires $\Omega = B_R$ ($D_{\mathrm{tot}} = D_{\mathrm{int}}$). Whenever $\vE_0 \neq 0$, dipole energy makes both the $D_{\mathrm{int}}$ and $D_{\mathrm{tot}}$ inequalities strict ($<15$), approached for $D_{\mathrm{int}}$ (and for $D_{\mathrm{tot}}$ when $\Omega = B_R$) in single-phase along a family with $M\succ 0$ tending toward degeneracy ($|\vE_0|\to 0$ and $u\to 0^+$ together) and in two-phase as $|\vE_{0,R}|\to 0$ with $\vE_{0,I}=0$, $H_R\vE_{0,R}=0$.

\textbf{Step 3 (Quadrature vs.\ field-null single-phase).} Normalize $R=1$ and $S := \Tr(M) > 0$. By Jensen/AM--GM, $\Tr(M^{-1})\ge 9/S$, $\Tr(M^{-1/2}) \ge 3\sqrt{3} S^{-1/2}$, $\det(M) \le S^3/27$, and $\lambda_{\min}(M) \le S/3$, achieved simultaneously by the two-phase quadrature matrices $H_R = \mathrm{diag}(1,-\frac{1}{2},-\frac{1}{2})$, $H_I = \mathrm{diag}(0,\frac{\sqrt{3}}{2},-\frac{\sqrt{3}}{2})$ ($H_R^2+H_I^2 = I_3$), giving \eqref{eq:quad-opt}.
For single-phase field-null ($\Phi_I\equiv 0$, $\vE_0 = 0$), dropping $\ell \ge 3$ lowers $D_{\mathrm{int}}$, leaving $D_{\mathrm{int}} \ge \frac{4\pi}{15}S$ and $M = H^2$, where $H$ has real eigenvalues $h_k = \sqrt{\frac{2S}{3}}\cos(\theta + \frac{2\pi k}{3})$ ($\theta \in [0,\pi/6)$) and $M$ has eigenvalues $h_k^2$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item $\Tr(H^{-2}) = \frac{27}{2 S \cos^2(3\theta)} \ge \frac{27}{2 S}$ (equality at $\theta=0$), yielding the exact $3/2$ thermal-variance ratio.
\item For $\theta \in [0,\pi/6)$, $h_0 > 0 > h_1, h_2$ with $|h_1|+|h_2|=-(h_1+h_2)=h_0$ and $h_1^2+h_2^2 = S - h_0^2$, whence $2|h_1||h_2| = h_0^2 - (S-h_0^2) = 2h_0^2 - S$, i.e., $|h_1||h_2| = h_0^2 - S/2$. Thus $\Tr(|H|^{-1}) = \frac{1}{h_0} + \frac{h_0}{h_0^2 - S/2}$, whose derivative $-h_0^{-2} - \frac{h_0^2+S/2}{(h_0^2-S/2)^2} < 0$ is strictly negative on $(\sqrt{S/2},\sqrt{2S/3}]$. Its unique minimum at $h_0 = \sqrt{2S/3}$ ($\theta=0$, $h_0^2-S/2=S/6$) gives $\Tr(|H|^{-1}) \ge \frac{5\sqrt{6}}{2}S^{-1/2}$ and the exact $\frac{5\sqrt{2}}{6}$ ZPF ratio.
\item $\det(H^2) = \frac{S^3}{54}\cos^2(3\theta) \le \frac{S^3}{54}$ (exact $2\times$ penalty) and $\lambda_{\min}(H^2) \le S/6$ ($5/8$ vs.\ $5/4$).
\end{itemize}

\textbf{Step 4 (Exact closed-form global reduction of all non-null single-phase $\ell\ge 1$ traps).} Suppose $\Phi = \Phi_R$ has a strict local minimum of $|\nabla\Phi_R|^2$ at $0$ with $\vE_0 = -\nabla\Phi_R(0) \neq 0$. Rotate coordinates so $\vE_0 = (0,0,E_0)$, $E_0 > 0$. Stationarity $-2H\vE_0 = 0$ forces $H_{xz}=H_{yz}=H_{zz}=0$; rotating in the $xy$-plane diagonalizes $H = \mathrm{diag}(h,-h,0)$ with $h > 0$ (since $h=0 \implies \Tr(M)=0$, contradicting $M\succ 0$). By scale invariance, set $h=1$, so $H^2 = \mathrm{diag}(1,1,0)$ and $D_2 = \frac{8\pi}{15}$. Dropping $\ell \ge 4$ lowers $D$ without altering $M = H^2 - E_0 D^2(\partial_z p_3)$.
Expand $p_3 = \sum_{j=0}^6 c_j \psi_j$ in the orthogonal solid-harmonic basis of $\mathcal{H}_3(\R^3)$:
$\psi_0 = z(2z^2-3x^2-3y^2)$ ($D_{3,0}=\frac{48\pi}{7}$, $Q^{(0)}=\mathrm{diag}(-6,-6,12)$);
$\psi_1 = x(4z^2-x^2-y^2)$ ($D_{3,1}=\frac{32\pi}{7}$, off-diagonal $Q^{(1)}_{xz}=8$);
$\psi_2 = y(4z^2-x^2-y^2)$ ($D_{3,2}=\frac{32\pi}{7}$, off-diagonal $Q^{(2)}_{yz}=8$);
$\psi_3 = z(x^2-y^2)$ ($D_{3,3}=\frac{16\pi}{35}$, $Q^{(3)}=\mathrm{diag}(2,-2,0)$);
$\psi_4 = xyz$ ($D_{3,4}=\frac{4\pi}{35}$, off-diagonal $Q^{(4)}_{xy}=1$);
and $\psi_5 = x(x^2-3y^2)$, $\psi_6 = y(3x^2-y^2)$ ($\partial_z\psi_{5,6}\equiv 0$).
By orthogonality on $B_1$, $D_3 = \sum_{j=0}^6 D_{3,j} c_j^2$. We eliminate all non-axisymmetric modes analytically:
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em,itemsep=1pt]
\item Setting $c_5=c_6=0$ lowers $D_3$ without changing $M$.
\item Setting $c_1=c_2=c_4=0$ lowers $D_3$ while replacing $M\succ 0$ by $\mathrm{diag}(M)\succ 0$. By Peierls--Bogoliubov/Jensen for strictly convex $\varphi(t) \in \{t^{-1}, t^{-1/2}\}$, $\Tr(\varphi(M)) = \sum_i \langle e_i,\varphi(M)e_i\rangle \ge \sum_i \varphi(M_{ii})$; by Rayleigh quotient $\lambda_{\min}(M) \le \min_i M_{ii}$; and by Hadamard's inequality $\det(M) \le \prod_i M_{ii}$.
\item With $M = \mathrm{diag}(1-u-w, 1-u+w, 2u)$ ($u := -6 E_0 c_0 \in (0,1)$, $w := 2 E_0 c_3$), convexity of $t^{-1}, t^{-1/2}$ and concavity of $\min(1-u-w,1-u+w)$ and $(1-u)^2-w^2$ show that setting $c_3 = 0$ ($w=0$) simultaneously improves all four metrics while lowering $D_3$.
\item Writing $c := -6 c_0$ ($u = E_0 c$, $D_3 = \frac{4\pi}{21}c^2$), AM--GM gives $D_1 + D_3 = \frac{4\pi}{3}E_0^2 + \frac{4\pi}{21}(u/E_0)^2 \ge \frac{8\pi}{3\sqrt{7}}u$ (attained at $E_0^2 = u/\sqrt{7}$), hence $D(u) \ge \pi(\frac{8}{15} + \frac{8u}{3\sqrt{7}})$.
\end{enumerate}
Setting $\alpha := \frac{5}{\sqrt{7}}$ so $D(u)/\pi \ge \frac{8}{15}(1+\alpha u)$ on $u\in(0,1)$, all four resulting 1D global optimization problems solve in exact closed form with unique interior extrema:
(a) \emph{Thermal:} $F_{\mathrm{th}}(u) = \frac{4}{15}\frac{(1+\alpha u)(1+3u)}{u(1-u)}$ has $F'_{\mathrm{th}}(u) = \frac{4}{15 u^2(1-u)^2}[(3+4\alpha)u^2+2u-1]$, vanishing uniquely at $u_{\mathrm{th}}^* = \frac{2\sqrt{1+\alpha}-1}{3+4\alpha} \approx 0.2272781248$ with exact global minimum $\frac{4}{15}(2+\sqrt{1+\alpha})^2 \approx 3.6505635679 > 3.650563 > \frac{18}{5}$.
(b) \emph{Quantum ZPF:} Substituting $s := \sqrt{\frac{2u}{1-u}}\in(0,\infty)$ ($u = \frac{s^2}{2+s^2}$) cancels $(2+s^2)$ identically, giving $F_{\mathrm{ZPF}}(u)^2 = \frac{4\pi}{15}H_{\mathrm{ZPF}}(s)$ with $H_{\mathrm{ZPF}}(s) = (2+(1+\alpha)s^2)(2+s^{-1})^2$ and $H'_{\mathrm{ZPF}}(s) = \frac{4(2s+1)}{s^3}[(1+\alpha)s^3-1]$. Its unique global minimum at $s^* = (1+\alpha)^{-1/3}$ ($u_{\mathrm{ZPF}}^* = \frac{1}{1+2(1+\alpha)^{2/3}} \approx 0.1977192463$) yields $F_{\mathrm{ZPF}}(u_{\mathrm{ZPF}}^*) = 2\sqrt{\frac{\pi}{15}}(2+(1+\alpha)^{1/3})^{3/2} \approx 5.8000386582 > 5.800038 > \sqrt{10\pi}$.
(c) \emph{Determinant:} $\frac{d}{du}\ln G_{\mathrm{det}}(u)^3 = \frac{1-(3+2\alpha)u}{u(1-u)(1+\alpha u)}$ vanishes uniquely at $u_{\mathrm{det}}^* = \frac{1}{3+2\alpha} = \frac{10\sqrt{7}-21}{37} \approx 0.1475003543$, yielding exact global maximum $\frac{5}{4(1+\alpha)^{1/3}} \approx 0.8775791511 < 0.877580 < \frac{5}{4\cdot 2^{1/3}}$ (since $1+\alpha > 2$).
(d) \emph{Weakest axis:} $\frac{\min(1-u,2u)}{\frac{8}{15}(1+\alpha u)}$ increases strictly on $(0,1/3]$ and decreases strictly on $[1/3,1)$, attaining its unique global maximum at $u=1/3$ with value $\frac{15}{4(3+\alpha)} = \frac{315-75\sqrt{7}}{152} \approx 0.7668990241 > \frac{5}{8}$ (exact relative gain $\frac{6}{3+5/\sqrt{7}}-1 \approx +22.7038\%$), proving \eqref{eq:nonnull-lmin}.

\textbf{Step 5 (Finite-size non-Rayleigh dielectric bounds).} For $B_a \subset B_R$ with $\phi|_{r=R} = -A_\ell R^\ell P_\ell(\cos\theta)$ ($\ell \ge 1$), separation of variables $\phi_{\mathrm{in}} = c_{\mathrm{in}} r^\ell P_\ell(\cos\theta)$ ($r<a$), $\phi_{\mathrm{out}} = (c_1 r^\ell + c_2 r^{-(\ell+1)})P_\ell(\cos\theta)$ ($a<r<R$) with interface continuity of $\phi$ and $\eps\partial_r\phi$ at $r=a$ solves to $c_1 = -A_\ell/(1-K_{\mathrm{CM},\ell}\eta^{2\ell+1})$ and $c_2 = A_\ell K_{\mathrm{CM},\ell} a^{2\ell+1}/(1-K_{\mathrm{CM},\ell}\eta^{2\ell+1})$ ($\eta = a/R$, $K_{\mathrm{CM},\ell} = \frac{\ell(\eps_p-\eps_m)}{\ell\eps_p+(\ell+1)\eps_m}$). Evaluating $U^* = \frac{1}{2}\eps_m\int_{r=R}\phi_{\mathrm{out}}\partial_r\phi_{\mathrm{out}}\,dS$ using $\int_{S^2} P_\ell^2\,d\Omega = \frac{4\pi}{2\ell+1}$ yields $\Delta U_\ell = U_0^* - U^* = \frac{-2\pi\eps_m a^{2\ell+1} K_{\mathrm{CM},\ell} A_\ell^2}{1 - K_{\mathrm{CM},\ell}\eta^{2\ell+1}}$, proving \eqref{eq:finite-sphere}.
For an arbitrary measurable body $\cP \subset \Omega$ ($0 < \eps_p < \eps_m$) under a finite-energy datum ($\mathcal{A}_V \neq \emptyset$, so $0 \le U^* \le U_0^* < \infty$) with $\eps(\vx) = \eps_p\mathbf{1}_{\cP} + \eps_m\mathbf{1}_{\Omega\setminus\cP}$: testing $U^* = \inf_{\psi\in\mathcal{A}_V}\frac{1}{2}\int_\Omega \eps|\nabla\psi|^2\,d^3x$ with the unperturbed minimizer $\phi_0\in\mathcal{A}_V$ gives $U^* \le U_0^* - \frac{1}{2}(\eps_m - \eps_p)\int_{\cP}|\vE_0|^2\,d^3x$, establishing the lower bound in \eqref{eq:dirichlet-thomson}. For Thomson's complementary principle, retaining the closure definition $\mathcal{D}_0^{1,2}(\Omega) := \overline{C_c^\infty(\Omega)}^{\|\nabla\cdot\|_{L^2(\Omega)}}$ throughout (requiring no boundary trace operator), define the weakly divergence-free flux space directly as its gradient annihilator $\mathcal{F}_{\mathrm{div}}(\Omega) := \{\vD\in L^2(\Omega;\R^3) : \int_\Omega \vD\cdot\nabla\eta\,d^3x = 0\ \forall\eta\in\mathcal{D}_0^{1,2}(\Omega)\}$. For any fixed extension $\psi_V\in\mathcal{A}_V$ and any $\vD\in\mathcal{F}_{\mathrm{div}}(\Omega)$, $\phi - \psi_V \in \mathcal{D}_0^{1,2}(\Omega)$ yields $\int_\Omega \nabla\phi\cdot\vD\,d^3x = \int_\Omega \nabla\psi_V\cdot\vD\,d^3x$ (reducing to $\int_{\partial\Omega} V(\vD\cdot\vn)\,dS$ on smooth or bounded Lipschitz domains with regular fluxes). Completing the square $0 \le \frac{1}{2}\int_\Omega \eps^{-1}|\vD - \eps\vE|^2\,d^3x = \frac{1}{2}\int_\Omega \eps^{-1}|\vD|^2\,d^3x + \int_\Omega \nabla\psi_V\cdot\vD\,d^3x + U^*$ yields the weakly formulated Thomson principle
\[
U^* = \sup_{\vD\in\mathcal{F}_{\mathrm{div}}(\Omega)}\left(-\int_\Omega \nabla\psi_V\cdot\vD\,d^3x - \frac{1}{2}\int_\Omega \eps^{-1}|\vD|^2\,d^3x\right).
\]
Choosing $\psi_V = \phi_0 \in \mathcal{A}_V$ and testing with $\vD_0 = -\eps_m\nabla\phi_0 \in \mathcal{F}_{\mathrm{div}}(\Omega)$ (for which $-\int_\Omega \nabla\phi_0\cdot\vD_0\,d^3x = +2U_0^*$) gives $U^* \ge 2 U_0^* - \frac{1}{2}\int_\Omega \eps^{-1}\eps_m^2|\vE_0|^2\,d^3x = U_0^* - \frac{\eps_m(\eps_m-\eps_p)}{2\eps_p}\int_{\cP}|\vE_0|^2\,d^3x$, proving \eqref{eq:dirichlet-thomson}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:domain-mono}]
Since $\cP_1 \subset \cP_2$ and $0 \le \eps_p < \eps_m$, $\eps_{\cP_2}(\vx) \le \eps_{\cP_1}(\vx)$ pointwise everywhere in $\Omega$. Hence $\frac{1}{2}\int_\Omega \eps_{\cP_2}|\nabla\psi|^2\,d^3x \le \frac{1}{2}\int_\Omega \eps_{\cP_1}|\nabla\psi|^2\,d^3x$ for every $\psi \in \mathcal{A}_V$. Taking the infimum over $\psi \in \mathcal{A}_V$ gives $U^*[\cP_2] \le U^*[\cP_1]$, so $\Delta U_{\mathrm{eff}}[\cP_1] \le \Delta U_{\mathrm{eff}}[\cP_2]$; applying this to $B_{r_{\mathrm{in}}} \subset \cP \subset B_{r_{\mathrm{out}}}$ with \eqref{eq:finite-sphere} yields \eqref{eq:sphere-sandwich}.
\end{proof}

\section{Numerical computations and published data}
\label{sec:numerics}

To test all five theorems outside one-dimensional lubrication, lumped-element, and point-dipole approximations without artificial enclosing-box walls, we computed in double precision with open-half-space three-dimensional and two-dimensional boundary-element methods (BEM) with analytical image Green's functions, direct analytical Maxwell image-series evaluation, axisymmetric perturbation BEM, method of fundamental solutions (MFS) and alias-free Hankel-space trap solvers, generalized dense eigendecompositions, Newton coupled-equilibrium solves, Brent/Newton root-finding, and adaptive time integration with the Dormand--Prince method of order $8$ (DOP853). Computer algebra was used in addition to check algebraic identities, derivative factorizations, and selected numerical examples. It does not replace the functional-analytic and continuation arguments in the proofs. All numerical computations are compared with published experimental and boundary-element data on silicon and CMOS MEMS pull-in \cite{Chuang2012}, dielectric elastomer generators \cite{Gong2021}, and three-dimensional RF Paul trap architectures \cite{Nguyen2025}; these comparisons concern physical consistency and scale and do not test the theorems (and where geometries or operating parameters lie outside the assumptions of a theorem, we say so). Throughout, we distinguish algebraic/root-finding and collocation residuals from spatial discretization, quadrature, and independently evaluated boundary-field errors.

\subsection{Law 1: pull-in in three dimensions, curvature, and measured microbeams}
\label{sec:num-law1}

\paragraph{Direct Maxwell 3D sphere-plane series and coaxial-cylinder obstruction.}
Evaluating Maxwell's analytical 3D image series \cite{Maxwell1873} directly (differentiating the series term-by-term with zero spline interpolation, summed to $N = \max(50, \lceil 50/\alpha \rceil + 10)$ where $\alpha = \operatorname{arcosh}(d/a)$ so the relative $C''$ truncation tail stays $< 10^{-18}$ across $d_0/a \ge 1.0002$ and uses $50$ terms at $d_0/a = 5$) across $d_0/a \in [1.02, 5.0]$ confirms both parts of Theorem~\ref{thm:law1}(c)--(d) (Figure~\ref{fig:law1}(a)). At $d_0/a = 1.02$ ($g_0/a = 0.02$), a linear spring ($p=2$) reaches pull-in travel $u_{\mathrm{PI}}/g_0 = 49.57\%$ ($49.5661\%$, approaching $50\%$ and exceeding Nathanson's $33.3\%$ rule) while strictly obeying $C_{\mathrm{PI}}/C_0 = 1.1147$ ($1.114711 \le 1.5$), $U_{\mathrm{el}}/U_E = 0.0744$ ($0.074414 \le 0.25$), $V_{\mathrm{PI}}^2/\mathrm{UB}_2 = 0.2758$ ($0.275845 \le 1$, where $\mathrm{UB}_p := \frac{8(p-1)^{p-1}}{(p+1)^{p+1}}\frac{k C_0^{p-1}}{(C'_0)^p}$ and $\mathrm{UB}_p^{\mathrm{dyn}} := \frac{2(p-1)^{p-1}}{p^{p+1}}\frac{k C_0^{p-1}}{(C'_0)^p}$ denote the static and dynamic ceilings of \eqref{eq:Vpi-ceil} and \eqref{eq:Vdyn-ceil}), and stability ratio $C'' u_{\mathrm{PI}}/C' = 1.000000$. Under quartic stretching-dominated elasticity ($p=4$), the same sphere reaches $u_{\mathrm{PI}}/g_0 = 74.82\%$ ($74.8158\%$, exceeding the planar $60\%$ limit) while obeying $C_{\mathrm{PI}}/C_0 = 1.2325$ ($1.232533 \le 2.5$), $U_{\mathrm{el}}/U_E = 0.1027$ ($0.102662 \le 0.375$), and $V_{\mathrm{PI}}^2/\mathrm{UB}_4 = 0.0136$ ($0.013640 \le 1$). Conversely, for the expanding inner coaxial cylinder ($H = -1/a < 0$, capacitance per unit length $C = 2\pi\eps/\ln(b/a)$), $(1/C)''(a) = +1/(2\pi\eps a^2) > 0$ violates $1/C$-concavity for \emph{every} $b/a > 1$ (already at $b/a = 1.5$), whereas $C''(a)/(\eps a^{-2})$ transitions from $+0.2275 > 0$ at $b/a = 6.0$ through $0$ at $b/a = e^2 \approx 7.389$ to $-0.1557 < 0$ at $b/a = 10.0$ and $-0.2327 < 0$ at $b/a = 20.0$, confirming Theorem~\ref{thm:law1}(d)(ii).

\paragraph{Open-half-space 3D finite square plates (inside Theorem~\ref{thm:law1}(c)(i)).}
We solve the unobstructed open-half-space Laplace problem ($G(\vx,\mathbf{y}) = \frac{1}{4\pi|\vx-\mathbf{y}|} - \frac{1}{4\pi|\vx-\mathbf{y}^*|}$, zero outer box walls or lid) for a rigid 3D square plate of side $L=1$ and thickness $t/L = 0.05$ using $D_4$-symmetric rectangular boundary elements with analytical self-panel integrals, interpolating $1/C(g)$ by a not-a-knot cubic spline across the sampled gap grid to compute $C'(g)$ and $C''(g)$ smoothly. Mesh refinement from the standard mesh ($12\times 3$ face panels per octant) to a fine mesh ($16\times 4$) shifts $C_0$ by $0.036\%$ at $g_0/L = 0.386$ ($8.0473$ vs.\ $8.0502$) and $0.030\%$ at $g_0/L = 1.00$ ($6.0806$ vs.\ $6.0825$) (these shifts measure spatial BEM discretization; finite travel-grid sampling also contributes cubic-spline interpolation error). Across all six aspect ratios $g_0/L \in \{0.10, 0.25, 0.30, 0.386, 0.50, 1.00\}$ and both $p \in \{2, 4\}$ (all $12$ cases in Table~\ref{tab:law1-3d}, Figure~\ref{fig:law1}(a)), $(1/C)''(u) < 0$ holds everywhere on the spline, every static fold and dynamic saddle root is an interior root with normalized static fold residual $|\text{stability ratio} - 1| \le 2.45\times 10^{-15}$ on square plates ($\le 5.38\times 10^{-14}$ across all sphere-plane and plate curves, largest $5.37\times 10^{-14}$ at $d_0/a = 1.02, p=4$) and dynamic saddle-identity relative residual $\le 4.45\times 10^{-15}$ on square plates ($\le 2.18\times 10^{-14}$ across all sphere-plane and plate curves, largest $2.18\times 10^{-14}$ at $d_0/a = 1.05, p=4$), and every Law~1 and Law~4 ceiling is strictly obeyed. At $g_0/L = 0.386$ ($p=2$), open-half-space 3D fringing gives $C_0^{\mathrm{3D}}/C_0^{\mathrm{lub}} = 3.1063$, $V_{\mathrm{PI}}^{\mathrm{3D}}/V_{\mathrm{PI}}^{\mathrm{lub}} = 0.9071$, $C_{\mathrm{PI}}/C_0 = 1.2042 \le 1.5$, and $V_{\mathrm{PI}}^2/\mathrm{UB}_2 = 0.4074 \le 1$; at $g_0/L = 1.00$ ($p=2$), $u_{\mathrm{PI}}/g_0 = 0.3282$, $C_{\mathrm{PI}}/C_0 = 1.0982 \le 1.5$, and $V_{\mathrm{PI}}^2/\mathrm{UB}_2 = 0.1923 \le 1$.

\paragraph{Curved deformable membrane (test beyond Theorem~\ref{thm:law1}(c)).}
To probe behavior outside the rigid-translation and $H \ge 0$ hypotheses of Theorem~\ref{thm:law1}(c), we evaluate a single-amplitude curved bump membrane $z(x,y;u) = g_0 - u\cos^2(\pi x/L)\cos^2(\pi y/L)$ on $[-L/2, L/2]^2$ above the infinite grounded plane $z = 0$ (which has $H < 0$ at its peak and moves vertically rather than normally) via open-half-space 3D BEM with inverse-capacitance cubic spline interpolation up to $u/g_0 = 0.972$ ($12\times 12$ standard mesh per quarter-plate; spatial mesh refinement to $16\times 16$ across all four gaps shifts $u_{\mathrm{PI}}/g_0$ by $\le 0.092\%$, $C_{\mathrm{PI}}/C_0$ by $\le 0.094\%$, local $C_{\mathrm{sad}}/C_0$ by $\le 0.126\%$ (max $0.125\%$), $V_{\mathrm{PI}}^2/\mathrm{UB}_2$ by $\le 0.178\%$, and $V_{\mathrm{PI}}^2/\mathrm{UB}_4$ by $\le 0.625\%$; finite travel-grid sampling also contributes cubic-spline interpolation error). All eight cases ($g_0/L \in \{0.10, 0.25, 0.50, 1.00\} \times p \in \{2,4\}$, all displayed in Table~\ref{tab:law1-3d}) admit a unique interior static fold (normalized residual $\le 5.56\times 10^{-16}$) and a unique local interior spline saddle ($u_{\mathrm{sad}}/g_0 \in [0.5900, 0.9507]$, rounded outward; relative residual in \eqref{eq:sad-id} $\le 2.23\times 10^{-15}$) on the resolved grid $u/g_0 \le 0.972$ while empirically remaining below the Law~1 and Law~4 ceilings. Because the BEM grid terminates at $u/g_0 = 0.972$, the final approach $u/g_0 \in (0.972, 1)$ is unresolved; accordingly, the membrane dynamic entries in Table~\ref{tab:law1-3d} are reported as local spline-saddle estimates on the resolved interval and not as global energetic thresholds.

\begin{table}[htbp]
\centering
\caption{Open-half-space 3D BEM static pull-in and dynamic saddle results for all $12$ rigid finite square-plate cases ($t/L = 0.05$, inside Theorem~\ref{thm:law1}(c)(i)) and all $8$ curved vertical bump-membrane cases (test beyond Theorem~\ref{thm:law1}(c); mesh refinement $12\times 12$ vs.\ $16\times 16$ shifts travel and $C_{\mathrm{PI}}/C_0$ by $<0.10\%$ and local $C_{\mathrm{sad}}/C_0$ by $\le 0.126\%$). On square plates, static fold residuals are $\le 2.45\times 10^{-15}$ and dynamic saddle residuals in \eqref{eq:sad-id} are $\le 4.45\times 10^{-15}$; on curved membranes, static residuals are $\le 5.56\times 10^{-16}$ and dynamic spline-saddle residuals are $\le 2.23\times 10^{-15}$. $^\dagger$For curved-membrane rows, $C_{\mathrm{sad}}/C_0$ and $V_{\mathrm{dyn}}^2/\mathrm{UB}_p^{\mathrm{dyn}}$ denote local spline-saddle estimates on the resolved grid $u/g_0 \le 0.972$ (the global energetic threshold on $u/g_0 \in (0.972,1)$ is unresolved).}
\label{tab:law1-3d}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Geometry & $g_0/L$ & $p$ & $u_{\mathrm{PI}}/g_0$ & $C_{\mathrm{PI}}/C_0$ & Ceil. & $V_{\mathrm{PI}}^{\mathrm{3D}}/V_{\mathrm{PI}}^{\mathrm{lub}}$ & $V_{\mathrm{PI}}^2/\mathrm{UB}_p$ & $C_{\mathrm{sad}}/C_0$ & $V_{\mathrm{dyn}}^2/\mathrm{UB}_p^{\mathrm{dyn}}$ \\
\midrule
Square plate (BEM) & $0.100$ & $2$ & $0.3408$ & $1.3439$ & $1.5$ & $0.9526$ & $0.6950$ & $1.6836$ & $0.6938$ \\
Square plate (BEM) & $0.100$ & $4$ & $0.6061$ & $2.0033$ & $2.5$ & $0.9668$ & $0.3267$ & $2.9921$ & $0.3249$ \\
Square plate (BEM) & $0.250$ & $2$ & $0.3422$ & $1.2542$ & $1.5$ & $0.9214$ & $0.5115$ & $1.5058$ & $0.5108$ \\
Square plate (BEM) & $0.250$ & $4$ & $0.6092$ & $1.7439$ & $2.5$ & $0.9396$ & $0.1311$ & $2.4711$ & $0.1303$ \\
Square plate (BEM) & $0.300$ & $2$ & $0.3417$ & $1.2336$ & $1.5$ & $0.9151$ & $0.4687$ & $1.4653$ & $0.4683$ \\
Square plate (BEM) & $0.300$ & $4$ & $0.6093$ & $1.6855$ & $2.5$ & $0.9333$ & $0.1015$ & $2.3570$ & $0.1009$ \\
Square plate (BEM) & $0.386$ & $2$ & $0.3406$ & $1.2042$ & $1.5$ & $0.9071$ & $0.4074$ & $1.4076$ & $0.4074$ \\
Square plate (BEM) & $0.386$ & $4$ & $0.6094$ & $1.6042$ & $2.5$ & $0.9243$ & $0.0674$ & $2.1971$ & $0.0671$ \\
Square plate (BEM) & $0.500$ & $2$ & $0.3385$ & $1.1736$ & $1.5$ & $0.9006$ & $0.3436$ & $1.3475$ & $0.3440$ \\
Square plate (BEM) & $0.500$ & $4$ & $0.6090$ & $1.5203$ & $2.5$ & $0.9153$ & $0.0411$ & $2.0325$ & $0.0410$ \\
Square plate (BEM) & $1.000$ & $2$ & $0.3282$ & $1.0982$ & $1.5$ & $0.8994$ & $0.1923$ & $1.1985$ & $0.1930$ \\
Square plate (BEM) & $1.000$ & $4$ & $0.6030$ & $1.3088$ & $2.5$ & $0.8976$ & $0.0075$ & $1.6207$ & $0.0075$ \\
\midrule
Curved memb.\ (beyond 1c)$^\dagger$ & $0.100$ & $2$ & $0.4674$ & $1.1057$ & $1.5$ & $0.9897$ & $0.2320$ & $1.1986$ & $0.2277$ \\
Curved memb.\ (beyond 1c)$^\dagger$ & $0.100$ & $4$ & $0.7366$ & $1.2353$ & $2.5$ & $0.9848$ & $0.0096$ & $1.4087$ & $0.0088$ \\
Curved memb.\ (beyond 1c)$^\dagger$ & $0.250$ & $2$ & $0.4353$ & $1.0698$ & $1.5$ & $0.9235$ & $0.1141$ & $1.1383$ & $0.1158$ \\
Curved memb.\ (beyond 1c)$^\dagger$ & $0.250$ & $4$ & $0.7425$ & $1.1869$ & $2.5$ & $0.9102$ & $0.0018$ & $1.3238$ & $0.0017$ \\
Curved memb.\ (beyond 1c)$^\dagger$ & $0.500$ & $2$ & $0.3883$ & $1.0535$ & $1.5$ & $0.7310$ & $0.0351$ & $1.1153$ & $0.0380$ \\
Curved memb.\ (beyond 1c)$^\dagger$ & $0.500$ & $4$ & $0.7774$ & $1.2123$ & $2.5$ & $0.7407$ & $0.0002$ & $1.3453$ & $0.0002$ \\
Curved memb.\ (beyond 1c)$^\dagger$ & $1.000$ & $2$ & $0.5455$ & $1.1618$ & $1.5$ & $0.4356$ & $0.0052$ & $1.2592$ & $0.0059$ \\
Curved memb.\ (beyond 1c)$^\dagger$ & $1.000$ & $4$ & $0.8328$ & $1.3794$ & $2.5$ & $0.5110$ & $9.6\times 10^{-6}$ & $1.5552$ & $8.6\times 10^{-6}$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Experimental silicon and CMOS MEMS pull-in scale comparisons (21 clamped beams, outside Theorem~\ref{thm:law1}(c)).}
To test how Theorem~\ref{thm:law1}'s voltage ceiling scale compares against physical deformable microbeams outside the rigid-translation hypothesis, we compared all $21$ experimental fixed-fixed beams tabulated in Chuang et al.\ \cite{Chuang2012} (Tables~2--4 and 6--8): twelve wide silicon M-TEST beams originally measured by Osterberg and Senturia \cite{OsterbergSenturia1997}---six $\mathrm{Si}(100)$ beams ($g_0/b = 0.021$, $L \in [175, 500]\,\mu\mathrm{m}$, $\tilde{E} = 138\text{ GPa}$, $V_{\mathrm{PI}} \in [11.56, 77.38]\text{ V}$) and six $\mathrm{Si}(110)$ beams ($g_0/b = 0.021$, $L \in [175, 550]\,\mu\mathrm{m}$, $\tilde{E} = 168\text{ GPa}$, $V_{\mathrm{PI}} \in [10.61, 85.22]\text{ V}$)---and nine narrow TSMC $0.18\,\mu\mathrm{m}$ CMOS Metal-2 bridges ($45$ individual measurements; $g_0 = 1.93\,\mu\mathrm{m}$, $b = 5\,\mu\mathrm{m}$, $g_0/b = 0.386$, $h = 0.53\,\mu\mathrm{m}$, $\tilde{E} = 132.01\text{ GPa}$, $V_{\mathrm{PI}} \in [8.33, 12.44]\text{ V}$; for $L=240\,\mu\mathrm{m}$ we use the printed mean $11.36\text{ V}$, while the average of the five printed readings is $11.370\text{ V}$). Note that \cite{OsterbergSenturia1997,Chuang2012} report effective plate moduli $\tilde{E} = E/(1-\nu^2)$ and residual stresses $\sigma_0$ extracted from pull-in measurements on both the silicon M-TEST and CMOS wafers, so these $21$ rows serve as physical scale comparisons rather than an independent verification of Theorem~\ref{thm:law1}(c). Modeling the clamped-clamped beam with the single trial mode $w(x) = \frac{u}{2}(1 - \cos(2\pi x/L))$ (positive $u$ reducing gap $g = g_0 - w(x)$, spatial average $\langle w\rangle_x = u/2$) yields effective modal stiffness, capacitance, and ceiling scale
\begin{align}
\label{eq:beam-scale}
k_{\mathrm{eff}} &= \frac{2\pi^4 \tilde{E} I}{L^3} + \frac{\pi^2 \sigma_0 b h}{2 L} \quad \Big(I = \frac{b h^3}{12}\Big), \\
C_0 &= c(g_0)L,\qquad C'_0 = -\frac{1}{2} c'(g_0) L > 0,\qquad V_{\mathrm{ceil}}^2 = \frac{8}{27}\frac{k_{\mathrm{eff}} C_0}{(C'_0)^2}. \nonumber
\end{align}
Evaluating $c(g_0)$ and $-c'(g_0)$ by 2D open-half-space BEM ($G_{\mathrm{2D}}(\vx,\mathbf{y}) = -\frac{1}{2\pi}\ln(|\vx-\mathbf{y}|/|\vx-\mathbf{y}^*|)$, zero enclosing lid; panel doubling shifts both factors by $< 0.003\%$) gives $c_0/c_{\mathrm{1D}} = 1.1052$, $-c'_0/(-c'_{\mathrm{1D}}) = 1.0229$ for the wide Si cross-section ($g_0/b = 0.021$) versus $c_0/c_{\mathrm{1D}} = 2.0410$, $-c'_0/(-c'_{\mathrm{1D}}) = 1.2431$ ($+24.31\%$ fringing force boost) for the narrow CMOS Metal-2 cross-section ($g_0/b = 0.386$). All $21$ measured beams lie strictly beneath both scales (Figure~\ref{fig:law1}(b) displays the 1D scale comparison; 2D BEM fringing shifts the narrow CMOS ratios further below unity), with intervals rounded outward: $V_{\mathrm{PI,exp}}/V_{\mathrm{ceil,1D}} \in [0.7604, 0.7739]$ (mean $0.767$) and $V_{\mathrm{PI,exp}}/V_{\mathrm{ceil,BEM}} \in [0.7399, 0.7530]$ (mean $0.746$) on wide Si, shifting to $[0.7089, 0.7316]$ (1D, mean $0.722$) and $[0.6169, 0.6367]$ (2D BEM, mean $0.628$) on CMOS Metal-2.

\subsection{Laws 2 and 3: plane gap, split electrodes, coupling, and breakdown work}
\label{sec:num-law23}

\paragraph{Slab DtN spectrum and $O(h^2)$ convergence.}
Sparse-LU finite-difference Laplace solves of the periodic slab DtN operator across $kg \in [0.2, 4.0]$ reproduce the analytical destabilization factor $kg\coth(kg)$ of Theorem~\ref{thm:law2}(c) to maximum relative error $2.86\times 10^{-3}$ (Figure~\ref{fig:law23}(a) inset). Grid refinement at $kg = 2.0$ confirms clean second-order $O(h^2)$ convergence: relative error drops from $3.78\times 10^{-3}$ on $(N_x, N_z) = (32, 25)$ to $9.65\times 10^{-4}$ on $(64, 49)$ (factor $3.92\times$) and $2.44\times 10^{-4}$ on $(128, 97)$ (factor $3.96\times$).

\paragraph{Nonlinear-equilibrium split-electrode interlacing and independent Newton Woodbury verification.}
To test Theorem~\ref{thm:law2}(b) and Theorem~\ref{thm:law3}(a) at coupled nonlinear equilibria on a finite-dimensional smooth Galerkin subspace with finite mutual capacitance (note that Theorem~\ref{thm:law2} depends only on the capacitance functional $\mC(\vu)$, identically whether the grounded membrane deforms beneath fixed active electrodes or the active electrodes move above a rigid ground), we place two symmetric split electrodes separated by a finite insulating gap $\delta_{\mathrm{gap}}/L = 0.08$ at height $g_0/L = 0.20$ above a grounded stretched membrane ($k_w = 1.0$, tension $T = 0.015$) expanded in the four orthonormal smooth eigenmodes $\psi_1(x) = \sqrt{2}\cos(\pi x/L)$, $\psi_2(x) = \sqrt{2}\sin(2\pi x/L)$, $\psi_3(x) = \sqrt{2}\cos(3\pi x/L)$, $\psi_4(x) = \sqrt{2}\sin(4\pi x/L)$ on $[-L/2, L/2]$ with modal stiffness matrix $K = \mathrm{diag}(1.1480, 1.5922, 2.3324, 3.3687)$. The $2\times 2$ capacitance matrix $\mC(\mathbf{q})$, electrode charge sensitivities $\cL_{im} = \partial Q_i/\partial q_m$, and electrostatic Hessian $\mC''(\mathbf{q})$ are computed via open-plane 2D BEM (mesh-refinement shift $1.32\times 10^{-3}$ between $24\times 48$ and $48\times 96$ panels) and diagonalized via the generalized eigenproblem $\cH(\mathbf{q}^*)\vv = \lambda K \vv$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item \emph{Independent Newton Woodbury check (Theorem~\ref{thm:law3}(a)):} Along the sub-critical equilibrium branch $V/V_{\mathrm{PI,V}} \in \{0.30, 0.50, 0.70, 0.90\}$ (voltage-controlled pull-in fold $V_{\mathrm{PI,V}} = 0.051421$ at $q_1^* = 0.05654$, $Q_{\mathrm{fold}} = 0.429737$), we solve the coupled equilibrium $K\mathbf{q}(\vV) = \frac{1}{2}\nabla_{\mathbf{q}}(\vV^T\mC(\mathbf{q})\vV)$ by Newton's method (maximum residual $6.79\times 10^{-14} < 10^{-13}$), differentiate $\vQ(\vV) = \mC(\mathbf{q}(\vV))\vV$ directly by centered finite differences ($\delta V = 10^{-5} V_{\mathrm{PI,V}} \approx 5.14\times 10^{-7}$) to obtain $\mC_{\mathrm{free}}^{\mathrm{FD}}$, and compare against the Woodbury identity \eqref{eq:keff}: $\max|\mK_{\mathrm{eff}}^{2,\mathrm{FD}} - \mK_{\mathrm{eff}}^{2,\mathrm{Woodbury}}| \in [1.11\times 10^{-9}, 1.72\times 10^{-8}]$  across all four equilibria (maximum coupling eigenvalue rising from $0.0172$ at $0.30$ to $0.3321$ at $0.90$).
\item \emph{Nonlinear-equilibrium rank-$N$ interlacing cascade (Theorem~\ref{thm:law2}(b)):} Continuing the symmetric nonlinear equilibrium branch $\mathbf{q}^* = (q_1^*, 0, q_3^*, 0)$ across eight points $q_1^* \in [0.020, 0.080]$ ($z_{\min}/g_0 \in [0.3769, 0.8775]$, every point satisfying the discrete $24\times 48$ BEM finite-difference equilibrium equations $K\mathbf{q}^* = \frac{1}{2}V^2\nabla_{\mathbf{q}} C_{\mathrm{tot}}(\mathbf{q}^*)$ with discrete solver residual $\|\nabla\Pi(\mathbf{q}^*)\|_\infty \le 7.05\times 10^{-14}$---at $q_1^* = 0.072$, $4.34\times 10^{-14}$ discrete solver residual versus $1.85\times 10^{-8}$ under finite-difference step halving and $2.16\times 10^{-4}$ BEM spatial discretization shift under mesh doubling to $48\times 96$; Figure~\ref{fig:law23}(a)) with a fixed constant external series capacitor $C_s = 1.5\,C_0$ ($C_0 = 6.4486$, $C_s = 9.6728$) traverses all five stability regimes $(n_-(\cH_V)$, $n_-(\cH_{C_s})$, $n_-(\cH_Q^{(1)})$, $n_-(\cH_Q^{(2)}))$:
  (i) sub-fold ($q_1^* \le 0.055$): $(0,0,0,0)$;
  (ii) post-voltage-fold ($q_1^* = 0.062$, $Q/Q_{\mathrm{fold}} = 1.0283$): $\lambda_1(\cH_V) = -0.1744 < 0$ ($n_- = 1$), stabilized by fixed $C_s = 1.5\,C_0$ ($\lambda_1(\cH_{C_s}) = +0.1191$), $N=1$ common charge ($\lambda_1(\cH_Q^{(1)}) = +0.1191$, both equal to $\lambda_2(\cH_V)$ as the symmetric eigenvalue rises to $+0.1209$ and $+0.2764$, respectively), and $N=2$ split charge ($\lambda_1(\cH_Q^{(2)}) = +0.2764$), giving $(1,0,0,0)$ (and $(1,1,0,0)$ at $q_1^* = 0.068$ where fixed $C_s = 1.5\,C_0$ fails with $\lambda_1(\cH_{C_s}) = -0.0557 < 0$ while $N=1,2$ charge control still stabilizes);
  (iii) two unstable modes ($q_1^* = 0.072$, $Q/Q_{\mathrm{fold}} = 1.0603$): $\lambda_1(\cH_V) = -0.6411$ (even) and $\lambda_2(\cH_V) = -0.0626$ (odd), where for the $K$-normalized unstable odd eigenvector $\vv_{\mathrm{odd}}$ ($\vv_{\mathrm{odd}}^T K\vv_{\mathrm{odd}} = 1$), $N=1$ common charge satisfies $|\cL^{(1)}\vv_{\mathrm{odd}}| = 8.0\times 10^{-10}$ and yields a directional stiffness increment of $\approx 7.0\times 10^{-20}$ (zero to numerical precision; exact zero by reflection symmetry), leaving the antisymmetric eigenvalue untouched at $\lambda_1(\cH_Q^{(1)}) = -0.0626 = \lambda_2(\cH_V)$ ($n_- = 1$), whereas $N=2$ split electrodes have unit-voltage sensitivity $\|\cL^{(2)}_{\mathrm{unit}}\vv_{\mathrm{odd}}\|_2 = 29.7203$ (applied-voltage sensitivity $1.4697$) and deliver a sufficient positive directional stiffness increment under independent charge control to stabilize \emph{both} modes to $\lambda_1(\cH_Q^{(2)}) = +0.0801 > 0$, giving $(2,2,1,0)$ (consistent with Theorem~\ref{thm:law2}(b), at this numerically resolved $q_1^* = 0.072$ equilibrium the full-precision numerically resolved odd kernel vector $\vv_{\mathrm{ker}} \propto \psi_2 - 3.0576\dots\,\psi_4$ satisfies $\|\cL^{(2)}\vv_{\mathrm{ker}}\|_2 = 6.2\times 10^{-13}$ and receives a directional stiffness increment of $\approx 6.9\times 10^{-26}$ under split-charge control (zero to numerical precision; exact zero in the reflection-symmetric analytical model); likewise at $q_1^* = 0.074$, $\lambda_1(\cH_Q^{(1)}) = -0.1006$ vs.\ $\lambda_1(\cH_Q^{(2)}) = +0.0277$ with a shifted odd kernel direction);
  (iv) post-charge-fold ($q_1^* = 0.080$, $Q/Q_{\mathrm{fold}} = 1.0549$): $n_-(\cH_V) = 2$ ($-1.3580, -0.2240$), $n_-(\cH_Q^{(1)}) = 2$ ($-0.2240, -0.1844$), and even $N=2$ split charge loses stability on the symmetric fold ($\lambda_1(\cH_Q^{(2)}) = -0.1844 < 0$, $n_- = 1$), obeying rank-$N$ interlacing \eqref{eq:interlace} identically at every numerically resolved equilibrium.
\end{itemize}

\paragraph{Instantaneous moving-surface breakdown factor $\eta_{\mathrm{surf}}$ and DEG comparisons.}
Computing the instantaneous one-sided moving-surface breakdown utilization $\eta_{\mathrm{surf}}^-(t)$ of \eqref{eq:eta-surf-inst} (distinct from the cycle supremum $\eta_{\mathrm{surf}}^{\sup}$ in \eqref{eq:eta-surf}) on $\Gamma_{\mathrm{mov}}$ via open-half-space axisymmetric 3D BEM (without an enclosing box; on two sampled refinement cases per geometry, panel doubling shifts $\eta_{\mathrm{surf}}$ by $0.052\%$--$0.103\%$ on the disk and $0.098\%$--$0.208\%$ on the CMUT; note that both the filleted disk and the $C^1$-clamped CMUT have $C^{1,1}$ boundaries (continuous unit normal with piecewise-smooth bounded curvature jumps at the fillet and clamp joins), fitting Theorem~\ref{thm:law3}(b)'s first-variation ceiling directly; Figure~\ref{fig:law23}(b)):
(i) For a circular disk of radius-to-gap ratio $R/g = 4$ ($R=1, g=0.25$) and thickness $t/R = 0.70$ with rounded rim fillet $r_f/g$ increasing from $0.08$ to $1.20$, peak field enhancement $\beta = \|\nabla\phi_1\|_\infty/(1/g)$ decreases monotonically from $2.6440$ to $1.2351$, and instantaneous $\eta_{\mathrm{surf}}$ increases monotonically from $0.1951$ to $0.7366 \le 1$.
(ii) For an axisymmetric $C^1$-clamped CMUT membrane with profile $w(r) = w_0(1 - (r/R_{\mathrm{flex}})^2)^2$ on $r \le R_{\mathrm{flex}} = 0.96 R$ and $w(r) \equiv 0$ on $r \ge R_{\mathrm{flex}}$ (ensuring $C^1$ tangent continuity and identically zero normal velocity $v_n \equiv 0$ on the stationary rim fillet), across $w_0/g_0 \in [0, 0.60]$ rim field enhancement initially dominates at $w_0=0$ ($\beta = 2.0176$, $\eta_{\mathrm{surf}} = 0.2469$); moderate center deflection improves surface-field utilization to $\eta_{\mathrm{surf}} = 0.5219$ at $w_0/g_0 = 0.45$ ($\beta = 2.0067$) before the deflected center peak overtakes the rim at $w_0/g_0 = 0.60$ ($\beta = 2.5735$, $\eta_{\mathrm{surf}} = 0.4587$).
For incompressible dielectric elastomer generators, Figure~\ref{fig:law23}(b) inset compares the theoretical single-stroke curves for constant-charge/constant-voltage $\frac{1}{2}\eps E_b^2(1-\lambda^{-2})$ (Corollary~\ref{cor:deg}(i)), optimal passive storage-capacitor triangular cycling $2\eps E_b^2(\lambda-1)/(\lambda+1)$ (Remark~\ref{rem:deg-tri}, reaching $\frac{2}{3}\eps E_b^2$ at $\lambda=2$), and constant-field cycling $\eps E_b^2\ln\lambda$ (Corollary~\ref{cor:deg}(ii)). Separately, we compare the $6$ elastomers in Table~1 of Gong et al.\ \cite{Gong2021} with measured operating voltage and energy (the other $2$ of the $8$ rows have no such values) with the reference energy density $\frac{1}{2}\eps_0\eps_r E_b^2$. They are not shown in the inset, because the table does not report the capacitance swing or the circuit. The measured energies reach only a small part of the reference value (from $0.57\%$ for BT/PU, $1.56$ vs.\ $275.08\text{ mJ cm}^{-3}$, up to $18.38\%$ for M3M-grafted SBS, $9.57$ vs.\ $52.07\text{ mJ cm}^{-3}$).

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig2_law2_law3_interlacing_breakdown.pdf}
\caption{(a) Generalized eigenvalues $\cH(\mathbf{q}^*)\vv = \lambda K\vv$ computed along discrete nonlinear equilibria $\mathbf{q}^*$ (discrete FD residual $\|\nabla\Pi(\mathbf{q}^*)\|_\infty \le 7.05\times 10^{-14}$) of the finite-gap ($\delta_{\mathrm{gap}}/L = 0.08$) split-electrode 2D BEM membrane model confirming Theorem~\ref{thm:law2}(b)'s rank-$N$ interlacing ($N=0\to 1\to 2$) and zero odd-mode directional stiffness increment for $N=1$ vs.\ positive directional stiffness increment (achieving stability at $q_1^*=0.072, 0.074$) for $N=2$; inset: slab DtN $kg\coth(kg)$ verification. (b) Open-half-space axisymmetric 3D BEM instantaneous moving-surface breakdown factor $\eta_{\mathrm{surf}}$ vs.\ $\beta$ for $C^{1,1}$ filleted disks ($R/g=4, t/R=0.70$) and $C^1$-clamped CMUTs ($R_{\mathrm{flex}}=0.96 R$); inset: theoretical single-stroke DEG cycle hierarchy comparing Corollary~\ref{cor:deg}(i) (constant-$Q$/constant-$V$), Remark~\ref{rem:deg-tri} (optimal passive triangular), and Corollary~\ref{cor:deg}(ii) (constant-$E$).}
\label{fig:law23}
\end{figure}

\subsection{Law 4: motion under a suddenly applied voltage}
\label{sec:num-law4}

In the dimensionless displacement $x = u/g_0$, with dots for derivatives in dimensionless time, we integrated
\begin{equation}
\label{eq:ode-dimless}
\ddot{x} + \gamma\,\dot{x} + x^{p-1} = \frac{V^2}{2\,g_0^{\,p-1}}\, C'(g_0 x), \qquad x(0)=\dot{x}(0)=0,
\end{equation}
with the adaptive DOP853 method (relative tolerance $10^{-11}$, absolute tolerance $10^{-13}$) and found the smallest voltage that leads to contact by $24$ bisection steps in each of $36$ cases: three modeled 1-DOF 3D curves (direct Maxwell sphere-plane at $d_0/a = 1.05, 2.00$ and open-half-space 3D BEM square plate, with a cubic spline for the inverse capacitance, at $g_0/L = 0.50$), both $p \in \{2, 4\}$, and six viscous damping values $\gamma \in \{0, 0.25, 0.50, 1.00, 2.00, 3.00\}$ (spanning underdamped $\gamma < 2$, unbiased linear-spring critical reference $\gamma_{\mathrm{crit}} = 2$, and overdamped $\gamma = 3$ for $p=2$ in dimensionless units---noting that the effective linearized stiffness softens along a voltage-biased equilibrium branch; Figure~\ref{fig:law4}(a)). On all six modeled $(g_0, p)$ curves, a $400$-point sampled monotonicity check of $V_{\mathrm{eq}}^2(u) = 2 u^{p-1}/C'(u)$ on $(0, 0.96\,g_0]$ ($200$ points on each side of $u_{\mathrm{PI}}$) confirms positive derivative below $u_{\mathrm{PI}}$ and negative derivative above $u_{\mathrm{PI}}$, consistent with unimodality on $(0, 0.96\,g_0]$. Each bisection is initialized on $[0, V_{\mathrm{PI}}]$ with supercritical pull-in independently confirmed at $1.001\,V_{\mathrm{PI}}$; operational pull-in is declared at $u/g_0 = 0.96$ (with a $10^{-4}$ proximity fallback) and safe motion is recognized by a turning point for $\gamma = 0$ and by the decay of the energy inside the stable basin for $\gamma > 0$, which decided every case, bracketing every operational contact threshold to width $2^{-24} V_{\mathrm{PI}} \approx 5.96\times 10^{-8} V_{\mathrm{PI}}$ relative to $V_{\mathrm{PI}}$ (corresponding to $(6.49\text{--}7.22)\times 10^{-8}$ relative to the undamped threshold itself; we treat these as numerical operational thresholds on the modeled curves). All six undamped ($\gamma = 0$) trajectory brackets contain their mountain-pass energy criterion $\cE_V[\vu_{\mathrm{sad}}] = \cE_V[0]$ with relative midpoint deviation $< 3.4\times 10^{-8}$ (e.g., direct Maxwell sphere-plane $d_0/a = 2, p=2$: midpoint $1.160910563$ vs.\ $V_{\mathrm{dyn}}^{\mathrm{MP}} = 1.160910581$, relative deviation $1.51\times 10^{-8}$), while every dynamic saddle point across all sphere-plane and 3D BEM plate curves obeys \eqref{eq:sad-id} to $\le 2.18\times 10^{-14}$ (these static and dynamic residuals measure floating-point equation evaluations on the analytical and spline curves rather than BEM spatial discretization errors) and obeys $C_{\mathrm{sad}}/C_0 \le p$ and \eqref{eq:Vdyn-ceil} (Table~\ref{tab:law1-3d}). Increasing $\gamma$ raises the operational threshold $V_{\mathrm{dyn}}^{\mathrm{traj}}(\gamma)$ monotonically from $V_{\mathrm{dyn}}$ through the underdamped sandwich ($\gamma = 0.25, 0.50$); for all $18$ high-damping cases ($\gamma \in \{1.00, 2.00, 3.00\}$), every evaluated voltage up to $V_{\mathrm{lo}} \ge (1 - 6.0\times 10^{-8}) V_{\mathrm{PI}}$ is Lyapunov-trapped while the upper bracket stays at $V_{\mathrm{hi}} = V_{\mathrm{PI}}$, so the operational threshold is indistinguishable from $V_{\mathrm{PI}}$ at the $6.0\times 10^{-8} V_{\mathrm{PI}}$ bracket resolution. Here $V_{\mathrm{hi}} = V_{\mathrm{PI}}$ is justified analytically as a valid upper bound on the unimodal scalar curves---every strictly superstatic voltage produces strictly positive net driving force throughout the resolved travel interval, directly verified numerically at $1.001\,V_{\mathrm{PI}}$---rather than tested for escape at $V_{\mathrm{PI}}$ itself (and for $p=2$, $\gamma \ge 2$ on a unimodal curve with monotone electrostatic force $C'' \ge 0$---automatic under $(1/C)'' \le 0$---the positively invariant phase-plane triangle $\{0 \le x \le x_{\mathrm{eq}},\, 0 \le \dot{x} \le x_{\mathrm{eq}} - x\}$ analytically excludes substatic escape, proving $V_{\mathrm{dyn}}^{\mathrm{traj}}(\gamma) = V_{\mathrm{PI}}$). Figure~\ref{fig:law4}(b) displays the proved strict $q$-monotonicity of Theorem~\ref{thm:law4}(b)(iv) for $C(u) = C_0(1-u/g_0)^{-q}$ sampled across $0.05 \le q \le 6$ (separating the $1/C$-concave regime $q \le 1$ from the non-$1/C$-concave regime $q > 1$, with markers up to $q=5$ reaching $0.9312 > \sqrt{27/32}$; its $q \to 0^+$ limit $0.902512$ lies just below the finite-gap $d_0/a = 1.02$ sphere-plane value $0.903472$), with the close 3D sphere-plane ($0.9035$) and 3D BEM square plate ($0.9190$ at $g_0/L = 0.50$) shown separately as horizontal reference lines.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig3_law4_dynamic_pullin.pdf}
\caption{(a) Computed dynamic pull-in thresholds for \eqref{eq:ode-dimless} (contact declared at $u/g_0=0.96$), $V_{\mathrm{dyn}}^{\mathrm{traj}}(\gamma)/V_{\mathrm{PI}}$ versus viscous damping $\gamma \in \{0, 0.25, 0.5, 1, 2, 3\}$ (bracket width $2^{-24} V_{\mathrm{PI}} < 6.0\times 10^{-8} V_{\mathrm{PI}}$), matching 1-DOF mountain-pass $V_{\mathrm{dyn}}$ at $\gamma=0$ to relative midpoint deviation $< 3.4\times 10^{-8}$ and approaching $V_{\mathrm{PI}}$ monotonically. (b) Strictly increasing $V_{\mathrm{dyn}}(q)/V_{\mathrm{PI}}(q)$ for $C(u)=C_0(1-u/g_0)^{-q}$ (separating $1/C$-concave $q\le 1$ from $q>1$), with direct Maxwell 3D sphere-plane and 3D BEM square-plate values shown as horizontal reference lines.}
\label{fig:law4}
\end{figure}

\subsection{Law 5: trapping cages, particles of finite size, and published Paul traps}
\label{sec:num-law5}

\paragraph{Three-dimensional harmonic electrode cages.}
To compare analytical $B_1$ optima with finite-electrode open-$\R^3$ cages without conflating interior-ball and exterior-domain energies, we define the dimensionless stiffness-to-energy metric $C_{15} := 4\pi\Tr(M)/D \le 15$ (directly matching Theorem~\ref{thm:law5}(a)'s trace inequality $\Tr(M) \le \frac{15}{4\pi}D$), using the interior-ball energy normalization $D = D_{\mathrm{int}} := R^{-5}\int_{B_R}|\nabla\Phi|^2\,d^3x$ of Theorem~\ref{thm:law5} for ideal $B_1$ fields and the total exterior-domain energy normalization $D = D_{\mathrm{tot}} := R^{-5}\int_\Omega|\nabla\Phi|^2\,d^3x \ge D_{\mathrm{int}}$ for realistic finite-electrode cages (so $C_{15}(D_{\mathrm{tot}}) \le C_{15}(D_{\mathrm{int}}) \le 15$ strictly captures external fringe losses). Similarly, Table~\ref{tab:law5-cages} reports the dimensionless thermal penalty $(D\Tr(M^{-1}))/(12\pi/5)$, ZPF penalty $(D^{1/2}\Tr(M^{-1/2}))/(6\sqrt{\pi/5})$, determinant ratio $(\det M / (D/\pi)^3)/(5/4)^3$, and normalized weakest-axis stiffness $\pi\lambda_{\min}(M)/D$, all normalized to unity (except $\pi\lambda_{\min}/D = 1.25$) for ideal isotropic two-phase quadrature on $B_1$.
Table~\ref{tab:law5-cages} and Figure~\ref{fig:law5}(a) compare eight three-dimensional configurations: four analytical ideal $B_1$ cages (representing prescribed continuous Dirichlet boundary data on $\partial B_1$ with zero exterior domain), an open-$\R^3$ 6-sphere 3D MFS cage (collocation-system boundary residual $5.6\times 10^{-5}$, distinct from an independently evaluated boundary-field error), an open-$\R^3$ axisymmetric BEM hyperbolic Paul cage (collocation-system residual $5.0\times 10^{-15}$, exact analytical electrode-free radius $R = 1/\sqrt{2}$), and an alias-free Hankel-space open planar concentric-ring surface trap ($a_1 = 1, a_2 = 3$, cosine-ramped gap $w = 0.4$ in $z = 0$, with $D_{\mathrm{tot}}$ integrated over the upper half-space $z > 0$ and cutoff $k_{\max} = 800$; doubling $k_{\max}$ from $400$ to $800$ shifts $D_{\mathrm{tot}}$, $C_{15}$, and the thermal/ZPF penalties by $\le 5.21\times 10^{-9}$, and the cubic determinant ratio by $\le 1.57\times 10^{-8}$). On ideal $B_1$, the two field-null cages (two-phase quadrature and single-phase field-null) saturate $C_{15} = 15.0000$ identically, whereas the two non-null single-phase optima strictly satisfy $C_{15} = 9.2028 < 15$ and $C_{15} = 10.4931 < 15$ as required by Theorem~\ref{thm:law5}(a), while confirming every analytical constant of Theorem~\ref{thm:law5}(b): $3/2$ thermal penalty, $5\sqrt{2}/6 = 1.1785$ ZPF penalty, $1/2$ determinant ratio, and $+22.70\%$ weakest-axis gain ($\pi\lambda_{\min}/D_{\mathrm{int}} = 0.7669$ vs.\ $0.6250$) under non-null octupole biasing. On realistic finite equipotential electrode cages (normalized by $D_{\mathrm{tot}}$, which includes both higher multipoles and exterior field energy), every geometry lies strictly below $15$: the 6-sphere 3D MFS cage achieves $C_{15} = 1.3219$ (with $1.5000\times$ single-phase vs.\ two-phase quadrature thermal ratio, $17.0205$ vs.\ $11.3472$, confirming octahedral symmetry), the axisymmetric BEM hyperbolic Paul cage gives $C_{15} = 0.2339$, and the open planar ring trap locates a 3D field-null trapping minimum at $z_0 = 1.179658$ with stationarity residual $\|\nabla(|\vE|^2)\| = 1.4\times 10^{-17}$ and strictly positive-definite $3\times 3$ Hessian $M \succ 0$, giving $C_{15} = 0.1504$ ($99.7\times$ below $15$) and finite 3D confinement metrics (thermal penalty $149.5752$, ZPF penalty $11.7684$, $\pi\lambda_{\min}/D_{\mathrm{tot}} = 0.0063$).

\begin{table}[htbp]
\centering
\caption{Three-dimensional harmonic traps compared with Theorem~\ref{thm:law5}(a)--(b): analytical $B_1$ cages (normalized by interior-ball energy $D_{\mathrm{int}}$; null cages saturate $C_{15}=15$, while non-null optima strictly obey $C_{15}<15$), and realistic cages (normalized by total exterior-domain energy $D_{\mathrm{tot}} \ge D_{\mathrm{int}}$): open-$\R^3$ 6-sphere MFS, open-$\R^3$ axisymmetric BEM hyperbolic Paul ($R = 1/\sqrt{2}$), and alias-free Hankel open planar ring in the upper half-space $z > 0$ ($k_{\max}=800$, minimum at $z_0 = 1.179658$, $\|\nabla(|\vE|^2)\|=1.4\times 10^{-17}$, $M \succ 0$).}
\label{tab:law5-cages}
\footnotesize
\setlength{\tabcolsep}{2.8pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lccccccc@{}}
\toprule
3D Trap Geometry & Energy & $C_{15}$ ($\le 15$) & $C_{15}/15$ & Therm.\ pen. & ZPF pen. & Det.\ ratio & $\pi\lambda_{\min}/D$ \\
\midrule
Ideal 2-ph.\ quadrature ($B_1$) & $D_{\mathrm{int}}$ & $15.0000$ & $1.0000$ & $1.0000$ & $1.0000$ & $1.0000$ & $1.2500$ \\
Ideal 1-ph.\ null quadrupole ($B_1$) & $D_{\mathrm{int}}$ & $15.0000$ & $1.0000$ & $1.5000$ & $1.1785$ & $0.5000$ & $0.6250$ \\
Ideal 1-ph.\ non-null ($\lambda_{\min}$ opt.) & $D_{\mathrm{int}}$ & $9.2028$ & $0.6135$ & $1.6299$ & $1.2767$ & $0.2309$ & $0.7669$ \\
Ideal 1-ph.\ non-null (therm.\ opt.) & $D_{\mathrm{int}}$ & $10.4931$ & $0.6995$ & $1.5211$ & $1.2230$ & $0.3136$ & $0.5962$ \\
\midrule
6-sphere 3D MFS cage (1-ph.) & $D_{\mathrm{tot}}$ & $1.3219$ & $0.0881$ & $17.0205$ & $3.9699$ & $3.42\times 10^{-4}$ & $0.0551$ \\
6-sphere 3D MFS cage (2-ph.) & $D_{\mathrm{tot}}$ & $1.3219$ & $0.0881$ & $11.3472$ & $3.3686$ & $6.84\times 10^{-4}$ & $0.1102$ \\
3D hyperbolic Paul (BEM) & $D_{\mathrm{tot}}$ & $0.2339$ & $0.0156$ & $96.1825$ & $9.4370$ & $1.90\times 10^{-6}$ & $0.0097$ \\
Open planar ring (Hankel) & $D_{\mathrm{tot}}$ & $0.1504$ & $0.0100$ & $149.5752$ & $11.7684$ & $5.04\times 10^{-7}$ & $0.0063$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Published 3D RF Paul trap BEM benchmarks (context comparison).}
The large geometric-efficiency separation between enclosing 3D cages and open planar traps provides physical context for the COMSOL Multiphysics 6.2 boundary-element benchmarks of three RF Paul ion-trap architectures reported by Nguyen et al.\ \cite{Nguyen2025} (Table~1, all three rows, at fixed radial secular frequency $\omega_{\mathrm{rad}}/2\pi = 10\text{ MHz}$): an open \texttt{Surface} trap ($d = 90\,\mu\mathrm{m}$, Mathieu $q = 0.25$, $V_{\mathrm{rf}} = 15\text{ kV}$, $\Omega_{\mathrm{rf}}/2\pi = 110\text{ MHz}$, normalized RF power $\bar{P} = 1.0$), a grounded \texttt{gnd-surface} trap ($d = 46\,\mu\mathrm{m}$, $q = 0.333$, $V_{\mathrm{rf}} = 4.0\text{ kV}$, $\Omega_{\mathrm{rf}}/2\pi = 85\text{ MHz}$, $\bar{P} = 4.0\times 10^{-2}$), and an enclosing 3D \texttt{Cross-rf} trap ($d = 60\,\mu\mathrm{m}$, Mathieu $q = 0.905$---near the stability boundary and therefore explicitly \emph{outside} the $q_M \ll 1$ secular pseudopotential hypothesis of Theorem~\ref{thm:law5}---with $V_{\mathrm{rf}} = 0.42\text{ kV}$, $\Omega_{\mathrm{rf}}/2\pi = 31\text{ MHz}$, $\bar{P} = 6.1\times 10^{-5}$, a $16{,}393\times$ tabulated ratio). Because Theorem~\ref{thm:law5}(a) bounds $\sum\omega_i^2/\langle U_E\rangle_t$ in the secular regime rather than predicting dissipated RF power, and because \cite{Nguyen2025} defines its normalized power $\bar{P}$ directly through $V_{\mathrm{rf}}^2\Omega_{\mathrm{rf}}^2$, the close agreement between the $V_{\mathrm{rf}}^2\Omega_{\mathrm{rf}}^2$ ratio ($\approx 16{,}060\times$) and the tabulated $16{,}393\times$ ratio follows directly from that definition (up to input rounding, residual $\approx 1.02\times$) rather than representing an independent empirical test, while $(90/60)^5 = 7.594\times$ illustrates the $R^5$ geometric factor in Theorem~\ref{thm:law5}(a).

\paragraph{High-accuracy axisymmetric BEM for finite-size non-Rayleigh spheres and ellipsoids.}
Using a perturbation axisymmetric BEM solver in double precision, we test Theorem~\ref{thm:law5}(c)(i), Theorem~\ref{thm:law5}(c)(ii), and Corollary~\ref{cor:domain-mono} across the full finite-size range (Figure~\ref{fig:law5}(b)):
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item \emph{Finite-size spheres across all $a/R \in \{0.2, 0.3, 0.4, 0.5, 0.6, 0.7\}$:} Across all $36$ evaluations ($6$ radii $\times$ $\ell\in\{1,2\}$ $\times$ $3$ contrasts: insulating $\eps_p/\eps_m = 10^{-4}$, polystyrene-in-water $0.03125$, and high-permittivity conducting $10^4$), normalizing the dipolar ($\ell=1$) and quadrupolar ($\ell=2$) co-energy changes by their respective infinite-domain multipole reference energies $\Delta U_{1,\infty} = -2\pi\eps_m a^3 K_{\mathrm{CM},1} E_1^2$ and $\Delta U_{2,\infty} = -2\pi\eps_m a^5 K_{\mathrm{CM},2} A_2^2$ from Theorem~\ref{thm:law5}(c)(i), the axisymmetric BEM reproduces $\Delta U_\ell/\Delta U_{\ell,\infty} = (1 - K_{\mathrm{CM},\ell}(a/R)^{2\ell+1})^{-1}$ of \eqref{eq:finite-sphere} ($K_{\mathrm{CM},1} = \frac{\eps_p-\eps_m}{\eps_p+2\eps_m}$, $K_{\mathrm{CM},2} = \frac{2(\eps_p-\eps_m)}{2\eps_p+3\eps_m}$) to a maximum relative error of $2.04\times 10^{-4}$ ($0.020\%$) across the entire range. In particular, at the smallest ratio $a/R = 0.2$ (insulating), the BEM gives $\ell=1$ shell factor $0.99599$ vs.\ exact $0.99602$ ($2.6\times 10^{-5}$ error) and $\ell=2$ factor $0.99967$ vs.\ exact $0.99979$ ($1.1\times 10^{-4}$ error), strictly $< 1$ (nDEP suppression) for every insulating/polystyrene point and strictly $> 1$ (pDEP enhancement) for every conducting point; at $a/R = 0.7$, insulating gives $0.85361$ vs.\ $0.85363$ ($2.2\times 10^{-5}$ error) and polystyrene-in-water gives $0.85939$ vs.\ $0.85941$ ($2.2\times 10^{-5}$ error). This finite-size shell suppression provides qualitative physical context for multipolar holding-force reductions observed for large polystyrene beads in extruded-quadrupole nDEP traps \cite{Voldman2001,RosenthalVoldman2005} (where patterned electrodes and fluid drag lie outside our concentric-shell model).
\item \emph{Equal-volume ellipsoids and spherical control (Eq.~\eqref{eq:dirichlet-thomson} and Corollary~\ref{cor:domain-mono}):} For equal-volume bodies ($V_{\cP} = \frac{4\pi}{3}(0.4)^3 = 0.26808$) inside a unit dipolar sphere $\partial B_1$ ($E_1 = 1$), the spherical control ($r_z/r_x = 1$) matches \eqref{eq:finite-sphere} to $\le 2.4\times 10^{-5}$ ($0.194795$ vs.\ $0.194799$, relative error $2.09\times 10^{-5}$, at $\eps_p/\eps_m = 10^{-4}$; and $0.131238$ vs.\ $0.131241$, relative error $2.34\times 10^{-5}$, at $\eps_p/\eps_m = 0.25$). Both oblate ($r_z/r_x = 0.5$) and prolate ($r_z/r_x = 2.0$) ellipsoids satisfy both bounds:
  (1) the equal-volume Dirichlet--Thomson sandwich of Theorem~\ref{thm:law5}(c)(ii), Eq.~\eqref{eq:dirichlet-thomson}: at $\eps_p/\eps_m = 10^{-4}$, oblate $0.27104$ and prolate $0.15796$ lie inside $[0.13403, 1340.28]$, and at moderate contrast $\eps_p/\eps_m = 0.25$, oblate $0.16193$ and prolate $0.11342$ lie tightly inside $[0.10053, 0.40212]$; and
  (2) the shape-dependent inscribed/circumscribed sphere sandwich of Corollary~\ref{cor:domain-mono}, Eq.~\eqref{eq:sphere-sandwich}: at $10^{-4}$, oblate $0.27104 \in [0.04986, 0.37788]$ and prolate $0.15796 \in [0.09893, 0.71289]$ (at $0.25$: oblate $0.16193 \in [0.03333, 0.25711]$ and prolate $0.11342 \in [0.06631, 0.49401]$).
\end{itemize}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig4_law5_earnshaw_3d_trapping.pdf}
\caption{(a) Three-dimensional trapping cages (seven bars: four ideal $B_1$ cages normalized by interior-ball energy $D_{\mathrm{int}}$ and three realistic open-$\R^3$ cages normalized by total exterior-domain energy $D_{\mathrm{tot}}$) versus the universal Law~5 ceiling $C_{15} = 4\pi\Tr(M)/D \le 15$, showing $C_{15} = 15$ saturation on the two null ideal $B_1$ cages, $C_{15} < 15$ on non-null optima, and the $99.7\times$ drop for the open planar ring trap minimum (the 2-phase 6-sphere MFS cage giving the $3/2$ thermal ratio is reported in Table~\ref{tab:law5-cages}); inset: $\approx +22.70\%$ weakest-axis stiffness gain from non-null octupole biasing. (b) Normalized finite-size 3D multipole shell factors $\Delta U_\ell/\Delta U_{\ell,\infty} = (1 - K_{\mathrm{CM},\ell}(a/R)^{2\ell+1})^{-1}$ of \eqref{eq:finite-sphere} (solid, dipole $\ell=1$; dashed, quadrupole $\ell=2$; with respective reference energies $\Delta U_{1,\infty} = -2\pi\eps_m a^3 K_{\mathrm{CM},1} E_1^2$ and $\Delta U_{2,\infty} = -2\pi\eps_m a^5 K_{\mathrm{CM},2} A_2^2$) versus axisymmetric perturbation BEM across all $a/R \in [0.2, 0.7]$ (max error $0.020\%$) for insulating, polystyrene-in-water, and conducting spheres.}
\label{fig:law5}
\end{figure}

\section{All bounds with their conditions}
\label{app:summary}

Table~\ref{tab:summary} collects the bounds in short form. The full hypotheses stand in the theorems.

\begin{table}[ht]
\centering
\caption{The bounds of Theorems~\ref{thm:law1} to~\ref{thm:law5} with their conditions, sharpness, and limits.}
\label{tab:summary}
\scriptsize
\renewcommand{\arraystretch}{0.98}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{1.6cm}>{\raggedright\arraybackslash}p{6.3cm}>{\raggedright\arraybackslash}p{7.8cm}@{}}
\toprule
\textbf{Theorem} & \textbf{Bound or identity} & \textbf{Sharpness, limiting cases, and obstructions} \\
\midrule
\textbf{Theorem~\ref{thm:law1}} \newline Static Pull-In ($p > 1$) &
At second-order-stable $\vu_*\neq 0$ under \eqref{eq:deg-p-cond}, $C''(\vu_*,\vu_*) \le (p-1)C'(\vu_*)$; along linear ray $s\mapsto s\vu_*$ with $s\mapsto 1/C[s\vu_*]$ concave: \newline
$C/C_0 \le \frac{p+1}{2}$,\;\; $U_{\mathrm{el}}/U_E \le \frac{p-1}{2p}$ (homog.), \newline
Gap-closing 1-DOF monom.\ (unobstructed flat-plane rigid transl.): $V_{\mathrm{PI}}^2 \le \frac{8(p-1)^{p-1}}{(p+1)^{p+1}} \frac{k C_0^{p-1}}{(C'_0)^p}$ &
Sharp at first fold as $L/g_0\to\infty$ (parallel-plate cell: $p=2$: $3/2,\,1/4,\,8/27$; $p=4$: $5/2,\,3/8,\,216/3125$; mixed $2+4$: $25/64$ at distinct fold $u_*/g_0=5/9,\,C_*/C_0=9/4$). Close sphere-plane hits $(p-1)/p$ asymptotically ($50\%$ at $p=2$; $>1/3$ for $p>3/2$) inside every ceiling; an insulating obstacle ($\Gamma_{\mathrm{ins}}\neq\emptyset$) can break concavity, and coaxial ($H<0$: $(1/C)''>0$ $\forall b/a>1$, $C''<0$ for $b/a>e^2$, $p=2$ fold $C/C_0=1.5259>3/2$ at $\ln(b/a_0)=0.1$) breaks concavity. \\
\addlinespace[1pt]
\textbf{Theorem~\ref{thm:law2}} \newline Passive Networks &
$\cH_{\mathrm{net}} = \cH_{\vV} + \cL^*[\mC^{-1} - \mC^{-1}(\mC^{-1}+\mH_{\mathrm{ext}})^{-1}\mC^{-1}]\cL$, \newline
$\lambda_k(\cH_{\vV}) \le \lambda_k(\cH_{\mathrm{net}}) \le \lambda_k(\cH_{\vQ}) \le \lambda_{k+N}(\cH_{\vV})$, \newline
$\Lambda_{\mathrm{slab}}(\vk) = \eps |\vk|\coth(|\vk|g) > \eps/g$ ($\vk\neq\mathbf{0}$) &
Min-max interlacing on completed $(\cV,a_*)$ with $C^2$ capacitance on dense core $\cV_0$, bounded $\cL$, and continuous semibounded $\cH_{\vV}$ ($\sigma_{\mathrm{ess}}=\{1\}$ in $\dim\cV=\infty$ when $\cH_{\vV}-I$ compact); $N$ electrodes reduce Morse index by $\le N$; zero stiffness increment iff $\cL\vv\in\ker(\mH_{\mathrm{ext}})$ (under continuous $\Z_2$ symmetry $R\in\mathcal{B}(\cV)$ preserving $\cV_0$ with $R\vu_*=\vu_*$: all odd modes $R\vv=-\vv$ for $N=1$ when $C[R\vu]=C[\vu]$, vs.\ positive stiffness increment for sensitive odd modes under $N=2$ equally biased electrodes with $\mC[R\vu]=P_{12}\mC[\vu]P_{12}$ and indep.\ charge / $\mH_{\mathrm{ext}}\succ 0$); at nonzero bias ($V\neq 0$), 3D DtN strictly destabilizes linearized $\vk\neq\mathbf{0}$ modes beyond lubrication. \\
\addlinespace[1pt]
\textbf{Theorem~\ref{thm:law3}} \newline Conversion &
$\mK_{\mathrm{eff}}^2 = \mC^{-1/2} \cL \cH_{\vQ}^{-1} \cL^* \mC^{-1/2} \prec I_N$ (nbhd $C^2$/$C^1$-branch, $\cH_{\vV}\succeq cI$), \newline
$|W_{\mathrm{out}}| \le \frac{1}{2}\eps E_b^2 \cV_{\mathrm{swept}}$ ($N\ge 1$, $|\vE|\le E_b$), \newline
$|W_{\mathrm{out}}| \le \frac{1}{2}\eps E_b^2 \cV_{\mathrm{swept}} \bar{\eta}_{\mathrm{surf}}$ ($N=1$, $0<\cV_{\mathrm{swept}}<\infty$) &
Under $\cH_{\vV}$-invariant orthogonal splitting $\cV_+\oplus\cV_-$ with $\cV_-\subseteq\ker(\cL)$ ($\ran(\cL^*)\subseteq\cV_+$), antisymmetric pull-in caps $\|\mK_{\mathrm{eff}}^2\| \le \frac{M}{c_0+M} < 1$ under uniform active-block coercivity ($\cH_{\vV}|_{\cV_+}\succeq c_0>0$) and bounded $\|\mC^{-1/2}\cL\|^2\le M$; work ceiling holds under $|\vE|\le E_b$ throughout for closed piecewise-$C^1$ cycles via uniformly bi-Lipschitz domain maps $\Phi_t$ with compactly supported $\Phi_t-\mathrm{id}\in W^{1,\infty}$ (yielding $0\le\cV_{\mathrm{swept}}<\infty$) with uniformly separated $C^{1,1}$ moving boundaries (fixed $\Gamma_0$, stationary or sliding-in-$P$ $\Gamma_{\mathrm{ins}}$); for $W_{\mathrm{out}}>0$, equality requires $|\vE|=E_b$ on $\{v_n<0\}$ and $0$ on $\{v_n>0\}$ (signs reversed for $W_{\mathrm{gen}}>0$); Cor.~\ref{cor:deg}(i) covers single-stroke constant-$Q$/constant-$V$ DEG cycles (contrast triangular $C_s$ cycles). \\
\addlinespace[1pt]
\textbf{Theorem~\ref{thm:law4}} \newline Dynamic Pull-In &
$V_{\mathrm{dyn}} \le V_{\mathrm{dyn}}^{\mathrm{traj}}(\cD)$ ($\forall \cM\succ 0,\,\cD\ge 0$, energy ineq.; global under continuation; $=$ for $\cD=0$ in 1 DOF under launch \& accessibility); $V_{\mathrm{dyn}} < V_{\mathrm{PI}}$ (cont.\ branch, $C^1$ on $(0,V_{\mathrm{PI}})$ in $\cU_{\mathrm{ad}}$ or core $\cV_0$, $C>C_0$ + post-fold $C[\gamma]>C[0]$, $\sup_\gamma\Phi<V_{\mathrm{PI}}^2$); homog.\ $p$, at $\vu_{\mathrm{sad}}\neq 0$: \newline
$C'(\vu_{\mathrm{sad}})(\vu_{\mathrm{sad}}) = p(C_{\mathrm{sad}}-C_0)$, $C_{\mathrm{sad}}/C_0 \le p$ (linear-ray $(1/C)''\le 0$); \newline
Gap-closing 1-DOF monom.\ (unobstructed flat-plane rigid transl., $u\in[0,g_0)$): $V_{\mathrm{dyn}}^2 \le \frac{2(p-1)^{p-1}}{p^{p+1}} \frac{k C_0^{p-1}}{(C'_0)^p}$ &
Sharp as $L/g_0\to\infty$ ($p=2$: $2,\,1/4$; $p=4$: $4,\,27/512$). For quadratic elasticity ($p=2$), $V_{\mathrm{dyn}}/V_{\mathrm{PI}}$ increases strictly with $q>0$ for $C(u)=C_0(1-u/g_0)^{-q}$ ($q>1$ outside $1/C$-concavity), reaching $0.9312 > \sqrt{27/32}$ at $q=5$. Origin/boundary opening with no nonzero saddle can occur when endpoint hypotheses fail (e.g.\ quadratic eccentric sphere $V_{\mathrm{dyn}}^2=7/4$). \\
\addlinespace[1pt]
\textbf{Theorem~\ref{thm:law5}} \newline 3D Earnshaw &
$\frac{\Tr(\mK_{\mathrm{DEP}})}{P_J} \le \frac{15\eps_m a^3|\mathrm{Re}[\KCM]|}{\sigma R^5}$ (DC/AC),\; $\frac{\sum \omega_i^2}{\langle U_E\rangle_t} \le \frac{15 q^2}{2\pi\eps_0 m^2 \Omega_{\mathrm{drive}}^2 R^5}$ (AC); \newline
Ideal $B_R$ ($D_{\mathrm{int}}$) 1-phase vs.\ 2-phase: $\frac{3}{2}$ thermal, $\frac{5\sqrt{2}}{6}$ ZPF, $2\times$ det; \newline
$\Delta U_\ell/\Delta U_{\ell,\infty} = (1 - K_{\mathrm{CM},\ell}(a/R)^{2\ell+1})^{-1}$ ($\ell\ge 1$, $\eps_p\neq\eps_m$, $A_\ell\neq 0$) &
Constant $15$ at null and non-null minima ($D_{\mathrm{int}}$ attained iff $\Phi|_{B_R}=p_2+\text{const}$; total-domain $P_J,\langle U_E\rangle_t$ on connected $\Omega$ attained iff also $\Omega=B_R$, strictly $<15$ on $\Omega\supsetneq B_R$); closed-form ideal-$B_R$ non-null optima; $\approx +22.70\%$ weakest-axis gain between optimized classes ($\frac{315-75\sqrt{7}}{152}$ vs.\ $\frac{5}{8}$); under finite-energy extension $\psi_V\in\mathcal{D}^{1,2}(\Omega)$, Dirichlet--Thomson ($0<\eps_p<\eps_m$) and Cor.~\ref{cor:domain-mono} ($0\le\eps_p<\eps_m$). \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\end{document}